\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,array}
\usepackage{graphicx,xcolor}
\usepackage{multirow,needspace}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black]{hyperref}
\hypersetup{
  pdftitle={Linear-Time Algorithms for Edge Coloring},
  pdfauthor={MohammadTaghi Hajiaghayi and Danny Mittal}
}
\setlist{itemsep=2pt,topsep=4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\eps}{\varepsilon}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\ceil}[1]{\lceil #1 \rceil}
\newcommand{\floor}[1]{\lfloor #1 \rfloor}
\newcommand{\Ceil}[1]{\left\lceil #1 \right\rceil}
\newcommand{\Floor}[1]{\left\lfloor #1 \right\rfloor}

\title{\vspace{-1.0em}Linear-Time Algorithms for Edge Coloring}
\author{MohammadTaghi Hajiaghayi\thanks{University of Maryland, College Park. Email: \texttt{hajiaghayi@gmail.com}.}
\and Danny Mittal\thanks{University of Maryland, College Park. Email: \texttt{dannymittal@gmail.com}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give linear-time and deterministic near-linear-time algorithms for proper edge coloring in graphs and multigraphs with $n$ vertices, $m$ edges, maximum degree $\Delta$, and maximum edge multiplicity $\mu$, advancing the state of the art in all three classical regimes of the problem.

First, for bipartite multigraphs, K\H{o}nig's theorem guarantees a proper $\Delta$-edge coloring. Following Gabow and Kariv (SICOMP 1982), Cole and Hopcroft (SICOMP 1982), and Schrijver (SICOMP 1999), the fastest algorithm for twenty-five years has been the deterministic $O(m\log\Delta)$-time algorithm of Cole, Ost, and Schirra (Combinatorica 2001), and no faster bound was known even with randomization or $\Delta+1$ colors. We give a Las Vegas algorithm that properly $\Delta$-edge colors every bipartite multigraph in $O(m)$ time with high probability: for every fixed $c\ge 1$, its running time is $O_c(m)$ with probability at least $1-m^{-c}$, its expected time is $O(m)$, and its worst-case time is $O(m\log(2+\Delta))$.

Second, for general loopless multigraphs, Shannon's theorem guarantees a proper $\lfloor 3\Delta/2\rfloor$-edge coloring, and the Goldberg--Seymour theorem proved by Chen, Jing, and Zang (J.\ Comb.\ Optim.\ 2025) bounds the chromatic index $\chi'(G)$ by $\max\{\Delta+1,\lceil\Gamma(G)\rceil\}$, where $\Gamma(G)$ is the maximum odd-set density. Prior algorithms for Shannon's bound ran in randomized $O(m\log\Delta)$ time with high probability (Assadi, Behnezhad, Bhattacharya, Costa, Solomon, and Zhang, STOC 2025, JACM 2026) and deterministically in $O(\min\{m(\Delta+n),\,\Delta^8 n\log n\})$ time (Shannon, 1949; Dhawan, SODA 2024), while asymptotic $(1+\eps)$-approximations to $\chi'(G)$ required polynomial time (Sanders and Steurer, ACM TALG 2008; Iliopoulos and Sinclair, SODA 2020). We give a deterministic algorithm computing a proper $\lfloor 3\Delta/2\rfloor$-edge coloring of every loopless multigraph in worst-case $O(m)$ time. For every fixed $\eps\in(0,1/2)$, our deterministic algorithm runs in worst-case $O_\eps(m)$ time, never exceeds $\lfloor 3\Delta/2\rfloor$ colors, and uses at most $\max\{\lceil\Gamma(G)\rceil,\lfloor(1+\eps)\Delta\rfloor\}$ colors whenever $\Delta\ge\Delta_0(\eps)$. This gives the first linear-time (and deterministic) asymptotic $(1+\eps)$-approximation to $\chi'(G)$ on general multigraphs and achieves the exact chromatic index $\chi'(G)=\lceil\Gamma(G)\rceil$ whenever $\lceil\Gamma(G)\rceil\ge(1+\eps)\Delta$.

Third, for Vizing's theorem---$(\Delta+1)$-edge coloring of simple graphs and $(\Delta+\mu)$-edge coloring of loopless multigraphs---Assadi et al.\ (STOC 2025, JACM 2026) obtained randomized $O(m\log\Delta)$ time with high probability, whereas the fastest deterministic bound was the almost-linear $m\cdot 2^{O(\sqrt{\log\Delta})}\log n$ time of Assadi et al.\ (SODA 2026) for simple graphs (extended to multigraphs by Costa, 2025); no deterministic $O(m\cdot\operatorname{polylog} n)$-time algorithm was known even for simple graphs. We give a deterministic algorithm computing a proper $(\Delta+\mu)$-edge coloring of every loopless multigraph---and hence a proper $(\Delta+1)$-edge coloring of every simple graph---in worst-case $O(m\log^{12}(2+\Delta))$ time. Combining our second and third theorems also yields the first deterministic $O_\eps(m)$-time $(1+\eps)\Delta$-edge coloring of every simple graph with $\Delta\ge 1/\eps$.

\end{abstract}

\thispagestyle{empty}
\newpage
\setcounter{page}{1}

\section{Introduction}\label{sec:intro}

In the edge-coloring problem, we are given an undirected loopless multigraph $G=(V,E)$ with $n$ vertices, $m$ edges (parallel copies listed separately), maximum degree $\Delta$, and maximum edge multiplicity $\mu$, and seek an assignment of colors to $E$ so that edges sharing an endpoint receive distinct colors. The minimum number of colors required is the \emph{chromatic index} $\chi'(G)$. Determining $\chi'(G)$ exactly is NP-complete even for $3$-regular simple graphs~\cite{Holyer81}, so algorithmic work focuses on matching classical upper bounds on $\chi'(G)$ efficiently.

Three classical theorems give the main upper bounds. For bipartite multigraphs, K\H{o}nig's theorem~\cite{Konig16} states that $\chi'(G)=\Delta$. For general loopless multigraphs, Shannon's theorem~\cite{Shannon49} gives $\chi'(G)\le\floor{3\Delta/2}$, which is tight on balanced multigraph triangles, while Vizing's theorem~\cite{Vizing64} gives $\chi'(G)\le\Delta+\mu$, and in particular $\chi'(G)\le\Delta+1$ for every simple graph. Both Shannon's and Vizing's bounds are strengthened by the \emph{odd-set density}
\[
  \Gamma(G) = \max_{\substack{S\subseteq V\\ |S|\ge 3,\ |S|\text{ odd}}} \frac{2e_G(S)}{|S|-1},
\]
where $e_G(S)$ counts edges with both endpoints in $S$ (and an empty maximum is zero). Since any matching contains at most $(|S|-1)/2$ edges inside an odd vertex set $S$, every proper edge coloring uses at least $\ceil{\Gamma(G)}$ colors; by Edmonds' matching polytope theorem~\cite{Edmonds65}, $\max\{\Delta,\Gamma(G)\}$ is the exact fractional chromatic index $\chi'_f(G)$. Conjectured independently by Goldberg~\cite{Goldberg73} and Seymour~\cite{Seymour79} and proved by Chen, Jing, and Zang~\cite{ChenJZ25}, the Goldberg--Seymour theorem states that $\chi'(G)\le\max\{\Delta+1,\ceil{\Gamma(G)}\}$ for every loopless multigraph $G$.

Despite decades of work, linear time $O(m)$ remained open in all three settings, and deterministic $O(m\polylog\Delta)$ time remained open for Vizing's theorem.

\paragraph{Bipartite $\Delta$-edge coloring.}
Gabow~\cite{Gabow76} introduced Euler partitions to color bipartite multigraphs in $O(m\log\Delta)$ time when $\Delta$ is a power of two. Subsequent work by Gabow and Kariv~\cite{GabowK82} ($O(\min\{m\log^2 n, n^2\log n\})$), Cole and Hopcroft~\cite{ColeH82} ($O(m\log n)$ for simple graphs), Schrijver~\cite{Schrijver99} ($O(\Delta m)$), and Kapoor and Rizzi~\cite{KapoorR00} ($O(m\log\Delta)$ given a linear-time regular matching subroutine) led to the deterministic $O(m\log\Delta)$-time algorithm of Cole, Ost, and Schirra~\cite{ColeOS01} (see also Alon~\cite{Alon03}). Their bound rests on a linear-time perfect matching algorithm in regular bipartite multigraphs together with $\Theta(\log\Delta)$ levels of recursive degree halving. For twenty-five years, $O(m\log\Delta)$ has remained the fastest bound for bipartite $\Delta$-edge coloring---and indeed even for bipartite $(\Delta+1)$-edge coloring---whether deterministic or randomized. Removing the $\log\Delta$ factor requires avoiding $\Theta(\log\Delta)$ full-graph Euler-partition passes.

\paragraph{Shannon and density-sensitive multigraph coloring.}
Shannon's original proof~\cite{Shannon49} yields an $O(m(\Delta+n))$-time algorithm. When $\Delta$ is even, an Euler-partition reduction~\cite{KarloffS87} reduces $\floor{3\Delta/2}$-coloring to bipartite $(\Delta/2)$-coloring, giving deterministic $O(m\log\Delta)$ time via Cole, Ost, and Schirra~\cite{ColeOS01}; for general (including odd) $\Delta$, Dhawan~\cite{Dhawan24} gave a deterministic $O(\Delta^8 n\log n)$-time algorithm (and randomized $O(n)$ time for bounded $\Delta$), while Assadi, Behnezhad, Bhattacharya, Costa, Solomon, and Zhang~\cite{AssadiBBCSZ25} obtained randomized $O(m\log\Delta)$ time with high probability.

For the sharper palette $\max\{\ceil{\Gamma(G)},\floor{(1+\eps)\Delta}\}$, which approximates $\chi'(G)$ and matches the Goldberg--Seymour bound whenever odd-set density dominates, Kahn~\cite{Kahn96} established the asymptotic bound non-constructively via hard-core matching distributions. Algorithmically, Sanders and Steurer~\cite{SandersS08} gave an asymptotic approximation scheme achieving $\max\{(1+\eps)\Delta+1/\eps,\chi'_f(G)+3/\eps\}$ colors in $O(m(\Delta+n))$ time (and $\chi'(G)+\sqrt{9\chi'(G)/2}$ colors in $O(m\sqrt{\Delta}(\Delta+n))$ time), Iliopoulos and Sinclair~\cite{IliopoulosS20} gave a randomized polynomial-time algorithm matching Kahn's asymptotic bound even for list-edge coloring, and Chen, Jing, and Zang~\cite{ChenJZ25} proved $\chi'(G)\le\max\{\Delta+1,\ceil{\Gamma(G)}\}$ constructively in polynomial time. Even on simple graphs, where $\chi'(G)\in\{\Delta,\Delta+1\}$, linear-time $(1+\eps)\Delta$-edge coloring was known only via randomization~\cite{BhattacharyaCPS24,BernshteynD26}, whereas the fastest deterministic algorithm ran in $O(m\log n/\eps)$ time~\cite{ElkinK24}.

\paragraph{Vizing's theorem in simple graphs and multigraphs.}
Vizing's proof~\cite{Vizing64} (and its simplification by Misra and Gries~\cite{MisraG92}) runs in $O(mn)$ time, improved to $\tilde{O}(m\sqrt{n})$ by Arjomandi~\cite{Arjomandi82} and Gabow, Nishizeki, Kariv, Leven, and Terada~\cite{GabowNKLT85} (and $O(m\sqrt{n})$ by Sinnamon~\cite{Sinnamon19}). After four decades at $\tilde{O}(m\sqrt{n})$, a sequence of randomized improvements by Bhattacharya, Carmon, Costa, Solomon, and Zhang~\cite{BhattacharyaCCSZ24} ($\tilde{O}(mn^{1/3})$), Assadi~\cite{Assadi25} ($\tilde{O}(n^2)$), and Bhattacharya, Costa, Solomon, and Zhang~\cite{BhattacharyaCSZ25} ($\tilde{O}(mn^{1/4})$) yielded the randomized $O(m\log\Delta)$-time algorithm of Assadi, Behnezhad, Bhattacharya, Costa, Solomon, and Zhang~\cite{AssadiBBCSZ25} (building on the bounded-degree algorithm of Bernshteyn and Dhawan~\cite{BernshteynD25}), which also extends to $(\Delta+\mu)$-edge coloring of multigraphs in randomized $O(m\log\Delta)$ time.

All of these randomized algorithms rely on sublinear-time subroutines that appear inherently randomized. Recently, Assadi, Behnezhad, Bhattacharya, Costa, Solomon, and Zhang~\cite{AssadiBBCSZ26} bypassed sublinear subroutines via deterministic color-type sparsification to obtain a deterministic $(\Delta+1)$-edge-coloring algorithm for simple graphs in $m\cdot 2^{O(\sqrt{\log\Delta})}\log n$ time (extended to multigraphs at the same almost-linear rate by Costa~\cite{Costa25}). Breaking the $2^{\Theta(\sqrt{\log\Delta})}$ barrier to achieve deterministic $O(m\polylog\Delta)$ time remained open for both simple graphs and multigraphs.

\Needspace{8\baselineskip}
\subsection{Our results}\label{sec:results}

We work on the sequential word RAM with $\Theta(\log(2+m))$-bit words (equivalently $\Theta(\log(2+n))$-bit words whenever $m\le n^{O(1)}$); Section~\ref{sec:prelim} specifies the model and input/output conventions in full. Throughout the introduction, we assume without loss of generality that $G$ is nonempty and has no isolated vertices (otherwise isolated vertices are discarded in $O(1+n)$ preprocessing time, and our proofs in Sections~\ref{sec:prelim}--\ref{sec:vizing-analysis} track the additive $1+n$ term explicitly). Table~\ref{tab:results} summarizes our main results and compares them with the previous best deterministic and randomized bounds.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{2.8pt}
\newcommand{\two}[2]{\begin{tabular}[c]{@{}l@{}}#1\\#2\end{tabular}}
\begin{tabular}{@{}l l l l l@{}}
\toprule
Graph class & Colors & Type & Previous best & This paper \\
\midrule
\multirow{2}{*}{Bipartite} & \multirow{2}{*}{$\Delta$} & Det. &
  \multirow{2}{*}{$O(m\log\Delta)$~\cite{ColeOS01}} & --- \\
& & Rand. &
  & $O(m)$ w.h.p.\ (Thm.~\ref{thm:bipartite}) \\
\midrule
\multirow{2}{*}{Multigraphs} & \multirow{2}{*}{$\floor{3\Delta/2}$} & Det. &
  $O(\min\{m(\Delta+n),\,\Delta^8 n\log n\})$~\cite{Shannon49,Dhawan24} & \multirow{2}{*}{$O(m)$ (Thm.~\ref{thm:shannon})} \\
& & Rand. &
  $O(m\log\Delta)$~\cite{AssadiBBCSZ25} & \\
\midrule
\multirow{2}{*}{Multigraphs} & \multirow{2}{*}{\two{$\max\{\ceil{\Gamma(G)},$}{$\floor{(1+\eps)\Delta}\}$}} & Det. &
  \multirow{2}{*}{$O(m(\Delta+n))$ ($+O(1/\eps)$)~\cite{SandersS08}; $\poly(n,m)$~\cite{ChenJZ25,IliopoulosS20}} & \multirow{2}{*}{$O_\eps(m)$ (Thm.~\ref{thm:shannon})$^\dagger$} \\
& & Rand. &
  & \\
\midrule
\multirow{2}{*}{Simple} & \multirow{2}{*}{\two{$\max\{\Delta+1,$}{$\floor{(1+\eps)\Delta}\}$}} & Det. &
  $O(m\log n/\eps)$~\cite{ElkinK24} & $O_\eps(m)$ (Cor.~\ref{cor:simple-eps}) \\
& & Rand. &
  $O_\eps(m)$~\cite{BernshteynD26} & --- \\
\midrule
\multirow{2}{*}{\two{Simple /}{Multigraphs}} & \multirow{2}{*}{\two{$\Delta+1$ /}{$\Delta+\mu$}} & Det. &
  $m\cdot 2^{O(\sqrt{\log\Delta})}\log n$~\cite{AssadiBBCSZ26,Costa25} & $O(m\log^{12}(2+\Delta))$ (Thm.~\ref{thm:vizing}) \\
& & Rand. &
  $O(m\log\Delta)$~\cite{AssadiBBCSZ25} & --- \\
\bottomrule
\end{tabular}
\caption{Comparison of deterministic and randomized running times for edge coloring on graphs with $n$ vertices, $m$ edges, maximum degree $\Delta$, and maximum multiplicity $\mu$. All our bounds hold on the word RAM and include preprocessing and explicit output; Theorem~\ref{thm:bipartite} is Las Vegas. An entry centered across both sub-rows is deterministic and applies to both models. $^\dagger$Holds for $\Delta\ge\Delta_0(\eps)$; the algorithm always uses at most $\floor{3\Delta/2}$ colors. A dash (---) indicates no improvement over the previous best bound in that model.}
\label{tab:results}
\end{table}

Our first theorem gives a linear-time Las Vegas algorithm for bipartite $\Delta$-edge coloring with high probability.

\begin{theorem}[Linear-time bipartite edge coloring]\label{thm:bipartite}
There is a Las Vegas algorithm that, given any bipartite multigraph $G$ with $m$ edges and maximum degree $\Delta$ (a bipartition need not be supplied), always terminates and outputs a proper $\Delta$-edge coloring of $G$. For every fixed $c\ge 1$, there is a constant $C_c$ such that on every input with $m\ge 2$, the running time $T$ satisfies
\[
  \Prb\bigl[T > C_c m\bigr] \le m^{-c}.
\]
The same algorithm works for all $c\ge 1$. Its expected running time is $O(m)$, and its worst-case running time on every run is $O(m\log(2+\Delta))$.
\end{theorem}

Our second theorem gives a deterministic linear-time algorithm for Shannon's bound on all loopless multigraphs and, simultaneously, a deterministic linear-time asymptotic $(1+\eps)$-approximation to the chromatic index that matches the odd-set lower bound $\ceil{\Gamma(G)}$ exactly whenever odd-set density exceeds $(1+\eps)\Delta$.

\begin{theorem}[Deterministic linear-time Shannon and density-sensitive coloring]\label{thm:shannon}
There is a deterministic algorithm that, given any loopless multigraph $G$ with $m$ edges and maximum degree $\Delta$, computes a proper $\floor{3\Delta/2}$-edge coloring of $G$ in worst-case time $O(m)$.

Moreover, for every fixed $\eps\in(0,1/2)$, there is a threshold $\Delta_0(\eps)$ and a deterministic algorithm running in worst-case time $O_\eps(m)$ that always outputs a proper $\floor{3\Delta/2}$-edge coloring of $G$ and, whenever $\Delta\ge\Delta_0(\eps)$, uses at most
\[
  \max\bigl\{\ceil{\Gamma(G)},\,\floor{(1+\eps)\Delta}\bigr\}
\]
colors.
\end{theorem}

The first statement of Theorem~\ref{thm:shannon} is an immediate special case of the second (e.g., setting $\eps=1/4$, where for $\Delta\ge 4$ every triple has at most $\floor{3\Delta/2}$ edges and every odd set of size at least $5$ has density at most $5\Delta/4$, so $\max\{\ceil{\Gamma(G)},\floor{5\Delta/4}\}\le\floor{3\Delta/2}$).

Our third theorem breaks the $2^{\Theta(\sqrt{\log\Delta})}$ barrier for deterministic Vizing coloring, achieving polylogarithmic overhead in $\Delta$ alone for both simple graphs and arbitrary loopless multigraphs.

\begin{theorem}[Deterministic near-linear Vizing coloring]\label{thm:vizing}
There is a deterministic algorithm that, given any loopless multigraph $G$ with $m$ edges, maximum degree $\Delta$, and maximum multiplicity $\mu$, computes a proper $(\Delta+\mu)$-edge coloring of $G$ in worst-case time
\[
  O\bigl(m\log^{12}(2+\Delta)\bigr).
\]
In particular, every simple graph is properly $(\Delta+1)$-edge colored deterministically in worst-case time $O(m\log^{12}(2+\Delta))$.
\end{theorem}

Combining Theorems~\ref{thm:shannon} and~\ref{thm:vizing} removes the large-degree requirement for deterministic $(1+\eps)\Delta$-edge coloring of simple graphs: for $\Delta\ge\Delta_0(\eps)$ we run Theorem~\ref{thm:shannon} (since $\Gamma(G)\le\Delta+1$ on simple graphs), while for $\Delta<\Delta_0(\eps)$ Theorem~\ref{thm:vizing} computes a $(\Delta+1)$-edge coloring in $O(m\log^{12}(2+\Delta_0(\eps)))=O_\eps(m)$ time.

\begin{corollary}[Deterministic linear-time $(1+\eps)\Delta$-coloring of simple graphs]\label{cor:simple-eps}
For every fixed $\eps\in(0,1/2)$, there is a deterministic algorithm that, given any simple graph $G$ with $m$ edges and maximum degree $\Delta$, computes a proper $\max\{\Delta+1,\floor{(1+\eps)\Delta}\}$-edge coloring of $G$ in worst-case time $O_\eps(m)$. In particular, whenever $\Delta\ge 1/\eps$, it computes a proper $\floor{(1+\eps)\Delta}$-edge coloring deterministically in $O_\eps(m)$ time.
\end{corollary}

\subsection{Technical overview}\label{sec:overview}

We sketch the main ideas behind each of our three theorems below.

\subsubsection{Bipartite \texorpdfstring{$\Delta$}{Delta}-edge coloring in linear time with high probability (Theorem~\ref{thm:bipartite})}

\paragraph{Reduction to sparse power-of-two regular instances.}
In Gabow's Euler-partition method~\cite{Gabow76}, a $2^k$-regular bipartite multigraph is colored by $k$ rounds of balanced halving in $O(mk)$ time. Using Alon's compact regularization~\cite{Alon03}, regular factor extraction via Cole, Ost, and Schirra's linear-time regular perfect matching~\cite{ColeOS01}, and an offset version of the Raikov--St\"ohr / Shatrovskii thin-basis digit partition~\cite{Nathanson09}, we first reduce any bipartite multigraph in deterministic $O(m)$ time to $O(1+\sqrt{\log(2+m)})$ power-of-two regular subproblems of total size $O(m)$, each having vertex count $v\ge N^{1/4}$ where $N$ is its edge count. Subproblems with $N<(2+m)^{1/2}$ or bounded degree are small enough to solve directly by Euler halving in $O(m)$ total time.

\paragraph{Random splits, sparse reserves, and deferred exposure.}
To avoid scanning all edges at every level of the binary splitting tree of a large $D$-regular subproblem, each edge receives a uniform random binary route down the tree (assigning a tentative $\pm 1$ split direction at each level). To correct the resulting random degree imbalances without moving ordinary edges, each edge is independently \emph{released} (declared free) at most once along its route, forming a sparse \emph{reserve} subgraph at its release node. Correcting the ordinary imbalance reduces to finding a fractional flow of edge loads in $[-1,1]$ on the reserve subgraph canceling the ordinary vertex imbalances, followed by dyadic Euler rounding to $\{-1,+1\}$.

First, if $D$ exceeds a polylogarithmic threshold $U_0=\polylog(N)$, an initial reduction brings the degree down to $U_0$ in linear time by releasing a $1/\polylog(N)$ fraction of edges at each level and diffusing imbalances on a word-RAM adaptation of Saranurak and Wang's expander decomposition~\cite{SaranurakW19} (replacing the real-valued random unit vectors of Khandekar, Rao, and Vazirani~\cite{KhandekarRV09} with exact integer $\pm 1$ sign vectors).

From $U_0$ down to a constant base degree, we partition degrees into $O(\log^* N)$ rapidly shrinking intervals and group edges according to the interval of their release depth (plus one final non-releasing group), processing groups in decreasing interval order. Because the reserve graphs at all nodes in earlier intervals are already fixed before a later group is processed, we precompute the initial transport partitions at earlier nodes and compute common vertex refinements along root-to-leaf paths. Each edge of the later group tests in $O(1)$ time whether its endpoints stay in the same refined class at the bottom of the earlier intervals, climbing upward only when it actually crosses a cut. The entire pass across all $\log U_0$ depths therefore touches each edge only $O(1)$ times in expectation and with high probability.

\paragraph{Sparse transport and nested LLL amplification.}
At a node of nominal degree $r$, routing random imbalances of size $\tilde O(\sqrt{r})$ through a sparse reserve graph of degree $s_0\approx r^{0.7}$ must not scan all $r$ ordinary edges repeatedly. We build a fixed hierarchy of contracted quotient graphs whose vertex counts drop super-polynomially from level to level. At each level, we evaluate short random-walk lengths to find one minimizing the cut count of an entropy-potential partition of the reserve, decompose small high-return pieces via a parameterized local expander decomposition, and route remaining demands via pruned conditional-return walks. Computing the reverse leg of a conditional-return walk by pairing exact forward walks with rounded turn densities and exact backward propagation avoids denominator blowup from tiny return probabilities.

Because the bottom-level transport tests fail with probability only $\exp(-u_0^{\Omega(1)})$ rather than $1/\poly(N)$, we amplify failure probabilities up the hierarchy using nested Moser--Tardos resampling tables~\cite{MoserT10} analyzed by chronological witness DAGs~\cite{HaeuplerH17}. Simulating an entire lower-level run inside a higher-level test would multiply locality radii across levels. Instead, at each nonfinal level we run a short prefix of synchronous local-minimum resampling rounds---producing an early \emph{snapshot} tested by the next level---followed by rounds of deterministic local maximal independent set (simulating the bit phases of Rozho\v{n} and Ghaffari~\cite{RozhonG20} on the active conflict graph). Next-level bad events forbid large collectible witness DAGs, snapshot discrepancies, crowded resampling neighborhoods, and scheduling identifier collisions, driving error probabilities down inductively across arbitrarily many levels while keeping every event's metric diameter a tiny fraction of its probability weight.

\paragraph{Bounded local replay and simultaneous concentration.}
Replaying a level-$i$ computation after a rare level-$(i+1)$ resampling can explore an entire connected component of violated tests, whose worst-case size breaks high-probability concentration even when its expectation is tiny. We control this in two ways:
\begin{enumerate}
  \item \emph{Deterministic replay switch:} Differential local replay searches outward in a doubling metric ball around the edited footprint, but whenever the ball radius would exceed a polynomial threshold in the current scale, the algorithm abandons differential exploration and reconstructs the affected histories directly from the two input configurations within the deterministic full-run dependency radius. The switch triggers with exponentially small probability (paying for its larger deterministic cost in expectation), while bounding every single outcome's sensitivity radius polynomially in the scale.
  \item \emph{Separate final-level budget and uniform walk-length concentration:} At the top level of the hierarchy, we omit local MIS and run a fixed number of local-minimum rounds sufficient to push per-site failure below $N^{-50}$. Because each round expands dependency radius by only a small fraction of an event weight, the end-to-end sensitivity radius through the top level is at most $0.001\ln N$. Grouping all remaining randomness into independent site tapes, McDiarmid's inequality concentrates total sparse work within $v^{2/3}$ with failure probability $\exp(-v^{1/3}/N^{0.004})$. Taking a union bound over all $N^{o(1)}$ candidate walk-length vectors allows us to select the cut-minimizing walk lengths adaptively without breaking concentration.
\end{enumerate}

\subsubsection{Deterministic linear-time Shannon and density-sensitive coloring (Theorem~\ref{thm:shannon})}

\paragraph{Two-pass sparse degree reduction and two-star tabulation.}
The main subroutine behind Theorem~\ref{thm:shannon} is a deterministic linear-time binning procedure that partitions any loopless multigraph of degree at most $P=\Theta(\Delta)$ into $b\approx P/K$ edge-disjoint bins of constant maximum degree at most $K$, while keeping every parallel pair's multiplicity $w$ within $w/b + \eta K$ in each bin.

We orient the graph evenly into a bipartite multigraph of degree $d_0=\ceil{P/2}$ and apply a deterministic single-pass sparse splitting procedure twice. In one pass at degree bound $d$, we sort left stars by opposite endpoint, partition left and right stars into contiguous chunks of size $\floor{d/\log^2 d}$, and group edges using a two-sided binary-prefix scheme on incidence ranks so that every chunk--group intersection has size at most $\polylog(d)$ and the total number of intersections is $O((M+d)/\polylog(d))$. Across $\log p$ halving levels (reducing degree from $d$ to $\polylog(d)$), we assign group signs greedily to minimize squared imbalance on high-degree chunks and repair only the sparse set of imbalanced chunks via dyadic divergence sweeps and trail rounding, detaching repaired edges into singletons so surviving groups move intact.

Two passes reduce the piece degree bound to $O(\poly(\log\log\Delta))$. Instead of iterating $\log^*\Delta$ times, we stop after two passes and assign edges to labels using a \emph{precomputed lookup table} indexed by the complete load vectors of both endpoints (chunked to degree $h=O(\poly(\log\log\Delta))$). Because $h=o(\log\Delta)$, every pair of load vectors fits into a single machine word and constructing the entire $2^{O(h)}$-entry table takes $\Delta^{o(1)}=o(m)$ time.

\paragraph{High-moment potential and distance-interpolated boundary repair.}
To ensure the local two-star table rarely freezes a vertex (when a small constant fraction of its labels reach capacity), we assign each vertex a rational potential summing binomial tail probabilities over its labels, subtract a small linear time allowance to create negative drift, and raise the positive excess to a high constant power. Choosing the available label minimizing the sum of the two endpoints' potentials freezes only an $O(q^{-r})$ fraction of vertices (where $q$ is the number of labels). Because recoloring the radius-$R$ neighborhoods of frozen vertices naively could exceed capacities just outside, we interpolate by distance from the frozen set: an edge retains its greedy label with fractional weight increasing linearly from $0$ at frozen vertices to $1$ at distance $R$. Rounding retention weights to $\{0,1\}$ separately per old label along bipartite trails loses less than $1$ edge per label at each vertex, and redistributing the unretained subgraph evenly via Gabow's balanced binary splits spreads the combined $O(q)$ rounding loss back across all $q$ labels.

\paragraph{Odd-set contraction, bounded-dependence hard-core matchings, and derandomization.}
To achieve $\max\{\ceil{\Gamma(G)},\floor{(1+\eps)\Delta}\}$ colors in $O_\eps(1)$ phases (each reducing maximum degree by a constant factor $1-\Omega(1/K)$), we combine three deterministic steps on top of the binning procedure:
\begin{enumerate}
  \item \emph{Linear-time odd-set contraction and expansion:} Before binning at degree scale $P_i$, we repeatedly contract maximizing odd sets of density exceeding $(1+\kappa)P_i$, which necessarily have constant size $O(1/\kappa)$ and induce connected subgraphs of the bounded-degree graph of high-multiplicity pairs. To expand a contracted set $S$ in reverse order, we invoke the Goldberg--Seymour theorem~\cite{ChenJZ25} existentially on the constant-vertex graph formed on $S$ plus one boundary vertex, and construct an optimal coloring in $O_\kappa(P_i)$ time by solving a fixed-dimensional matching-multiplicity integer linear system via bounded-support linear algebra.
  \item \emph{Bounded-dependence hard-core matching rule:} On each constant-degree bin $J$ with $\Delta(J)\le K$ and $\Gamma(J)\le(1+\delta)K$, we adapt Kahn's hard-core matching method~\cite{Kahn96,KahnK97,AminiEH13,IliopoulosS20}. We give a self-contained bounded-degree proof of the activity upper bound, calibrate log-activities on a finite rational grid in deterministic linear time via potential descent using contracting local tree recursions, establish a uniform residual covariance bound via recursive vertex-deletion coupling, and truncate a random-order approximate conditional sampler at bounded descending-path depth so every edge's selection depends on a constant-size neighborhood of independent bit-strings.
  \item \emph{Constant-list derandomization and signed Euler-tour halving:} Coloring the bounded-degree conflict graph of those local bit-strings converts the matching distribution in every bin into a constant-length list of valid matchings whose uniform distribution matches the sampler's marginals (each at least $(1-4\delta)/K$). Pairing matchings across all bins simultaneously reduces each pair to alternating cycles and paths, whose endpoint-coverage parity constraints form an auxiliary multigraph with ``same/different'' edge tags; traversing a single Euler tour per component halves all lists while losing at most $1$ coverage per vertex per round (total loss less than $2$ across all halvings).
\end{enumerate}
Once the residual degree drops to $\Theta(\eps\Delta)$, we bin and color the remainder with $O(\eps\Delta)$ colors and expand contractions backward. For bounded degrees $\Delta<\Delta_0(\eps)$, we finish in deterministic linear time by reducing odd-degree multigraphs to bipartite coloring via a greedy maximal matching, Cole--Ost--Schirra~\cite{ColeOS01}, and a linear-time $3$-edge-coloring lemma for multigraphs whose degree-$3$ vertices form an independent set.

\subsubsection{Deterministic near-linear Vizing coloring (Theorem~\ref{thm:vizing})}

\paragraph{Four-way palette recursion with color retirement and reusable reservations.}
Following the u-fan framework of Assadi et al.~\cite{AssadiBBCSZ25,AssadiBBCSZ26} and Costa~\cite{Costa25}, we maintain separable u-fans (two uncolored edges sharing a center with one reserved missing color at the center and a common reserved missing color at both leaves) and recursively shrink the color palette until direct activation handles each ordered color pair at the leaves of the recursion tree. In~\cite{AssadiBBCSZ26}, each recursive node branches into $2^{\Theta(\sqrt{\log\Delta})}$ children to keep obstructions small, incurring a $2^{O(\sqrt{\log\Delta})}$ overhead.

To reduce the branching factor to $4$ (giving recursion depth $O(\log\Delta)$), each transfer moves nearly a quarter of the parent's waiting fans into a quarter-sized child palette, recurses, and returns surviving unactivated fans to the parent's waiting pool. Late in a transfer, fans already placed in earlier groups and columns obstruct the remaining candidates. We avoid this by \emph{retiring colors} as the transfer advances:
\begin{itemize}
  \item Once a group of target center colors finishes all of its quota installments, any waiting fan whose center already lies in that finished group becomes \emph{automatic} and can be assigned to any active quota without flipping a center path. Removing finished groups from all subsequent center maps reduces the preimage multiplicity in direct proportion to the shrinking untreated population.
  \item Likewise, any waiting fan whose leaf color already lies in a finished leaf column receives a free singleton slot with no leaf flip, while remaining leaf colors map onto the current column with discounted preimage multiplicity.
\end{itemize}
Because preimage multiplicities fall in proportion to the remaining population, obstructions stay strictly below the surviving candidate supply throughout the transfer, enabling constant branching factor $4$.

\paragraph{Doubling prices, cyclic-shift multi-maps, and variable-length leaf batching.}
Within each column, we track the squared-deficit potential across the active quota installments and execute leaf portions in batches whose portion size scales with the dyadic deficit stage, spending slightly more per batch in early stages with few batches while keeping boundary damage summable in late stages. On the center side, we maintain a separate bijection per active quota chosen by cyclic shifts of color blocks such that any two distinct source blocks collide in \emph{at most one} active quota. Modifying a candidate therefore changes the combined rejection score across all active quotas by only $O(1)$ times the portion size, allowing each map to be rebuilt lazily only when its error counter exhausts its budget.

To convert candidate supply into balanced quota progress online without over-committing any single quota, we charge each quota a price that doubles after every fixed block of commitments. Combined with a chunked $2$--$3$ tree path structure supporting logarithmic-time splits, global color-size variation accounting across the $4$-way tree, a partial-coloring Euler recursion leaving $O(m/\Delta)$ uncolored edges per level (following~\cite{AssadiBBCSZ25}), and a deterministic $O(m\log q)$-time sparse-completion routine (extending multi-step Vizing chains~\cite{BernshteynD25,Dhawan24} via $5$-color infrequent reserve preparations and exceptional-run jump indices), each completion round reduces uncolored edges by an $\Omega(1/\log(2+\Delta))$ factor in $O(m\log^{10}(2+\Delta))$ time, yielding $O(m\log^{12}(2+\Delta))$ time overall.

\subsection{Further related work}\label{sec:related}

Beyond the sequential static algorithms discussed above, edge coloring and related edge-partitioning problems have seen rapid progress across parallel, distributed, dynamic, online, and streaming models.

\paragraph{Parallel edge coloring.}
Karloff and Shmoys~\cite{KarloffS87} gave early parallel ($\mathsf{NC}$ and $\mathsf{RNC}$) algorithms for $(1+\eps)\Delta$- and Shannon-type edge coloring via Euler partitions and balanced degree splitting. Determining whether Vizing's $(\Delta+1)$-edge coloring admits a polylogarithmic-depth parallel algorithm remained a prominent open problem in parallel complexity for decades. Very recently, Chae, Giliberti, Hajiaghayi, Lee, Lee, Park, and Yun~\cite{ChaeGHLLPY26} resolved this question by showing that $(\Delta+1)$-edge coloring lies in $\mathsf{RNC}$ and deterministic $\mathsf{Quasi\text{-}NC}$ via a deterministic $\mathsf{NC}$ reduction to weighted perfect matching.

\paragraph{Distributed edge coloring.}
In the $\mathsf{LOCAL}$ model, Ghaffari, Kuhn, Maus, and Uitto~\cite{GhaffariKMU18} gave the first polylogarithmic-round deterministic algorithms beating the greedy $2\Delta-1$ bound, obtaining $(1+o(1))\Delta$ colors for $\Delta=\tilde{\Omega}(\log n)$ and $\floor{3\Delta/2}$ colors in general. Bernshteyn~\cite{Bernshteyn22} introduced multi-step Vizing chains to obtain the first deterministic $\poly(\Delta,\log n)$-round $\mathsf{LOCAL}$ algorithm for $(\Delta+1)$-edge coloring, and Christiansen~\cite{Christiansen23} strengthened the augmenting-subgraph size bound to $O(\Delta^7\log n)$, establishing a constructive local version of Vizing's theorem. For $\Delta+o(\Delta)$ colors, Davies~\cite{Davies23} obtained $\poly(\log\log n)$-round algorithms via improved distributed Lov\'asz Local Lemma routines. Recently, Brandt, Narayanan, and Nolin~\cite{BrandtNN26} extended deterministic $\poly(\Delta,\log n)$-round $(\Delta+1)$-edge coloring from $\mathsf{LOCAL}$ to the bandwidth-restricted $\mathsf{CONGEST}$ model.

\paragraph{Dynamic, online, and streaming edge coloring.}
In the fully dynamic model, Duan, He, and Zhang~\cite{DuanHZ19} maintained a $(1+\eps)\Delta$-edge coloring with $\polylog n$ amortized update time for $\Delta=\Omega(\log^2 n/\eps^2)$. Bhattacharya, Costa, Panski, and Solomon~\cite{BhattacharyaCPS24} improved the update time to $O_\eps(1)$ for $\Delta=\Omega_\eps(\polylog n)$ (also yielding a randomized static $O_\eps(m)$-time $(1+\eps)\Delta$-edge coloring for large $\Delta$, later extended to all $\Delta\ge 1/\eps$ by Bernshteyn and Dhawan~\cite{BernshteynD26}). Deterministically, Christiansen~\cite{Christiansen26} obtained the first subpolynomial-update-time dynamic algorithm beating $2\Delta-1$ colors, maintaining a $(1+\eps)\Delta$-edge coloring in $2^{\tilde{O}_{\log(1/\eps)}(\sqrt{\log n})}$ amortized update time via a dynamic hierarchy of degree-splitters. In the online adversarial edge-arrival model, Blikstad, Svensson, Vintan, and Wajc~\cite{BlikstadSVW24} resolved the Bar-Noy--Motwani--Naor conjecture by achieving randomized $(1+o(1))\Delta$-edge coloring for $\Delta=\omega(\log n)$, and subsequently established sharp degree thresholds for both deterministic ($\Delta=\omega(\log n)$) and randomized ($\Delta=\omega(\sqrt{\log n})$) online $(1+o(1))\Delta$-edge coloring~\cite{BlikstadSVW25}. In the single-pass graph streaming model, Behnezhad and Saneian~\cite{BehnezhadS24} gave the first sublinear-space $O(\Delta)$-edge coloring algorithm, using $\tilde{O}(n\sqrt{\Delta})$ space.

\paragraph{Graph arboricity and edge partitioning.}
Edge coloring partitions the edge set into the minimum number of matchings (degree-$1$ forests), and is closely related to the \emph{arboricity} problem of partitioning the edges of a multigraph into the minimum number of forests. Just as the odd-set density $\Gamma(G)$ governs the Goldberg--Seymour bound for edge coloring, Nash-Williams' theorem characterizes arboricity via maximum subgraph density. Very recently, Gholami, Hajiaghayi, JafariRaviz, Kaviani, Mohammadkhani, and Shahrezaei~\cite{GholamiHJKMS26} gave a deterministic $m^{1+o(1)}$-time algorithm that computes the exact arboricity and constructs an optimal forest partition of any loopless multigraph, paralleling the drive toward near-linear-time deterministic decompositions in multigraph edge coloring.

\subsection{Organization of the paper}\label{sec:org}

Section~\ref{sec:prelim} establishes the computational model, notation, and shared Euler-partition and relabeling primitives.
Sections~\ref{sec:bip-reduction}--\ref{sec:bip-replay} prove Theorem~\ref{thm:bipartite} (linear-time bipartite $\Delta$-edge coloring with high probability).
Sections~\ref{sec:shannon-base}--\ref{sec:shannon-density} prove Theorem~\ref{thm:shannon} (deterministic linear-time Shannon and density-sensitive multigraph edge coloring).
Sections~\ref{sec:vizing-prep}--\ref{sec:vizing-analysis} prove Theorem~\ref{thm:vizing} (deterministic $O(m\log^{12}(2+\Delta))$-time Vizing coloring for multigraphs and simple graphs), and together with Theorem~\ref{thm:shannon} yield Corollary~\ref{cor:simple-eps}.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Graphs, multigraphs, and colorings.}
Throughout the paper, a \emph{multigraph} $G=(V,E)$ is undirected and loopless, with vertex set $V=[n]=\{1,\dots,n\}$ ($n\ge 0$, with $[0]=\emptyset$) and a finite list $E$ of $m=|E|$ edge occurrences, where parallel copies joining the same unordered pair $\{u,v\}$ appear as separate entries with distinct edge identifiers. The \emph{degree} $d_G(v)$ of a vertex $v\in V$ counts all incident edge occurrences, and $\Delta=\Delta(G)=\max_{v\in V} d_G(v)$ denotes the maximum degree (with $\Delta=0$ when $m=0$). The \emph{multiplicity} of an unordered pair $\{u,v\}$ is the number of edge occurrences between $u$ and $v$, and $\mu=\mu(G)$ is the maximum multiplicity over all pairs (with $\mu=0$ when $m=0$). A \emph{simple graph} is a multigraph with $\mu\le 1$. For an orientation of $G$, we write $d^+(v)$ and $d^-(v)$ for the out-degree and in-degree of $v$, respectively.

A \emph{proper $q$-edge coloring} of $G$ assigns each edge occurrence $e\in E$ a color in $[q]=\{1,\dots,q\}$ such that any two edge occurrences sharing an endpoint receive distinct colors. For an empty edge list ($m=0$), the empty coloring is returned. The \emph{chromatic index} $\chi'(G)$ is the minimum $q$ for which a proper $q$-edge coloring exists. For $S\subseteq V$, let $e_G(S)$ denote the number of edge occurrences with both endpoints in $S$, and define the \emph{odd-set density}
\[
  \Gamma(G) = \max_{\substack{S\subseteq V\\ |S|\ge 3,\ |S|\text{ odd}}} \frac{2e_G(S)}{|S|-1},
\]
with the convention that an empty maximum is zero.

\paragraph{Logarithms and asymptotic conventions.}
Throughout the paper, $\log x$ denotes the base-$2$ logarithm $\log_2 x$, and $\ln x$ denotes the natural logarithm $\log_e x$. The iterated logarithm $\log^* x$ is the least nonnegative integer $k$ such that applying $\log_2$ iteratively $k$ times to $x$ yields a value at most $1$. For a nonnegative integer $k$, $[k]=\{1,\dots,k\}$ (empty for $k=0$).

\paragraph{Model of computation.}
All algorithms run on a sequential word RAM with word length $w = \Theta(\log(2+n+m))$ bits, sufficient to address the explicit input edge list and working memory (which is linear in Theorems~\ref{thm:bipartite} and~\ref{thm:shannon}, and $O(n+m\log^{O(1)}(2+\Delta))$ in Theorem~\ref{thm:vizing}); whenever $m\le n^{O(1)}$, this coincides with $\Theta(\log(2+n))$-bit words. Standard unit-cost word operations include integer addition, subtraction, multiplication, integer division, comparisons, bit shifts, and bitwise Boolean operations. For the randomized algorithm of Theorem~\ref{thm:bipartite}, the machine additionally supports unit-cost draws of independent uniform $w$-bit random words. Running times include all preprocessing, table construction, and explicit output of one color per edge-list entry.

\paragraph{Sparse scratch arrays and compact relabeling.}
To process a subgraph $H$ with $r$ edges inside an $n$-vertex graph in $O(1+r)$ time (without spending $O(n)$ time per subgraph), we maintain a single pre-allocated zeroed vertex array of length $n$. Scanning the edge list of $H$, each newly visited endpoint receives the next compact identifier in $\{1,\dots,v_H\}$ (with $v_H\le 2r$), its original identifier is recorded, and after processing $H$ only the $v_H$ touched entries are reset to zero. Similarly, sorting $r$ constant-length tuples whose coordinates lie in $\{0,\dots,R\}$ uses counting sort (radix sort) in $O(1+r+R)$ time.

\paragraph{Balanced orientations and Gabow's Euler partitions.}
We repeatedly use two classical linear-time operations based on Eulerian trails~\cite{Gabow76}.

\begin{lemma}[Balanced orientation and balanced bipartite split]\label{lem:euler-basic}
Let $G=(V,E)$ be a loopless multigraph with $n$ vertices and $m$ edges.
\begin{enumerate}
  \item \textup{(Balanced orientation.)} In deterministic $O(1+n+m)$ time, one can orient every edge of $G$ so that $|d^+(v)-d^-(v)|\le 1$ for every $v\in V$.
  \item \textup{(Balanced bipartite split.)} If $G$ is bipartite, then in deterministic $O(1+n+m)$ time one can partition $E$ into two edge-disjoint subgraphs $G_1,G_2$ such that $|d_{G_1}(v)-d_{G_2}(v)|\le 1$ for every $v\in V$. Consequently, for any integer $k\ge 0$, if $G$ is a bipartite multigraph with $\Delta(G)\le 2^k$, iterating this split $k$ times produces a proper $2^k$-edge coloring of $G$ in deterministic $O(1+n+m(1+k))$ time.
\end{enumerate}
\end{lemma}
\begin{proof}
For part (1), attach a dummy vertex $z$ with one edge to every odd-degree vertex of $G$. Every vertex in the resulting multigraph $G'$ has even degree. At each vertex, pair its incident edges arbitrarily, and follow unused edges to trace edge-disjoint closed trails covering $E(G')$, orienting each trail consistently in one direction. Deleting $z$ and its incident edges leaves $|d^+(v)-d^-(v)|\le 1$ at every $v\in V$.

For part (2), pair incident edges arbitrarily at every vertex of $G$, leaving one edge unpaired at each odd-degree vertex. These pairings decompose $E$ into edge-disjoint open trails (starting and ending at odd-degree vertices) and closed trails. Because $G$ is bipartite, every closed trail has even length. Assigning edges alternately to $G_1$ and $G_2$ along each trail yields $|d_{G_1}(v)-d_{G_2}(v)|\le 1$ at every vertex. For $\Delta(G)\le 2^k$, iterating $k$ times---discarding empty subgraphs at every level, relabeling nonempty subgraphs compactly, and accumulating each edge's $k$-bit color index in $[2^k]$---computes a proper $2^k$-edge coloring in $O(1+n+m(1+k))$ time.
\end{proof}

\paragraph{Dyadic Euler rounding.}
A closely related operation rounds fractional dyadic edge weights on a bipartite multigraph (or signed flows on a directed multigraph) to integers while changing every vertex sum by less than one unit.

\begin{lemma}[Dyadic Euler rounding]\label{lem:dyadic-round}
Let $G=(V,E)$ be a multigraph with an integer $t\ge 0$ and edge weights $w_e\in 2^{-t}\Z$ for $e\in E$, assuming each scaled integer $2^t w_e$ fits in $O(1)$ machine words.
\begin{enumerate}
  \item \textup{(Directed divergence-preserving rounding.)} Suppose every edge $e\in E$ is oriented, and define the divergence $\divg_w(v)=\sum_{e\text{ out of }v}w_e-\sum_{e\text{ into }v}w_e$. In deterministic $O(1+n+m(1+t))$ time, one can round each $w_e$ to an integer $w'_e\in\{\floor{w_e},\ceil{w_e}\}$ such that $|\divg_{w'}(v)-\divg_w(v)|<1$ for every $v\in V$. In particular, if $\divg_w(v)\in\Z$, then $\divg_{w'}(v)=\divg_w(v)$.
  \item \textup{(Bipartite unsigned rounding.)} Suppose $G$ is bipartite and $w_e\in[0,1]\cap 2^{-t}\Z$ for every $e\in E$. In deterministic $O(1+n+m(1+t))$ time, one can round each $w_e$ to $w'_e\in\{0,1\}$ (leaving integral weights unchanged) such that $\bigl|\sum_{e\ni v}(w'_e-w_e)\bigr|<1$ for every $v\in V$.
\end{enumerate}
Moreover, in both parts, if the set $F\subseteq E$ of edges with non-integral initial weights is given explicitly together with a pre-allocated zeroed vertex array on $V$, the rounding touches only edges in $F$ and runs in deterministic $O(1+|F|(1+t))$ time via compact relabeling.
\end{lemma}
\begin{proof}
We proceed in $t$ passes for $j=t,t-1,\dots,1$, maintaining weights in $2^{-j}\Z$ inside $[\floor{w_e},\ceil{w_e}]$ (and hence inside $[0,1]$ in part~(2), leaving integral weights fixed) by perturbing every odd multiple of $2^{-j}$ by $\pm 2^{-j}$. Let $F_j\subseteq E$ be the set of edges whose current weight is an odd multiple of $2^{-j}$.

For part (1), pair incidences of $F_j$ arbitrarily at each vertex, leaving at most one unpaired incidence at odd-degree vertices of $F_j$. Trace the resulting open trails and closed trails in $F_j$. Along each trail, whenever an arc $u\to v$ is traversed forward (from $u$ to $v$), add $2^{-j}$ to its weight; whenever an arc $v\to u$ is traversed backward (from $u$ to $v$), subtract $2^{-j}$ from its weight. At every paired visit to a vertex $v$---including the junction of the first and last edges of a closed trail, regardless of trail parity---one step enters $v$ (contributing $-2^{-j}$ to $\divg(v)$) and the next leaves $v$ (contributing $+2^{-j}$ to $\divg(v)$), so the net change to $\divg(v)$ is zero. Only an unpaired incidence at $v$ changes $\divg(v)$, by $\pm 2^{-j}$. Summing over $j=t,\dots,1$ gives $|\divg_{w'}(v)-\divg_w(v)|\le\sum_{j=1}^t 2^{-j}<1$.

For part (2), pair incidences of $F_j$ arbitrarily at each vertex and trace the open and closed trails of $F_j$. Because $G$ is bipartite, every closed trail has even length. Alternating $+2^{-j}$ and $-2^{-j}$ along each trail cancels at every paired incidence (and at the start/end of every closed trail), changing the incident sum at any vertex by at most $2^{-j}$ at pass $j$, and thus by less than $\sum_{j=1}^t 2^{-j}<1$ in total. In both parts, pass $j$ touches only edges in $F_j\subseteq F$, so compact relabeling gives the stated time bound.
\end{proof}

We also record the elementary parity step that turns zero-divergence weights in $\{-1,0,+1\}$ into exact $\{-1,+1\}$ signs.

\begin{corollary}[Finishing zero-weight edges]\label{cor:zero-finish}
Let $G=(V,E)$ be a directed multigraph in which every vertex has even total degree, with integer edge weights $w_e\in\{-1,0,+1\}$ satisfying $\divg_w(v)=0$ for every $v\in V$. Given the explicit list $E_0=\{e\in E: w_e=0\}$ and a pre-allocated zeroed vertex array on $V$, one can reassign every $e\in E_0$ a weight $w'_e\in\{-1,+1\}$ in deterministic $O(1+|E_0|)$ time while maintaining $\divg_{w'}(v)=0$ for every $v\in V$.
\end{corollary}
\begin{proof}
At every vertex $v$, the sum of nonzero weights is congruent modulo $2$ to the number of nonzero incident edges, yet equals $\divg_w(v)=0$. Since $d_G(v)$ is even, the number of zero-weight edges incident to $v$ is even as well. Pairing incidences of $E_0$ at each vertex decomposes $E_0$ into closed trails; orienting each closed trail consistently (setting $w'_e=+1$ on arcs traversed forward and $w'_e=-1$ on arcs traversed backward) contributes $0$ to $\divg(v)$ at every visit in $O(1+|E_0|)$ time via compact relabeling.
\end{proof}

\section{Bipartite Reduction, Expander Decomposition, and Initial Degree Drop}\label{sec:bip-reduction}

Sections~\ref{sec:bip-reduction}--\ref{sec:bip-replay} prove Theorem~\ref{thm:bipartite}. In this section we develop the deterministic reduction to sparse power-of-two regular subproblems, establish a parameterized word-RAM expander decomposition, record the diffusion and sampling tools used throughout Part~I, and perform the initial degree reduction down to polylogarithmic degree.

Throughout Sections~\ref{sec:bip-reduction}--\ref{sec:bip-replay}, we write $M = 2+n+m$ for the size of the original bipartite multigraph. If $m=0$, the algorithm outputs the empty coloring in $O(1+n)$ time; assume $m\ge 1$ and $\Delta\ge 1$ henceforth.

\subsection{Thin-set reduction to power-of-two regular queries}\label{sec:bip-thin}

We first reduce exact $\Delta$-edge coloring of any bipartite multigraph to a thin family of regular bipartite multigraphs of power-of-two degrees whose vertex counts are at least the fourth root of their edge counts. We invoke the linear-time perfect-matching algorithm of Cole, Ost, and Schirra~\cite{ColeOS01}: on an explicitly listed regular bipartite multigraph with $s$ edges and positive degree, a perfect matching can be found deterministically in $O(s)$ time.

\begin{lemma}[Factor extraction and clone splitting]\label{lem:bip-factor-clone}
Let $G$ be a $d$-regular bipartite multigraph with $n_0$ vertices per side ($d\ge 1$, $s=n_0 d$ edges).
\begin{enumerate}
  \item For every integer $0\le k\le d$, a spanning $k$-regular subgraph of $G$ and its $(d-k)$-regular complement can be computed deterministically in $O(s)$ time.
  \item If $d=pq$ for integers $p,q\ge 1$, splitting each vertex into $q$ clones of degree $p$ produces a $p$-regular bipartite multigraph with $s$ edges and $2n_0 q$ vertices in deterministic $O(s)$ time; any proper $p$-edge coloring of the clone graph partitions $E(G)$ into $p$ spanning $q$-regular subgraphs of $G$ in deterministic $O(s)$ time.
\end{enumerate}
\end{lemma}
\begin{proof}
For part (1), maintain an active regular subgraph and a target quota, assigning finalized edge sets to the output factor or its complement. Whenever the quota is $0$ or equals the current degree, finalize the active graph. Otherwise, if the current degree is odd, extract a perfect matching in linear time~\cite{ColeOS01}, place it in the complement (valid since the quota is strictly less than the current degree), and continue with degree reduced by $1$. If the current degree is even ($2a$), apply Lemma~\ref{lem:euler-basic}(2) to split the active graph into two spanning $a$-regular subgraphs; place one in the complement if the quota is at most $a$, or in the factor (reducing the quota by $a$) if the quota exceeds $a$, and recurse on the other. At most one matching extraction occurs between consecutive halvings, so the work forms a geometric sum $O(s)$.

For part (2), partition the $pq$ incident edges at each vertex into $q$ groups of $p$ edges, assigning each group to a distinct clone while preserving edge identifiers. In any proper $p$-edge coloring of the clone graph, each of the $p$ colors appears exactly once at every clone and hence exactly $q$ times at every original vertex. Grouping edges by color and original endpoint via counting sort yields the $p$ spanning $q$-regular subgraphs in $O(s)$ time.
\end{proof}

\begin{proposition}[Reduction to sparse power-of-two regular queries]\label{prop:bip-thin}
Given any bipartite multigraph $G$ with $n$ vertices, $m\ge 1$ edges, and maximum degree $\Delta\ge 1$ (without a supplied bipartition), one can deterministically reduce the problem of computing a proper $\Delta$-edge coloring of $G$ to solving at most two adaptive batches of regular bipartite multigraph coloring queries (where stage~$2$'s queries are formed from stage~$1$'s output colorings), with deterministic overhead $O(n+m)$, such that:
\begin{enumerate}
  \item Every query is a $D$-regular bipartite multigraph whose degree $D\in[2,\Delta]$ is a power of two.
  \item There are $O(1+\sqrt{\log M})$ queries in total, and the sum of edge counts (and vertex counts) over all queries is $O(m)$.
  \item Every query with $N$ edges and $v$ vertices satisfies $v\ge N^{1/4}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Discard isolated vertices and compute a bipartition by graph traversal in $O(n+m)$ time. We first apply compact regularization~\cite{Alon03,ColeOS01}: if $G$ is already $\Delta$-regular, keep it; otherwise, on each side greedily pack vertices into groups of total degree at most $\Delta$ (starting a new group whenever the next vertex would exceed $\Delta$), identify each group into a single vertex, pad the smaller side with empty vertices so both sides have equal size $n_0$, and add parallel dummy edges between deficient vertices on opposite sides until every vertex has degree $\Delta$. Because any two consecutive groups have combined degree greater than $\Delta$, we have $n_0\le 2m/\Delta+1$, so the regularized multigraph $G_{\mathrm{reg}}$ has $n_0\Delta\le 2m+\Delta\le 3m$ edges. Any proper $\Delta$-edge coloring of $G_{\mathrm{reg}}$ restricts to a proper $\Delta$-edge coloring of $G$.

Next, decompose $G_{\mathrm{reg}}$ into spanning factors whose degrees are the distinct binary place values $2^\ell$ appearing in the binary expansion of $\Delta$: repeatedly apply Lemma~\ref{lem:bip-factor-clone}(1) to extract a factor of degree equal to the largest power of two not exceeding the remaining degree $s$. Because each step reduces the residual degree below $s/2$, the total extraction time is $O(n_0\Delta)=O(m)$. Assign disjoint consecutive palettes of size $2^\ell$ to these factors.

Fix $\theta=3/4$, $h=2$, and $\eta_0=\theta-1/h=1/4$. Color every factor of degree $2^\ell$ with $\ell<h/\eta_0=8$ directly in $O(n_0 2^\ell)$ time by Lemma~\ref{lem:euler-basic}(2). For each factor with $\ell\ge 8$, decompose $\ell=a_1+a_2$ using an offset version of the Raikov--St\"ohr / Shatrovskii digit partition~\cite{Nathanson09}: set $k=\floor{\log(\eta_0\ell/h)}$, $u=2^k$, $s=\floor{\ell/(hu)}$, and $r=\ell-hsu$. Then $1/\eta_0\le \ell/(hu)<2/\eta_0$ and $0\le r<hu\le\eta_0\ell$. Split the $1$-bits of the binary representation of $r$ into $r_1$ (even bit positions) and $r_2$ (odd bit positions) so that $r_1+r_2=r$, and set $a_i=su+r_i$ for $i\in\{1,2\}$. Both $a_1,a_2$ are positive integers summing to $\ell$ and satisfying
\[
  \frac{1-\eta_0}{2}\,\ell \le su \le a_i \le \frac{\ell-r}{2}+r \le \theta\ell = \frac{3}{4}\ell.
\]
Order the two radices as $p_1\le p_2$ where $\{p_1,p_2\}=\{2^{a_1},2^{a_2}\}$. Applying Lemma~\ref{lem:bip-factor-clone}(2) to the $2^\ell$-regular factor produces a stage-$1$ query of degree $p_1$ (whose $p_1$ color classes partition the factor into $p_1$ spanning $p_2$-regular subgraphs) followed by $p_1$ stage-$2$ queries of degree $p_2$. The color of an edge in the $2^\ell$-regular factor is the lexicographic index of its pair of colors from the two stages.

Within each of the two stages, merge all queries sharing the same degree $p$ into a single disjoint-union query of degree $p$. We check the three required properties:
\begin{enumerate}
  \item Every merged query has power-of-two degree $p\in[2,\Delta]$.
  \item For a fixed $k$, there are at most $1+2/\eta_0=9$ choices for $s$, and $r<2^{k+1}$ has at most $k+1$ bits, giving $O(2^{k/2})$ choices for each $r_i$. Since $2^k\le \eta_0\ell/h=O(\log M)$, summing over $k$ gives $O(1+\sqrt{\log M})$ distinct query degrees across the two stages, hence $O(1+\sqrt{\log M})$ merged queries in total. Every edge of $G_{\mathrm{reg}}$ appears once per stage, so total edge count is $O(m)$.
  \item In every merged query of degree $p$ with $N$ edges and $v$ vertices, each participating factor of degree $2^\ell$ contributes all $n_0 2^\ell$ of its edges, hence $2n_0 2^\ell/p$ vertices. Because $p\le 2^{\theta\ell}$ with $\theta=3/4$, we have $2^\ell/p\ge p^{1/\theta-1}=p^{1/3}$, and summing over participating factors gives $v\ge 2p^{1/3}$ (since $n_0\ge 1$). Substituting $p=2N/v$ yields $v\ge 2(2N/v)^{1/3}$, so $v^4\ge 16N$ and therefore $v\ge N^{1/4}$.
\end{enumerate}
Finally, computing the exponents $a_1,a_2$ for the $O(\log(2+\Delta))$ binary place values takes $O(\log^2(2+\Delta))=O(m)$ time, and grouping queries by degree takes $O(n+m)$ time via counting sort.
\end{proof}

\subsection{Parameterized word-RAM expander decomposition}\label{sec:bip-sw}

Our linear-time bipartite algorithm uses expander decompositions in two regimes: global calls with a supplied logarithm $L=\Theta(\log^4 N)$ achieving failure probability $2^{-\Omega(L)}$, and local calls on small pieces with a tunable conductance parameter $Z$. Both regimes are obtained from a single word-RAM implementation of the expander decomposition of Saranurak and Wang~\cite{SaranurakW19} in which the real-valued random unit-vector projections of Khandekar, Rao, and Vazirani~\cite{KhandekarRV09} are replaced by exact integer sign-vector projections.

\begin{lemma}[Exact integer sign-vector projections]\label{lem:bip-signs}
Let $k\ge 2$ and let $r = k^{-1/2}\sigma$, where $\sigma\in\{-1,1\}^k$ is uniformly random.
\begin{enumerate}
  \item For every fixed vector $w\in\R^k$, $\E[\langle w,r\rangle^2] = \|w\|_2^2/k$.
  \item For every parameter $\Lambda\ge\ln(2k)$ and any collection of at most $2k^2$ fixed vectors $w_1,\dots,w_q\in\R^k$, with probability at least $1-4k^2 e^{-10\Lambda}$ all $i\in[q]$ satisfy $\langle w_i,r\rangle^2 \le 20\Lambda\,\|w_i\|_2^2/k$.
  \item If flow rows $F_t(x)\in\R^k$ start from the standard basis $F_0(x)=e_x$ and update in round $t$ via $F_{t+1}(x)=\frac{1}{2}(F_t(x)+F_t(y))$ when $x$ is matched with $y$ and $F_{t+1}(x)=F_t(x)$ otherwise, then $2^t\sqrt{k}\,\langle F_t(x),r\rangle$ is a signed integer in $[-2^t,2^t]$ (fitting in $t+2$ bits), and all $k$ values are computed exactly in $O(kt)$ additions of $(t+2)$-bit integers.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (1) follows from $\E[\sigma_a\sigma_b]=\mathbf{1}_{a=b}$. For part (2), Hoeffding's inequality gives
\[
  \Prb\bigl[\langle w_i,\sigma\rangle^2 > 20\Lambda\|w_i\|_2^2\bigr] \le 2\exp(-10\Lambda),
\]
and a union bound over $q\le 2k^2$ vectors yields the claim. For part (3), set $z^{(0)}=\sigma$ and update $z^{(j+1)}_x = z^{(j)}_x+z^{(j)}_y$ if $x$ is matched to $y$ in round $j$, and $z^{(j+1)}_x = 2z^{(j)}_x$ otherwise. Induction on $j$ gives $z^{(j)}_x = 2^j\sqrt{k}\,\langle F_j(x),r\rangle$ and $|z^{(j)}_x|\le 2^j$.
\end{proof}

For a multigraph $\mathcal{G}=(U,E_{\mathcal{G}})$ and a subset $S\subseteq U$, write $\vol_{\mathcal{G}}(S)=\sum_{u\in S} d_{\mathcal{G}}(u)$ for its volume using \emph{original} degrees in $\mathcal{G}$.

\begin{theorem}[Parameterized word-RAM expander decomposition]\label{thm:word-sw}
There are absolute constants $c_{\mathrm{sw}}, C_{\mathrm{sw}}>0$ such that the following holds on the word RAM. Let $\mathcal{G}=(U,E_{\mathcal{G}})$ be a loopless multigraph with $e=|E_{\mathcal{G}}|\ge 1$ edges and size $z=|U|+e$. Given any integer powers of two $Z\in[1,e]$ and $L_0\ge\ceil{\log(2+2e)}$, there is a randomized algorithm that always returns a partition $\mathcal{P}$ of $U$ (isolating degree-$0$ vertices) within deterministic time $C_{\mathrm{sw}}\, z Z L_0^9$ such that, except with probability at most $2^{-c_{\mathrm{sw}} L_0}$,
\begin{enumerate}
  \item at most $C_{\mathrm{sw}}\, e/(Z L_0)$ edges of $\mathcal{G}$ cross between distinct parts of $\mathcal{P}$ (and in particular $O(e/Z)$ when $L_0=\Theta(\log(2+2e))$ and $O(e/L_0)$ when $Z=1$); and
  \item for every part $C\in\mathcal{P}$ and every $S\subseteq C$,
  \[
    e_{\mathcal{G}}(S, C\setminus S) \;\ge\; \frac{c_{\mathrm{sw}}}{Z L_0^4}\,\min\bigl\{\vol_{\mathcal{G}}(S),\,\vol_{\mathcal{G}}(C\setminus S)\bigr\}.
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
If $e$ is below a sufficiently large absolute threshold $m_0$, simply output the connected components of $\mathcal{G}$ in $O(z)$ time: no edge crosses between parts, and every nontrivial cut inside a component has at least one edge against volume at most $2e<m_0$, satisfying both guarantees once $c_{\mathrm{sw}}$ is small enough.

Otherwise, let $U_{\mathrm{act}}\subseteq U$ be the set of nonisolated vertices (outputting vertices in $U\setminus U_{\mathrm{act}}$ as singletons), and subdivide every edge $a=uv\in E_{\mathcal{G}}$ with a midpoint vertex $x_a$ joined to $u$ and $v$, producing a simple graph $\mathcal{G}''$ with $m''=2e$ edges and no isolates, where every vertex in $U_{\mathrm{act}}$ retains its degree from $\mathcal{G}$. We run the expander decomposition of Saranurak and Wang~\cite[Theorem~1.2 and Appendix~B]{SaranurakW19} on $\mathcal{G}''$ using $L_0$ as the uniform logarithmic upper bound throughout the recursion, $K_0 = A_0 L_0^2$ cut-matching rounds (for a sufficiently large absolute integer $A_0$), and working conductance $\alpha$ given by $1/\alpha = B_0 Z K_0 L_0^2$ (for a sufficiently large absolute integer $B_0$), with exact integer sign-vector projections from Lemma~\ref{lem:bip-signs} in place of real unit vectors.

We verify exact word-RAM arithmetic, time, and probability bounds:
\begin{itemize}
  \item \emph{Integral flow subroutines.} In~\cite{SaranurakW19}, the matching player, Unit-Flow, and expander trimming use only integer capacities and supplies of orders $1/(\alpha K_0)=B_0 Z L_0^2$ and $2/\alpha=2B_0 Z K_0 L_0^2$, with height bounds rounded upward using $L_0$. All capacities, heights, and flow amounts remain integral and bounded by $O(z Z L_0^4)$, requiring $O(1+(\log L_0)/w)=O(\log L_0)$ machine words per integer (and $O(1)$ words whenever $L_0\le 2^w$). Using balance threshold $m_{\mathrm{loc}}/(10K_0)$ (absorbing cut constants), the recursion depth is $O(K_0 L_0)=O(L_0^3)$, each cut with smaller volume below the threshold has boundary $O(\alpha m_{\mathrm{loc}})$, and the trimming and matching flow work sum to $O(m'' L_0^4\log L_0/\alpha)=O(e Z L_0^8\log L_0)=O(e Z L_0^9)$~\cite[Theorems~2.1 and~2.2]{SaranurakW19}.
  \item \emph{Exact cut-player selection.} In round $t<K_0$ of a cut-matching game on $k\le 2m''$ unit-weight edge-split nodes of $\mathcal{G}''$, all flow rows sum to $1$, so row differences and centered rows are orthogonal to the all-ones vector; translating keys by a uniform offset does not affect ordering or differences. By Lemma~\ref{lem:bip-signs}(3), computing the scaled projections $z^{(t)}_x = 2^t\sqrt{k}\,\langle F_t(x),r\rangle$ requires $O(k K_0)$ additions of $O(K_0)$-bit integers, costing $O(k L_0^4)$ word operations (charging $O(L_0^2)$ word operations per $O(L_0^2)$-bit integer). To implement the set selection of~\cite[Lemma~B.5]{SaranurakW19} exactly in integers, for each of the two separation directions choose the outermost threshold leaving at least half the keys on the target side (an order statistic), sort keys and absolute deviations from the mean by comparisons, clear the common dyadic scale and mean denominator, and evaluate the squared-deviation sum and separation inequality once per key. Even with $O(L_0^4)$ word operations per multiplication, each round costs $O(k L_0^4)$ word operations; summed over $K_0=O(L_0^2)$ rounds and $O(L_0^3)$ recursion levels, projection work is $O(e L_0^9)$. Enforcing the deterministic time budget $C_{\mathrm{sw}} z Z L_0^9$ by returning singletons on timeout guarantees the worst-case time bound.
  \item \emph{Potential decay and failure probability.} In a game on $k$ edge-split nodes, let $P$ be the sum of squared Euclidean distances of the flow rows from their mean and $Q=\sum_x \langle F_t(x)-\mu_t,r\rangle^2$ the projected sum. By Lemma~\ref{lem:bip-signs}(2) with $\Lambda=L_0$, except on a bad event of probability at most $4k^2 e^{-10L_0}\le 2^{-8L_0}$ (for large $m_0$ since $L_0\ge\log(2+2e)$), every difference and centered row satisfies $\langle w,r\rangle^2\le 20 L_0\|w\|_2^2/k$. On this good event, the deterministic inequalities of~\cite[Lemma~B.10]{SaranurakW19} yield a potential drop at least $kQ/(c_P L_0)$ for an absolute constant $c_P>0$ (treating an early balanced cut as zero future potential). Because $P$ is nonincreasing, $Q\le P$, and $\E[Q\mid\text{past}]=P/k$, we have $\E[Q\mathbf{1}_{\mathrm{good}}\mid\text{past}] \ge \E[Q\mid\text{past}] - P\cdot 2^{-8L_0} \ge P/(2k)$, so the conditional expected potential drop is at least $P/(2c_P L_0)$. Starting from $P\le k$, after $K_0=A_0 L_0^2$ rounds Markov's inequality bounds $\Prb[P>1/(16k^2)]$ by $16k^3\exp(-A_0 L_0/(2c_P)) \le 2^{-8L_0}$ for large $A_0$. A union bound over $K_0$ rounds and at most $2m''$ games bounds the total failure probability by $2^{-c_{\mathrm{sw}} L_0}$.
  \item \emph{Conductance, cut size, and un-subdivision.} On success,~\cite[Theorem~1.2]{SaranurakW19} certifies conductance $\Omega(\alpha)=\Omega(1/(Z L_0^4))$ on every output part of $\mathcal{G}''$ and at most $O(\alpha K_0 m'' L_0) = O(e/(Z L_0))$ crossing edges (charging each cut to its smaller side, which halves at most $O(L_0)$ times). Restricting each part of $\mathcal{G}''$ to $U_{\mathrm{act}}$ (and adding singletons for $U\setminus U_{\mathrm{act}}$) yields $\mathcal{P}$: every crossing edge $a=uv$ of $\mathcal{G}$ witnesses a distinct crossing half-edge of $\mathcal{G}''$ incident to $x_a$, preserving the cut bound. For any part $C=C''\cap U_{\mathrm{act}}$ and $S\subseteq C$, let $S''\subseteq C''$ consist of $S$ together with every midpoint $x_a\in C''$ whose original edge $a$ touches $S$, and set $T''=C''\setminus S''\supseteq C\setminus S$. Every edge of $\mathcal{G}''$ between $S''$ and $T''$ joins a midpoint $x_a\in S''$ to an endpoint of $a$ in $C\setminus S$, witnessing a distinct original edge of $E_{\mathcal{G}}(S,C\setminus S)$. Since $\vol_{\mathcal{G}''}(S'')\ge\vol_{\mathcal{G}}(S)$ and $\vol_{\mathcal{G}''}(T'')\ge\vol_{\mathcal{G}}(C\setminus S)$, the expansion guarantee transfers directly to $\mathcal{G}$.
\end{itemize}
\end{proof}

\subsection{Lazy diffusion and uniform partition sampling}\label{sec:bip-tools}

We record two elementary analytic lemmas used repeatedly in the bipartite algorithm.

\begin{lemma}[Weighted lazy diffusion and dyadic rounding]\label{lem:bip-diffusion}
Let $G=(V,E)$ be a multigraph with positive vertex weights $w_x\ge d_G(x)$ for every $x\in V$, and let $P = I - (2W)^{-1}\mathcal{L}$ be the reversible lazy walk matrix, where $W=\operatorname{diag}(w)$ and $\mathcal{L}$ is the combinatorial Laplacian of $G$.
\begin{enumerate}
  \item Suppose $e_G(S, V\setminus S)\ge \phi \min\{w(S), w(V\setminus S)\}$ for every $S\subseteq V$. Then for every function $f\colon V\to\R$ with $\sum_{x\in V} w_x f_x = 0$, we have $\|Pf\|_{2,w} \le (1-\phi^2/4)\|f\|_{2,w}$, where $\|f\|_{2,w}^2 = \sum_{x\in V} w_x f_x^2$.
  \item Diffusing signed vertex masses $b\in\R^V$ by sending $b_x/(2w_x)$ along each incident edge at $x$ applies $P^\top$ to $b$, preserves $\sum_x b_x$, never increases $\max_x |b_x|/w_x$, and contracts the density vector $f_x=b_x/w_x$ whenever $\sum_x b_x=0$.
  \item If at each step every directed edge shipment is rounded toward zero on a dyadic grid $2^{-g}\Z$ (subtracting exactly what is sent), total mass is preserved and each vertex mass is perturbed by at most $2d_G(x)\cdot 2^{-g}$ per step; hence each density $b_x/w_x$ is perturbed by at most $2\cdot 2^{-g}$ per step (since $w_x\ge d_G(x)$), so after $T$ steps $\|W^{-1}(b_{\mathrm{rounded}}-b_{\mathrm{ideal}})\|_\infty \le 2T\cdot 2^{-g}$. Any residual zero-sum mass vector $b'$ can be routed to an arbitrary root along a spanning tree in linear time with edge loads at most $\sum_x |b'_x|$.
\end{enumerate}
\end{lemma}
\begin{proof}
Because $\sum_{xy\in E}(f_x-f_y)^2 \le 2\sum_x d_G(x)f_x^2 \le 2\sum_x w_x f_x^2$, the eigenvalues of $P$ lie in $[0,1]$. For any mean-zero $f$, subtract a $w$-weighted median $c$ and write $f-c = g^+ - g^-$ with $g^+,g^-\ge 0$ having disjoint supports, each of $w$-weight at most $w(V)/2$. Applying the cut condition to level sets of $(g^+)^2$ gives $\phi\sum_x w_x (g^+_x)^2 \le \sum_{xy\in E}|(g^+_x)^2-(g^+_y)^2|$. By Cauchy--Schwarz, the right-hand side is at most $(2\sum_x w_x (g^+_x)^2 \sum_{xy\in E}(g^+_x-g^+_y)^2)^{1/2}$, so $\sum_{xy}(g^+_x-g^+_y)^2 \ge (\phi^2/2)\sum_x w_x (g^+_x)^2$, and identically for $g^-$. Since $(g^+_x-g^+_y)^2+(g^-_x-g^-_y)^2 \le (f_x-f_y)^2$ and $\sum_x w_x((g^+_x)^2+(g^-_x)^2) = \sum_x w_x (f_x-c)^2 \ge \sum_x w_x f_x^2$, the quadratic form of $(2W)^{-1}\mathcal{L}$ on $f$ is at least $(\phi^2/4)\|f\|_{2,w}^2$, proving part (1) by the spectral theorem. Parts (2) and (3) follow immediately by linearity and the triangle inequality.
\end{proof}

\begin{lemma}[Uniform partition sampling error]\label{lem:bip-sampling}
Let $H=(V,E)$ be a multigraph with $a=|V|$ vertices and $e=|E|$ edges, and let $H'\subseteq H$ be formed by keeping each edge independently with probability $p\in(0,1]$. For every partition $\mathcal{P}$ of $V$, let $c_H(\mathcal{P})$ and $c_{H'}(\mathcal{P})$ denote the numbers of edges of $H$ and $H'$ crossing between distinct parts of $\mathcal{P}$. Then:
\begin{enumerate}
  \item $\E\bigl[\max_{\mathcal{P}} |c_{H'}(\mathcal{P}) - p\,c_H(\mathcal{P})|\bigr] = O(\sqrt{pea} + a)$;
  \item for every parameter $\Lambda\ge 1$, with probability at least $1-2^{-\Omega(\Lambda)}$ we have
  \[
    \max_{\mathcal{P}}\bigl|c_{H'}(\mathcal{P}) - p\,c_H(\mathcal{P})\bigr| \;=\; O\bigl(\sqrt{pe(a+\Lambda)} + a + \Lambda\bigr).
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
For a fixed bipartition $(S,V\setminus S)$, Bernstein's inequality bounds the probability that $|c_{H'}(S)-p\,c_H(S)| > t$ by $2\exp(-t^2/(2(pe+t/3)))$. A union bound over the $2^a$ bipartitions shows that for $t = C(\sqrt{pe(a+\Lambda)}+a+\Lambda)$ with $C$ a sufficiently large constant, the maximum error over all bipartitions exceeds $t$ with probability at most $2^{-\Omega(\Lambda)}$. For an arbitrary partition $\mathcal{P}$, assigning each part an independent fair bit in $\{0,1\}$ puts every crossing edge of $\mathcal{P}$ across the resulting random bipartition with probability $1/2$ and every internal edge inside a side with probability $1$. Hence $c_{H'}(\mathcal{P})-p\,c_H(\mathcal{P})$ is twice the expectation of the bipartition discrepancy over the random bits, so its absolute value is bounded by twice the maximum bipartition discrepancy. This proves part (2), and integrating the tail over $\Lambda\ge 0$ gives part (1).
\end{proof}

\subsection{Parameter schedule and initial degree reduction}\label{sec:bip-init}

We now set up the parameters for a single power-of-two regular query from Proposition~\ref{prop:bip-thin}, with $N$ edges, degree $D$, and $v=2N/D\ge N^{1/4}$ vertices. Fix a sufficiently large absolute power-of-two base degree $D_{\mathrm{base}}=2^{C_H}$ and a sufficiently large absolute size threshold $N_0$ so that whenever $N\ge N_0$, the parameter $U_0=L^{1000}$ defined below satisfies $U_0 > 2^{10^7\ceil{\log\log U_0}} > D_{\mathrm{base}}$ and all asymptotic inequalities in $L$ and $N$ hold. If $N < \max\{M^{1/2}, N_0\}$ or $D\le D_{\mathrm{base}}$, we solve the query directly by Gabow's Euler halving (Lemma~\ref{lem:euler-basic}(2)). Because Proposition~\ref{prop:bip-thin} produces $O(1+\sqrt{\log M})$ queries, all queries with $N<\max\{M^{1/2}, N_0\}$ together take $O(\sqrt{\log M}\cdot M^{1/2}\log M + N_0\log N_0)=O(M)$ time.

Assume henceforth that $N\ge\max\{M^{1/2}, N_0\}$ and $D>D_{\mathrm{base}}$. Define
\[
  L \;=\; 2^{4\ceil{\log\ceil{\log(4+N)}}}, \qquad \ell \;=\; \log L, \qquad h^* \;=\; 1 + \log^*(2+N), \qquad U_0 \;=\; L^{1000}.
\]
Note that $L = \Theta(\log^4 N)$, so $\log N = o(L)$, while $L = N^{o(1)}$. Starting at $U_0$, define the strictly decreasing sequence of power-of-two thresholds
\begin{equation}\label{eq:bip-thresholds}
  U_{j+1} \;=\; \max\bigl\{D_{\mathrm{base}},\; 2^{10^7\ceil{\log\log U_j}}\bigr\}
\end{equation}
until $U_{j_{\max}}=D_{\mathrm{base}}$. Because two consecutive unclipped applications of $x\mapsto 2^{10^7\ceil{\log\log x}}$ drop below $\log x$ for large $x$, we have $j_{\max}\le 4h^*$. We call an event \emph{reliable} (given specified conditioning data) if its failure probability is $2^{-\Omega(L)}$; since $L=\Omega(\log^4 N)$, polynomial unions of reliable events remain reliable.

\paragraph{Signing conventions and binary decision trees.}
Fix a reference orientation of every edge from left to right. A \emph{sign} in $\{+1,-1\}$ determines which child receives the edge in a bipartite split: $+1$ sends the edge to child $0$ and $-1$ sends it to child $1$. The \emph{divergence} at a vertex $x$ is the sum of signs of outgoing edges minus the sum of signs of incoming edges (so a balanced split has divergence $0$ everywhere). Decisions from degree $d'$ down to a target degree $d''$ are indexed by the internal nodes of a complete binary tree of depth $\log(d'/d'')$. Each edge is assigned an \emph{ordinary} tentative sign at every ancestor along its route, except that it may be \emph{released} (declared \emph{free}) at most once; from its release node downward it carries no tentative sign and is available to transport correcting weights in $[-1,1]$ to cancel the ordinary divergence. Once dyadic weights on the edges released at a node cancel the ordinary divergence (and any inherited free edges enter with weight $0$), Lemma~\ref{lem:dyadic-round}(1) rounds all fractional free edges to $\{-1,0,+1\}$ while preserving zero divergence everywhere, and Corollary~\ref{cor:zero-finish} finishes all zero-weight free edges to $\{-1,+1\}$.

Our first algorithmic step reduces any query with $D > U_0$ to spanning $U_0$-regular factors in reliable linear time.

\begin{lemma}[Initial degree reduction]\label{lem:bip-init}
Let $G$ be a $D$-regular bipartite multigraph with $N\ge\max\{M^{1/2},N_0\}$ edges and $D>U_0=L^{1000}$. There is a randomized algorithm running in deterministic time $O(N)$ (enforced by a linear timeout) that, reliably (with probability $1-2^{-\Omega(L)}$), partitions $E(G)$ into $D/U_0$ spanning $U_0$-regular subgraphs.
\end{lemma}
\begin{proof}
We build the binary tree of depth $k_0=\log(D/U_0)<L$ from degree $D$ down to $U_0$. First sample each edge of $G$ independently with probability $q_{\mathrm{init}}=L^{-12}$, obtaining $G'$, and invoke Theorem~\ref{thm:word-sw} on $G'$ with $Z=1$ and $L_0=L$ to obtain a vertex partition $\mathcal{P}$. Since $D>L^{1000}$ and $\log N=o(L)$, Chernoff's bound gives that reliably every vertex degree in $G'$ lies in $[\frac{1}{2}q_{\mathrm{init}}D, 2q_{\mathrm{init}}D]$, and Theorem~\ref{thm:word-sw} succeeds reliably in time $O((v+q_{\mathrm{init}}N)L^9)=O(N)$ (using $v=2N/D < 2N L^{-1000}$), cutting $O(q_{\mathrm{init}}N/L)=O(N L^{-13})$ edges of $G'$. By Lemma~\ref{lem:bip-sampling}(2) with $a=v=2N/D$, rescaling gives $O(N/L)$ crossing edges of $G$ between parts of $\mathcal{P}$. Moreover, every internal cut $(S,C\setminus S)$ inside any part $C\in\mathcal{P}$ has at least $\Omega(L^{-4}\cdot q_{\mathrm{init}}D\min\{|S|,|C\setminus S|\}) \ge D L^{-17}\min\{|S|,|C\setminus S|\}$ sampled edges (and hence at least that many original edges of $G$).

Release all edges crossing between distinct parts of $\mathcal{P}$ at the root of the binary tree. Independently for every internal edge of $\mathcal{P}$, draw a uniform $k_0$-bit tentative prefix (fitting in a single machine word) and draw at most one release depth $j\in\{0,\dots,k_0-1\}$, taking each depth with probability $p_{\mathrm{init}}=L^{-100}$ and no release with the remaining probability $1-k_0 p_{\mathrm{init}}>0$ (implemented by a single dyadic draw).

Consider a tree node at depth $j$ (nominal degree $r=D 2^{-j}\ge 2U_0$). Each internal edge of $\mathcal{P}$ is released at this node independently with probability $p_{\mathrm{init}} 2^{-j}$, and reaches this node as an ordinary edge with probability $\le 2^{-j}$. Let $H_u$ be the multigraph of edges released at node $u$. Since $p_{\mathrm{init}}r \ge L^{900}$ and $p_{\mathrm{init}}r L^{-17}\ge L^{880}$, Chernoff bounds and union bounds over all nodes, parts, and cut sizes $i\ge 1$ (at most $2N^{i+2}$ choices with failure probability $\le \exp(-i p_{\mathrm{init}}r L^{-17}/8)$) show that reliably, simultaneously at every node $u$:
\begin{enumerate}
  \item every vertex has degree at most $2p_{\mathrm{init}}r$ in $H_u$ and at most $2r$ ordinary edges reaching $u$;
  \item every internal cut $(S,C\setminus S)$ of a part $C\in\mathcal{P}$ contains at least $\frac{1}{2}p_{\mathrm{init}}r L^{-17}\min\{|S|,|C\setminus S|\}$ edges of $H_u$;
  \item conditional on the edges reaching $u$, the ordinary signs at $u$ are independent fair bits, so by Hoeffding's inequality every vertex has ordinary divergence of magnitude at most $L\sqrt{r}$; furthermore, because all crossing edges of $\mathcal{P}$ were released at the root and every internal edge $xy$ contributes $+s_e$ to $x$ and $-s_e$ to $y$, the ordinary divergences sum to $0$ on every part $C\in\mathcal{P}$.
\end{enumerate}
At each node $u$ and each part $C\in\mathcal{P}$, diffuse the negative ordinary divergence on $H_u[C]$ using Lemma~\ref{lem:bip-diffusion} with uniform vertex weight $w_x=2p_{\mathrm{init}}r$ for $L^{40}$ steps on the dyadic grid $2^{-100\ceil{\log(4+N)}}\Z$. Because the expansion parameter is $\phi=\frac{1}{4}L^{-17}$, each step contracts by $1-\phi^2/4 = 1-L^{-34}/64$, reducing the ideal residual below $N^{-10}$ per vertex; grid rounding adds less than $N^{-10}$ per vertex, and a spanning tree of $H_u[C]$ routes the final residual. Every edge load in $H_u$ is at most $L^{40}(L\sqrt{r}+1)/(2p_{\mathrm{init}}r)+o(1)<1$.

To implement this in $O(N)$ time, accumulate ordinary edge incidence counts at leaf prefixes and sum bottom-up in the binary tree: at every internal node $u$, an ordinary edge reaching $u$ receives sign $+1$ if its leaf lies in $u$'s left subtree and $-1$ if it lies in $u$'s right subtree, so the two child totals yield all ordinary divergences at all internal nodes in one pass over the edges. Release counts total reliably at most $2N p_{\mathrm{init}} L$ (by Chernoff), and total vertex occurrences across all internal nodes are $O(v\cdot D/U_0)=O(N/L^{1000})$. Rounding each node's $H_u$ flow to integers by Lemma~\ref{lem:dyadic-round}(1) takes $O(L)$ scans over $H_u$, and passing inherited free edges down the tree uses Corollary~\ref{cor:zero-finish} once per level (at most $L$ visits per released edge, totaling $O(N)$ work). Check all degree, load, and divergence invariants directly and abort if any fails or if the linear work cap is exceeded.
\end{proof}

\section{Sparse Transport and Multi-Scale Quotient Hierarchies}\label{sec:bip-transport}

After Lemma~\ref{lem:bip-init}, every remaining factor has degree at most $U_0=L^{1000}$. To balance signs across all degrees from $U_0$ down to $D_{\mathrm{base}}$ without touching all edges at every level, we route divergences through a sparse reserve graph $H$ of degree $s=4pd\ll d$. In this section we design the sparse transport mechanism at a single scale (Section~\ref{sec:bip-sparse-transport}) and then build a contracted multi-scale quotient hierarchy for one signing decision (Section~\ref{sec:bip-hierarchy}).

\subsection{Transport on a single sparse reserve graph}\label{sec:bip-sparse-transport}

Fix powers of two $u\le d\le L^{1000}$ satisfying $\ell=\log L\le u^{10^{-6}}$, where $d$ represents the current degree scale and $u\le d$ is a lower walk-scale parameter (in Section~\ref{sec:bip-hierarchy}, $u$ is a fixed scale within the same threshold interval as $d$ at level~$0$, and $u=d$ at contracted levels). Write $D_{\mathrm{b}}=\log d$ and $U_{\mathrm{b}}=\log u$, and define the transport parameters
\begin{align*}
  Z &= 2^{\floor{U_{\mathrm{b}}/2000}}, & p &= 2^{-\ceil{0.30\, D_{\mathrm{b}}}}, & s &= 4pd, &
  T &= 2^{\ceil{0.01\, U_{\mathrm{b}}}}, & A_{\mathrm{w}} &= 2^{\ceil{0.04\, U_{\mathrm{b}}}}, \\
  B_{\mathrm{c}} &= L^{10000}, & R &= L^{1000000}, & \epsilon &= L^{-100000}. & &
\end{align*}
These exponents satisfy a clean chain of separations: typical vertex divergences $\sqrt{d}$ sit well below the input cap $d^{0.56}$, which sits below the reserve degree $s\approx d^{0.70}$, leaving work $O(v d^{0.94})=o(vd)$ per decision; meanwhile $\log R = O(\ell) \ll Z \approx u^{1/2000} \ll \sqrt{T}\approx u^{0.005}$ ensures both that cut fractions scale as $O(1/Z)$ and that small pieces mix in $T\gg Z^2\ell^8\log R$ steps, while $A_{\mathrm{w}}\approx u^{0.04}$ exceeds the event-weight scale $u^{0.03}$ and local radius $u^{0.02}$ used in Section~\ref{sec:bip-lll}.

Let $H=(V,E_H)$ be any undirected reserve multigraph on $v$ vertices with maximum degree at most $s$. Given $H$, a \emph{preparation} preprocesses $H$ (using fresh randomness, independently of the demand vector) into a vertex partition $\mathcal{P}$ (where isolated singleton classes receive demand zero) together with local tests and flow operators for any input demand vector $b\in (R^{-1}\Z)^V$ that has $\|b\|_\infty\le d^5$, vanishes on singleton classes, and sums to zero on every class of $\mathcal{P}$.

The construction has four stages: coarse routing on contracted tree blocks, walk-column proposals and detection, decomposition and mixing verification on small pieces, and conditional-return diffusion on the remaining set.

\paragraph{Stage 1: Coarse routing.}
In each connected component of $H$, compute a spanning tree. Greedily detach connected subtrees of size at least $B_{\mathrm{c}}$ bottom-up as soon as they reach size $B_{\mathrm{c}}$, merging any leftover root subtree of size below $B_{\mathrm{c}}$ into an adjacent detached block. Every resulting \emph{block} is connected and contains between $B_{\mathrm{c}}$ and $(s+2)B_{\mathrm{c}}\le L^{12000}$ vertices; components of size below $B_{\mathrm{c}}$ remain uncontracted as \emph{small components}. Contract every large block into a single vertex (discarding self-loops), yielding a quotient multigraph on at most $v/B_{\mathrm{c}}$ vertices. Independently sample each quotient edge with probability $L^{-100}$ and invoke Theorem~\ref{thm:word-sw} with $Z=1$ and $L_0=L$, separating isolates. The \emph{coarse parts} are the preimages of the resulting parts together with the uncontracted small components.

If any large block exists, then $v\ge B_{\mathrm{c}}$ and the quotient sample has reliably $O(vs L^{-100})$ edges by Chernoff's bound. On success of Theorem~\ref{thm:word-sw}, at most $O(vs L^{-101})$ sampled edges cross between parts. Applying Lemma~\ref{lem:bip-sampling}(2) with $a=v/B_{\mathrm{c}}$ and multiplying by $L^{100}$ shows that reliably at most
\[
  O\Bigl(vs L^{-1} + L^{100}\sqrt{vs L^{-100}(v/B_{\mathrm{c}}+L)} + L^{100}(v/B_{\mathrm{c}}+L)\Bigr) \;=\; O(vs/Z)
\]
edges of $H$ cross between coarse parts (using $Z\le L^{1/2}$ and $v\ge B_{\mathrm{c}}$). The decomposition and quotient operations run reliably in $O(vs)$ time.

Given any residual demand vector $r\in(R^{-1}\Z)^V$ with $\|r\|_\infty\le 3\epsilon$ summing to zero on each coarse part, we route $r$ inside each nonsingleton coarse part as follows: sum $r$ inside each block (giving block demands of magnitude at most $3 L^{12000}\epsilon$), diffuse on the sampled quotient for $L^{14}$ steps using Lemma~\ref{lem:bip-diffusion} with original sample degrees as weights (each at most $L^{14000}$) on the finer dyadic grid $(R\cdot 2^{100\ceil{\log(4+N)}})^{-1}\Z$. On success of Theorem~\ref{thm:word-sw}, the expansion is $\phi=\Omega(L^{-4})$, so $L^{14}$ steps contract the ideal residual below $(4+N)^{-10}$ per block; grid rounding adds less than $(4+N)^{-10}$ per block, and a spanning tree of the sampled quotient routes the remainder. Round the resulting quotient flow back to the $1/R$ grid by Lemma~\ref{lem:dyadic-round}(1) ($O(L)$ scans), lift each quotient edge to its original edge in $H$, and route each block's remaining discrepancy on its internal spanning tree. Every quotient edge carries load at most $L^{14}(3L^{12000}\epsilon + (4+N)^{-8}) + O(N(4+N)^{-10}) + 1/R$, and routing the incident quotient flow plus original residuals inside each block of at most $L^{14000}$ incident edges gives total absolute load at most
\[
  L^{14000}\cdot\Bigl(L^{14}\bigl(3L^{12000}\epsilon + (4+N)^{-8}\bigr) + O\bigl(N(4+N)^{-10}\bigr) + \frac{1}{R}\Bigr) + 3L^{12000}\epsilon \;<\; L^{-50000} \;<\; \frac{1}{50}
\]
on every edge of $H$.

\paragraph{Stage 2: Walk-column proposals and detection.}
Let $H_{\mathrm{int}}$ be the subgraph of $H$ internal to the coarse parts, and let $P = I - (2s)^{-1}\mathcal{L}(H_{\mathrm{int}})$ be the symmetric lazy walk with uniform vertex weight $s$. Fix a walk length $t\in\{0,\dots,T-1\}$ and write $K=P^t$. (In the average analysis below we average over uniform $t$; in Section~\ref{sec:bip-hierarchy} we evaluate all $T$ choices and freeze the crossing-minimizing $t$.) Our goal is to carve out disjoint pieces of size at most $R$ so that every remaining vertex $x$ satisfies the diffuse-walk condition
\begin{equation}\label{eq:bip-diffuse}
  \sum_{j:\, K_{xj} > 16/R} K_{xj} \;\le\; \frac{1}{10}.
\end{equation}

One \emph{proposal trial} proceeds as follows. For each dyadic scale $a\in\{1/R, 2/R,\dots,1/2\}$, activate each column $j\in V$ independently with probability $a$ and draw an independent threshold $\theta_{j,a}$ uniform on the mesh $\delta\Z\cap[a,2a)$, where $\delta = a/(16T^3)$. For each activated column $j$, compute an approximation $\tilde K_{\cdot j}$ to column $j$ of $P^t$ by starting from unit mass at $j$ and applying $P$ for $t$ steps, rounding every coordinate down to a multiple of $\delta$ after each step. Column $j$ sends a proposal to every row $x$ with $\tilde K_{xj}>\theta_{j,a}$. By stochasticity of $P$, rounding underestimates $K_{xj}$ by at most $T\delta$, the support at every step has size at most $1/\delta$, and at most $1/a$ rows receive a proposal from $(j,a)$. Hence each activated column costs $O(sT^4/a)$ time using touched lists, so the expected work of one trial is $O(vs T^4\log R)$. If a row $x$ violates~\eqref{eq:bip-diffuse}, then every column $j$ with $K_{xj}>16/R$ has a scale $a\in[K_{xj}/8, K_{xj}/4]$ at which activation guarantees a proposal to $x$; thus $x$ receives a proposal with probability at least $1-\exp(-1/80)>1/100$.

Run $2000 D_{\mathrm{b}}$ independent \emph{first-proposal trials}, assigning each vertex to its first received proposal (under a fixed ordering of trials, scales, and columns) to form \emph{proposal pieces} of size at most $R$, and leaving unassigned vertices in one remaining set per coarse part. Then run $A_{\mathrm{w}}$ fresh \emph{detection trials}, isolating any unassigned vertex that receives a proposal in at least $A_{\mathrm{w}}/200$ detection trials. Call an unassigned vertex that is not isolated yet still violates~\eqref{eq:bip-diffuse} a \emph{missed vertex}.

\begin{lemma}[Walk-column crossings and miss probability]\label{lem:bip-columns}
Conditional on the coarse parts:
\begin{enumerate}
  \item For every fixed walk time $t\in\{0,\dots,T-1\}$, every vertex is missed with probability $\exp(-\Omega(A_{\mathrm{w}}))$.
  \item Averaged over uniform $t\in\{0,\dots,T-1\}$ and the proposal and detection trials, the expected number of internal edges of $H_{\mathrm{int}}$ cut by the first-proposal assignment and detection isolations is $O(vs/Z)$, and the expected work is $O(v d^{0.94})$.
\end{enumerate}
\end{lemma}
\begin{proof}
For part (1), if $x$ violates~\eqref{eq:bip-diffuse}, its single-trial proposal probability exceeds $1/100$, so by Chernoff's bound the probability that it receives fewer than $A_{\mathrm{w}}/200$ proposals in the $A_{\mathrm{w}}$ detection trials is $\exp(-\Omega(A_{\mathrm{w}}))$. For detection isolations, any vertex with single-trial proposal probability at least $1/400$ remains unassigned after $2000 D_{\mathrm{b}}$ first trials with probability at most $(1-1/400)^{2000 D_{\mathrm{b}}}\le d^{-5}$, whereas any vertex with proposal probability below $1/400$ triggers detection with probability $\exp(-\Omega(A_{\mathrm{w}}))$; hence detection isolations cut $O(vs/Z)$ edges in expectation.

For the first-proposal crossings in part (2), let $\lambda=1/(4R)$, and let $F\colon[0,1]\to\R$ be the convex function equal to $u\ln u$ on $[\lambda,1]$ and extended linearly by its tangent line on $[0,\lambda)$, shifted so $F(0)=0$. Then $|F'(u)|=O(\log R)$ on $[0,1]$. Writing $z^*=\max\{z,\lambda\}$, the midpoint convexity gap satisfies
\[
  \frac{F(x)+F(y)}{2} - F\!\left(\frac{x+y}{2}\right) \;\ge\; c_1\,\frac{(x^*-y^*)^2}{x^*+y^*}
\]
for an absolute constant $c_1>0$ (using $F''(u)=1/u$ on $[\lambda,1]$ and monotonicity of $F'$ when reducing the smaller argument below $\lambda$). Because one step of $P$ averages $s$ midpoints per row (padding with self-loops), Jensen's inequality summed over all rows and columns bounds the sum of midpoint gaps across all internal edges and columns by $s$ times the decrease of $\sum_{x,j} F((P^t)_{xj})$. Because $F(u)\ge u\ln\lambda$ on $[0,1]$ (so $\sum_j F(K_{xj})\in[-\ln(4R),\lambda]$ for every stochastic row, independent of $v$), the sum $\sum_{x,j} F(K_{xj})$ varies by at most $O(v\log R)$ over stochastic matrices. Averaging over $t\in\{0,\dots,T-1\}$ and applying Cauchy--Schwarz yields
\[
  \E_t\sum_{xy\in E(H_{\mathrm{int}})} \sum_{j} |K_{xj}^* - K_{yj}^*| \;=\; O\!\left(vs\sqrt{(\log R)/T}\right),
\]
because on pairs with $\max\{K_{xj},K_{yj}\}\ge\lambda$ we have $K_{xj}^*+K_{yj}^*\le 2(K_{xj}+K_{yj})$.

For a fixed edge $xy$ and scale $a$, endpoints $x$ and $y$ disagree on column $j$'s proposal only if $\max\{K_{xj},K_{yj}\}\ge a$ (there are at most $2/a$ such columns), and conditional on activation the disagreement probability over $\theta_{j,a}$ is at most $|K_{xj}-K_{yj}|/a + (2T\delta+\delta)/a$, where $|K_{xj}-K_{yj}|\le 2|K_{xj}^*-K_{yj}^*|$. Multiplying by activation probability $a$ and summing over $j$, $a$, and the $2000 D_{\mathrm{b}}$ trials bounds the expected number of cut edges by
\[
  O\Bigl(vs D_{\mathrm{b}}\log R\cdot \bigl(\sqrt{(\log R)/T} + T^{-2}\bigr)\Bigr) \;=\; O(vs/Z).
\]
Since $s=O(d^{0.70})$ and $\log R=O(d^{10^{-6}})$, total expected work of the $2000 D_{\mathrm{b}}+A_{\mathrm{w}}$ trials is $O(vs(D_{\mathrm{b}}+A_{\mathrm{w}})T^4\log R)=O(v d^{0.94})$.
\end{proof}

\paragraph{Stage 3: Small pieces.}
For each proposal piece $Q$ with $|Q|\ge 2$, take the induced subgraph $H_{\mathrm{int}}[Q]$ and attach to each vertex $x\in Q$ a private twin joined to $x$ by $s$ parallel edges. This augmented multigraph has $e_{\mathrm{aug}}\in[s, 2s|Q|]\subseteq[s, L^{1002000}]$ edges. Set $L_{\mathrm{loc}} = 2^{\ceil{\log(\ceil{1/c_{\mathrm{sw}}}\ceil{\log(2+2e_{\mathrm{aug}})})}}$, which is a power of two satisfying $L_{\mathrm{loc}} = O(\ell)$ and $2^{-c_{\mathrm{sw}} L_{\mathrm{loc}}} \le 1/(2+2e_{\mathrm{aug}}) = O(1/s)$. Run Theorem~\ref{thm:word-sw} on the augmented multigraph with parameters $Z$ and $L_{\mathrm{loc}}$, and restrict the resulting partition to $Q$. On success, any twin separated from its parent forms a singleton, so any cut $(S,C\setminus S)$ inside a restricted class $C\subseteq Q$ extends to the augmented graph by placing each retained twin with its parent, giving volume at least $s|S|$ and $s|C\setminus S|$ on the two sides. Hence by Lemma~\ref{lem:bip-diffusion}(1), the uniform-weight-$s$ lazy walk $P_C$ on $C$ contracts mean-zero vectors by at most $1-c_2\ell^{-8}/Z^2$ per step (for an absolute constant $c_2>0$). Counting all edges on failure (which occurs with probability at most $O(1/s) \ll 1/Z$), the expected number of cut edges is $O(vs/Z)$ and the expected work is $O(vs Z \ell^9)$.

To eliminate failure events without trusting the expander decomposition, for each nonsingleton small class $C$ let $W_C=P_C^T$ and let $U_C$ be the uniform averaging matrix on $C$. Draw $A_{\mathrm{w}}$ independent uniform sign vectors $z\in\{-1,1\}^C$, and isolate every vertex of $C$ into a singleton if $\|(W_C-U_C)z\|_\infty > R^{-2}$ for any test vector $z$. Whenever the decomposition succeeded, $T/(\ell^8 Z^2)\gg \ell$ implies $\|W_C-U_C\|_\infty \ll R^{-3}$, so no test fails and the extra expected cut count is $O(vs/Z)$. Conversely, if a retained class $C$ has some entry of $W_C-U_C$ exceeding $R^{-2}$ in magnitude, we mark every vertex of $C$ as \emph{missed}; conditioning on all other coordinates of $z$ shows that each test passes with probability at most $1/2$, so every vertex is missed here with probability at most $2^{-A_{\mathrm{w}}}$. Computing $W_C z$ uses exact $O(TD_{\mathrm{b}})$-bit dyadic numerators and cross-multiplication against $U_C z$, costing $O(vs A_{\mathrm{w}} T (TD_{\mathrm{b}})^2)=O(v d^{0.94})$ work in total.

On a retained small class $C$, the local flow simply runs $T$ steps of $P_C$ on $b|_C$ with shipments rounded toward zero on the $1/R$ grid. Our local tests require $|b_x|\le d^{0.56}$ and final residual magnitude at most $\epsilon$ for every $x\in C$. When $C$ contains no missed vertices and $|b_x|\le d^{0.56}$, zero-sum conservation gives residual magnitude at most $R d^{0.56} R^{-2} + 2sT/R < \epsilon$, and every edge load is at most $T(d^{0.56}+1)/s = o(1)$.

\paragraph{Stage 4: Pruning and conditional-return diffusion on the remaining set.}
Inside each coarse part, let $C_0$ be the set of unassigned vertices not isolated during detection; the walk $K=P^t$ continues to run on the \emph{entire} coarse part. Set $\gamma=1/T$ and $J=4\log R$. For $i=0,\dots,J-1$, compute $\rho^{(i)} = K\mathbf{1}_{C_i}$ and let $C_{i+1}\subseteq C_i$ consist of those $x\in C_i$ sending at most $1/10$ of their $K$-mass to columns $j$ with $\rho^{(i)}_j < \gamma$. Summing $\rho^{(i)}_j$ over all columns $j$ with $\rho^{(i)}_j < \gamma$ shows that at most $10\gamma$ times the coarse-part size is removed at step $i$. Isolate every vertex in $C_0\setminus C_J$ as a singleton, and keep $C_J$ as one class per coarse part. This cuts $O(vs J/T) = O(vs/Z)$ edges deterministically and computes $C_1,\dots,C_J$ exactly in $O(vs JT)$ operations on $O(TD_{\mathrm{b}})$-bit integers.

For demands supported on $C_J$, we diffuse mass from $C_J$ down to $C_0$ in $J$ stages $i=J-1,\dots,0$ using the conditional-return kernel
\begin{equation}\label{eq:bip-cond-return}
  M_i(x,y) \;=\; \sum_{j:\,\rho^{(i)}_j > 0} \frac{K_{xj} K_{yj}}{\rho^{(i)}_j}, \qquad x\in C_{i+1},\; y\in C_i.
\end{equation}
Each row of $M_i$ sums to $1$ (since $\rho^{(i)}_j\ge K_{xj}$) and each column sums to at most $1$. If $x\in C_{i+1}$ is not a missed vertex (so~\eqref{eq:bip-diffuse} holds), then columns with $\rho^{(i)}_j<\gamma$ or $K_{xj}>16/R$ contribute total mass at most $1/10 + 1/10 = 1/5$, while all remaining columns contribute at most $16/(R\gamma)$ to any single entry $M_i(x,y)$ (since $\sum_j K_{yj}=1$). Propagating the concentrated $1/5$-part inductively over $J$ stages (each stepping distance at most $2T$, while multiplication by $M_i$ never increases the $\ell_\infty$-norm of the flat part since every column of $M_i$ sums to at most $1$) shows that for every $x\in C_J$ at graph distance greater than $2JT$ from all missed vertices, every entry in row $x$ of the product $M_{J-1}\cdots M_0$ is bounded by
\begin{equation}\label{eq:bip-return-spread}
  \left(\frac{1}{5}\right)^J + \frac{16 J}{R\gamma} \;\le\; R^{-0.9}.
\end{equation}

\paragraph{Denominator-free implementation of $M_i$.}
To realize $M_i$ as an edge flow on $H_{\mathrm{int}}$ without dense matrices or denominator blowup, write $h_r = P^r \mathbf{1}_{C_i}$ for $0\le r\le t$ (so $h_t = \rho^{(i)}$). Ideally, stage $i$ runs $t$ forward steps of $P$ from the stage input $b^{(i+1)}$ on $C_{i+1}$ (obtaining signed mass $m_t$ at time $t$), followed by $t$ reverse steps where at time $r=t,\dots,1$ a vertex $z$ sends fraction $P_{zy}h_{r-1}(y)/h_r(z)$ to neighbor $y$ (staying put if $h_r(z)=0$); the transition probabilities telescope directly to~\eqref{eq:bip-cond-return}. Moreover, if $|b^{(i+1)}_x|\le F$ on $C_{i+1}$, then $|m_r(z)|\le F h_r(z)$ at every forward and reverse time $r$, so every non-loop ideal shipment per edge copy has magnitude at most $F/(2s)$.

To avoid propagating division errors through tiny denominators $h_r(z)$, we compute the exact forward walk $m_0,\dots,m_t$ from the stage input (rounding shipments toward zero on the $1/R$ grid only when recording the output flow). At the turn ($r=t$), set the turn density $f_t(z)$ to $m_t(z)/h_t(z)$ rounded toward zero on the $1/R$ grid where $h_t(z)>0$ (and $0$ elsewhere). Propagate this density backward by ordinary exact multiplication $f_{r-1} = P f_r$ for $r=t,\dots,1$: the implied mass at time $r$ is $f_r(z)h_r(z)$, and the reverse shipment per edge copy from $z$ to $y$ before rounding onto the $1/R$ output grid is simply $f_r(z)h_{r-1}(y)/(2s)$, requiring no division at all and vanishing automatically whenever $h_r(z)=0$. Round $f_0|_{C_i}$ toward zero on the $1/R$ grid as the input $b^{(i)}$ to stage $i-1$. Because $P$ is stochastic, the density error at return is at most $1/R$ in $\|\cdot\|_\infty$, so each stage introduces at most $2/R$ error relative to ideal $M_i$, and the accumulated discrepancy over all $J$ stages is at most $2J/R$ per coordinate. The discrepancy between the computed final mass and the actual residual left by the recorded rounded flows is at most $J(4sT+2)/R$ per vertex. All exact intermediates use $O(TD_{\mathrm{b}}+\log R)$ bits (as the single division at the turn is immediately rounded to $1/R$), so all $J$ stages fit in $O(v d^{0.94})$ work.

On $C_J$, our local tests verify that $|b_x|\le d^{0.56}$ and that the actual recorded residual at every vertex has magnitude at most $\epsilon$. (For exact integer comparison, test $|b_x|^{25}\le d^{14}$; all test evaluations and shipments remain well-defined even if inputs fail.) When all tests pass, every edge load from Stage 4 is at most $2JT(d^{0.56}+1)/s=o(1)$. Because Stage 4 walks on all of $H_{\mathrm{int}}$, each vertex in a coarse part receives at most $\epsilon$ residual from Stage 3 and at most $\epsilon$ from Stage 4, leaving combined residual masses of magnitude at most $2\epsilon$ summing to zero on every coarse part, which Stage 1 routes to zero with total load below $1/3$. Every local test depends only on inputs, pruning sets $C_0,\dots,C_J$, and preparations within graph distance $5JT+5 < u^{0.02}$ (specifically, $2JT$ for the $J$ return stages, $2JT$ to determine membership in $C_J$ from $C_0$, and $2T+2$ for proposals and detection), and because all shipments are rounded toward zero, negating the input vector $b$ negates every residual identically.

\paragraph{Local-only reuse.}
Omitting Stage 1 and supplying any externally given vertex partition as the coarse parts yields a purely local transport routine that requires no relation between $v$ and $L$ (allowing $L$ to be replaced by any smaller power of two $L_i$ satisfying $\log L_i\le u_i^{10^{-6}}$ and $u_i\le d_i\le L_i^{1000}$). All realization, locality, and $\exp(-\Omega(A_{\mathrm{w}}))$ miss-probability bounds hold unchanged, and the crossing bound counts additional edges cut inside the supplied coarse parts.

\subsection{Multi-scale contracted quotient hierarchy for one decision}\label{sec:bip-hierarchy}

Consider a single signing decision at a tree node of nominal degree $r\in(U_{j+1},U_j]$, given a reserve multigraph $H_0$ on $v$ vertices with maximum degree at most $s_0=4p_0 r$ (where $p_0=2^{-\ceil{0.30\log r}}$) and a list of eligible ordinary edges of maximum degree at most $2r$. We construct a hierarchy of levels $0,1,\dots,j$ with parameters
\[
  d_0 = r, \qquad u_0 = 2^{10^7\ceil{\log\log U_j}}, \qquad
  d_i = u_i = U_{j+1-i}^{10^5} \quad (1\le i\le j), \qquad
  L_i = \begin{cases} d_{i+1} & \text{if } i<j, \\ L & \text{if } i=j. \end{cases}
\]
Index the transport parameters $p_i,s_i,Z_i,T_i,A_{\mathrm{w},i},R_i,\epsilon_i,J_i$ of Section~\ref{sec:bip-sparse-transport} by level using $(d_i,u_i,L_i)$. By the threshold recurrence~\eqref{eq:bip-thresholds}, at every level we have $\log L_i\le u_i^{10^{-6}}$, $u_i\le d_i\le L_i^{1000}$, and $d_i\le d_{i+1}^{10^{-5}}$ for $i<j$. Moreover, for every $i\ge 1$ and every fixed constant $c>0$,
\begin{equation}\label{eq:bip-scale-sep}
  \log L_i \;\ge\; u_i^{10^{-14}} \qquad\text{and}\qquad u_{i-1}^c \;=\; o(\log L_i),
\end{equation}
because $u_i$ is polynomially bounded in $\log L_i$ whereas $u_{i-1}$ is polylogarithmic in $u_i$ (for $i=1$, $u_0$ is polylogarithmic in $U_j$ while $\log L_1\ge U_j^{1/(2\cdot 10^7)}$).

\paragraph{Contracted quotient graphs.}
Set $v_0=v$. For $i=0,\dots,j-1$, partition $H_i$ into connected tree blocks of threshold $B_i = 2^{\floor{0.9999\log d_{i+1}}}$ (leaving components smaller than $B_i$ uncontracted as small components), contract the large blocks into a quotient on $v_{i+1}\le v_i/B_i$ vertices of maximum degree at most $s_i(s_i+2)B_i\le d_{i+1}$, sample each quotient edge independently with probability $p_{i+1}$, and trim vertices exceeding degree $s_{i+1}$ (dropping excess incident edges) to form $H_{i+1}$. Stop at the first empty quotient, letting $f\le j$ denote the highest nonempty level. Only when $f=j$ do we run Stage 1 (global coarse routing) on $H_j$; when $f<j$, every component of $H_f$ has size below $B_f\le d_{f+1}$ and requires no global routing.

From level $f$ down to level $0$, prepare the local transports using the preimages of level-$(i+1)$ classes (plus uncontracted small components) as the coarse parts for level $i$. Because $\sum_{i=0}^f v_i\le 2v$, assign all vertices (called \emph{sites}) across all levels distinct identifiers in $[2v]$. Tag each small class by its minimum site, each singleton by its site, each remaining class by the unchanged tag of its coarse part, and each coarse part by its minimum site with a distinct tag; class identifiers across levels never collide, and level-$0$ class names can be sorted by counting sort in $O(v)$ time.

\paragraph{Walk-time selection and initial preparation bounds.}
Write $V_{\mathrm{dev}} = v^{2/3}$. Throughout the post-initial pass, all $d_i,L_i,R_i$ are bounded by fixed powers of $\log N$, all $u_i$ by fixed powers of $\log\log N$, and $f\le 4h^* = O(\log^* N)$, so products of $O(f+1)$ fixed powers of these parameters are $N^{o(1)}$. We use the following bounded-differences principle repeatedly: if a sum of at most $v N^{o(1)}$ terms of magnitude $N^{o(1)}$ is determined by at most $v N^{o(1)}$ independent site tapes, each influencing at most $N^{o(1)}$ terms, then McDiarmid's inequality bounds the probability of deviating from its conditional mean by more than $V_{\mathrm{dev}}$ by $2\exp(-v^{1/3}/N^{o(1)})$, which is reliable since $v\ge N^{1/4}$.

At each level $i$ (from $f$ down to $0$), given the initial coarse partition from above, evaluate \emph{all} $T_i$ walk times $t\in\{0,\dots,T_i-1\}$ for the first-proposal trials using independent tapes per column, count the internal edges of $H_i$ cut by the first-proposal assignment, and freeze the walk time $t_i$ minimizing this cut count (breaking ties by smaller $t$) together with its first-proposal tapes. Then draw fresh detection, small-piece decomposition, and verification tapes.

\begin{lemma}[Initial preparation cuts, work, and top-down realization]\label{lem:bip-hier-init}
For the contracted hierarchy $H_0,\dots,H_f$ at nominal degree $r\in(U_{j+1},U_j]$:
\begin{enumerate}
  \item Reliably, the initial level-$0$ partition cuts $O(v s_0/Z_0)$ edges of $H_0$, and the total initial preparation work (including trying all $T_i$ walk times and evaluating local flows) is $O(v r^{0.94})$.
  \item Define demands bottom-up by taking $b^{(0)}$ to be the negative ordinary sign divergence at level $0$, and $b^{(i+1)}$ to be the sum inside each large block of the actual level-$i$ local residuals. Whenever all local tests at levels $0,\dots,f$ pass (and global coarse routing at level $f=j$ succeeds), routing top-down from level $f$ to level $0$---rounding each level-$(i+1)$ flow to grid $1/R_i$ by Lemma~\ref{lem:dyadic-round}(1), lifting to $H_i$, and finishing inside blocks and small components via spanning trees---realizes $b^{(0)}$ on $H_0$ with edge loads below $1/3$ (in fact $o(1/\log r)$), in $O(v r^{0.94})$ deterministic time.
\end{enumerate}
\end{lemma}
\begin{proof}
For part (1), at each level $i$ and each fixed walk time $t\in\{0,\dots,T_i-1\}$, changing one column's proposal tape affects only rows within distance $T_i$ (at most $N^{o(1)}$ edges), so the first-proposal cut count concentrates reliably within $V_{\mathrm{dev}}$ of its conditional mean. By Lemma~\ref{lem:bip-columns}(2), the minimum over $t$ has conditional mean $O(v_i s_i/Z_i)$, so the chosen time $t_i$ cuts reliably $O(v_i s_i/Z_i)+V_{\mathrm{dev}}$ edges. Likewise, the work majorant over all $T_i$ trials has mean $O(v_i s_i T_i^5 D_{\mathrm{b},i}\log R_i + v_i T_i s_i) = O(v_i d_i^{0.94})$ and concentrates within $V_{\mathrm{dev}}$. For detection, before picking $t_i$, the count of unassigned vertices with proposal probability at least $1/400$ concentrates within $V_{\mathrm{dev}}$ of $O(v_i d_i^{-5})$ for every $t$; for the rest, detection isolations concentrate reliably given $t_i$. Small-piece decomposition and verification cuts concentrate via independent piece tapes (each affecting at most $R_i s_i$ edges), and pruning is deterministic. Thus level $i$ adds reliably $O(v_i s_i/Z_i)+V_{\mathrm{dev}}$ cuts and $O(v_i d_i^{0.94})+V_{\mathrm{dev}}$ work.

To propagate cuts down from level $i+1$ to level $i$, note that the number of trimmed edges at level $i+1$ has mean $O((v_i/B_i)p_{i+1}d_{i+1}\exp(-\Omega(p_{i+1}d_{i+1})))$ and concentrates reliably within $V_{\mathrm{dev}}$. Dividing the level-$(i+1)$ sample cuts, trims, and the uniform sampling error of Lemma~\ref{lem:bip-sampling}(2) by $p_{i+1}$ (note that the $\sqrt{v d_{i+1} L/p_{i+1}}$ term is $O(V_{\mathrm{dev}})$ for large $N$), a bound $K v_{i+1}s_{i+1}/Z_{i+1}$ at level $i+1$ propagates to at most
\[
  O\!\left(\frac{v_i}{B_i}\Bigl(K d_{i+1}^{1-0.0005} + \sqrt{d_{i+1}/p_{i+1}} + 1/p_{i+1}\Bigr)\right)
\]
plus $V_{\mathrm{dev}}\cdot\polylog(N)$ at level $i$. For large parameters the coefficient of $K$ is at most $v_i s_i/(2Z_i)$, and the additive errors sum to $V_{\mathrm{dev}} N^{o(1)} = o(v_0 s_0/Z_0)$. Starting from the Stage-1 bound at $f=j$ (or $0$ at $f<j$), induction gives $O(v s_0/Z_0)$ cuts at level $0$. Initial work sums geometrically because $v_{i+1} d_{i+1}^{0.94} \le v_i d_{i+1}^{-0.05}$.

For part (2), conservation inside every coarse part guarantees that every $b^{(i)}$ sums to zero on every level-$i$ class (even if tests fail, every residual stays bounded by $d_i^4$: inductively, the level-$(i+1)$ demand is at most $d_{i+1}$ times twice the level-$i$ residual bound plus $1$, which stays below $d_{i+1}^2$ since $d_i\le d_{i+1}^{10^{-5}}$). When all local tests pass, for every $i>0$ the block sums satisfy $\|b^{(i)}\|_\infty \le d_i \epsilon_{i-1} = d_i^{-90000}$, so local flows at level $i>0$ have edge loads at most $d_i^{-1000}$. At the top level $f$, if $f=j$ global coarse routing adds load at most $L^{-50000}$ (with $d_j\le L^{1000}$), while if $f<j$ spanning trees on the small components of size below $B_f\le d_{f+1}$ add load at most $2d_{f+1}\epsilon_f$. Inductively from $f$ down to $0$, assuming level $i+1$ has edge loads at most $d_{i+1}^{-40}$, rounding to grid $1/R_i$ by Lemma~\ref{lem:dyadic-round}(1) and routing inside blocks and small components adds at most $2d_{i+1}\epsilon_i + (d_{i+1}+1)(d_{i+1}^{-40}+1/R_i)$ to each edge of $H_i$, maintaining load at most $d_i^{-40}$ for $i>0$ and load $o(1/\log r) < 1/3$ at level $0$. Rounding costs $O(v_{i+1}s_{i+1}\log R_{i+1})$ per level, fitting within $O(v r^{0.94})$.
\end{proof}

\section{Nested Resampling Tables and Local Probability Amplification}\label{sec:bip-lll}

In the hierarchy $H_0,\dots,H_f$ of Section~\ref{sec:bip-hierarchy}, the local transport tests at level $0$ fail with probability $\exp(-\Omega(u_0^{0.04}))$, which is far larger than $1/\poly(N)$ when $u_0$ is small. In this section we amplify local failure probabilities across the hierarchy using nested Moser--Tardos resampling tables~\cite{MoserT10} analyzed by chronological witness DAGs~\cite{HaeuplerH17}. A key challenge is that simulating a full lower-level computation inside a higher-level test would multiply the locality radius across levels. We avoid this by testing an early \emph{snapshot} of the lower level while ruling out crowded resampling regions, long causal histories, and scheduling identifier collisions.

\subsection{Nested variables, metric, and inductive invariants}\label{sec:bip-nested}

Fix the hierarchy of graphs $H_0,\dots,H_f$, the top-level global coarse partition (when $f=j$), the \emph{eligible list} of ordinary edges at level $0$, and an arbitrary fixed walk-time vector $\mathbf{t}=(t_0,\dots,t_f)\in\prod_{i=0}^f \{0,\dots,T_i-1\}$. Also fix independent random tapes for first proposals at every walk time and for small-piece decompositions (indexed by column and by the minimum vertex of each piece, using deterministic incidence orders and capped decomposer budgets). All probability bounds in Sections~\ref{sec:bip-lll} and~\ref{sec:bip-replay} hold uniformly for every fixing of these frozen data.

\paragraph{Recursive random variables.}
At level $0$, the active random variables are the ordinary fair signs (one per edge in the eligible list, anchored at its left endpoint) together with the level-$0$ detection and small-piece verification coins anchored at vertices. At level $i>0$, the independent random variables are the entire Moser--Tardos resampling tables of the level-$(i-1)$ algorithm (each table being a sequence of independent draws of one level-$(i-1)$ variable, padded to $\ceil{10^4 a_{i+1}/a_i}+10$ entries---sufficient for the full level-$(i-1)$ run since every synchronous round selects an independent set and advances each variable at most once, for at most $\ceil{B/a}+\ceil{3A/a}$ advances---and extended conceptually to infinite sequences for tail bounds), together with the level-$i$ detection and verification coins and auxiliary random scheduling strings described below. Group all random coordinates anchored at a site $v$ into a single site variable; note that any edge $e=uv$ in the eligible list has distance $100\ceil{\log(4+d_0)}\ll u_0^{0.022}$ between its endpoints, so any level-$0$ padded computation ball touching $e$ contains its anchored site.

\paragraph{Scales and metric.}
Define the event weight scales and absolute constants
\[
  a_i \;=\; \floor{u_i^{0.03}}, \qquad W_{\max} \;=\; 10^6, \qquad \eta \;=\; 10^{-100}.
\]
(We may raise the absolute degree cutoff $D_{\mathrm{base}}=2^{C_H}$ as needed so all asymptotic inequalities hold uniformly.) At a transition from level $i$ to level $i+1$, write $a=a_i$, $A=a_{i+1}$, and $B=\floor{A^{0.9}}$ (so the snapshot radius $O(W_{\max}\eta B)$ is $o(\eta A)$, preventing diameter blowup across $O(\log^* N)$ levels). By the threshold recurrence~\eqref{eq:bip-thresholds} and~\eqref{eq:bip-scale-sep}, we have the strict scale separation
\begin{equation}\label{eq:bip-trans-sep}
  \log A \;=\; o(a^{0.01}), \qquad a^c \;=\; o(A) \text{ for every fixed } c>0, \qquad u_{i+1}^{0.024} \;=\; o(B).
\end{equation}

Equip the set of sites through level $i$ with the shortest-path metric $\dist_i$ in which every eligible-list edge, reserve edge, or block link introduced at level $b\le i$ has length $100\ceil{\log(4+d_b)}$ (charging a block link at its upper endpoint $b$, and storing each site's single upward block link separately from its same-level adjacency list). Distances only decrease as levels are added. Because the sum of $e^{-\text{length}/2}$ over all incident edges at any site is below $1/2$, every ball of radius $z$ contains at most $e^z$ sites, and all walks of length at most $z$ from a site can be listed in $O(e^{2z})$ time (skipping any adjacency list whose uniform edge length exceeds the remaining distance budget). Moreover, one level-$i$ transport calculation (computing local classes, pruning sets, and flows given supplied inputs and coarse data) has metric radius and logarithm of local work at most $u_i^{0.022}$.

\paragraph{Inductive event specification.}
Each bad event $E$ at level $i$ has a fixed \emph{footprint} (a set of sites covering its listed site variables, its accessed coarse-data sites, and a designated naming site), independent of all random draws and supplied labels, and an integer \emph{weight} $w(E)\in[a_i, W_{\max}a_i]$. Two events \emph{conflict} if their variable lists intersect (including self-conflict). We maintain inductively across levels $i=0,\dots,f$ that for every fixing of higher coarse data and frozen preparation tapes, every level-$i$ event $E$ of weight $w$ satisfies:
\begin{enumerate}
  \item \emph{Probability and symmetry:} $\Prb[E]\le e^{-w}$, and $E$ is invariant under simultaneously negating all ordinary sign bits across all tables.
  \item \emph{Locality:} the footprint of $E$ has $\dist_i$-diameter at most $\eta_i w$ and size at most $\exp(a_i^{0.96})$, where $\eta_i\le\eta$.
  \item \emph{Incident multiplicity:} at most $\exp(\xi_i w)$ level-$i$ event names of weight $w$ have footprints containing any given site, where $\xi_i\le\eta$.
\end{enumerate}
At level $0$, we group the local transport failures at each site (input magnitude exceeding $d_0^{0.56}$, residual exceeding $\epsilon_0$, or a relevant miss) into one event of weight $a_0$ padded by its local transport ball of radius $u_0^{0.022}\le (\eta/8)a_0$ (so diameter is at most $(\eta/4)a_0$); probability at most $e^{-a_0}$ and sign-reversal invariance are verified in Lemma~\ref{lem:bip-snapshot} below.

\subsection{Witness DAGs, schedules, and local maximality}\label{sec:bip-schedules}

Following Moser and Tardos~\cite{MoserT10} and Haeupler and Harris~\cite{HaeuplerH17}, resampling an event $E$ advances the table pointers of every site variable in $E$'s list by one. A \emph{record} (witness DAG) is a finite multiset of event occurrences with all conflicting pairs oriented chronologically (with copies of the same event totally ordered). A record is \emph{compatible} if every occurrence holds when reading each variable at index $1$ plus the number of strictly earlier occurrences in the record using that variable. Because occurrences read disjoint table cells, a compatible record of total weight $z$ holds with probability at most $e^{-z}$, and disjoint-variable families of compatible records multiply their probability bounds. Every downward-closed subset (\emph{ideal}) of a compatible record is compatible. A record is \emph{collectible} if all its sinks conflict with a common event (the \emph{collector}, not itself required to hold). Call a record \emph{loosely connected} if its occurrences are connected when linking pairs at conflict distance at most $3$ in the level-$i$ event conflict graph.

\begin{lemma}[Witness DAG counting and component bounds]\label{lem:bip-dag-count}
At level $i$ with scale $a=a_i$ and inductive parameters $\eta_i,\xi_i\le\eta$:
\begin{enumerate}
  \item \textup{(Sharp connected count.)} For $z\le 10^4 A$, the number of connected records of total weight $z$ having an occurrence incident to a specified site is at most $\exp\bigl((\xi_i + O(a^{-0.04}))z\bigr)$.
  \item \textup{(Loose arbitrary-weight count.)} For every integer $z\ge a$, the number of loosely connected records of total weight $z$ having an occurrence within conflict distance $3$ of a specified site is at most $\exp(10^9\eta z)$.
  \item \textup{(Component covering bound.)} In any prefix of an execution at level $i$, let $\mathcal{C}$ be a connected component of ever-violated names in the conflict graph; adjoining a maximal independent subset of ever-violated names outside the closed neighborhoods of selections in $\mathcal{C}$ as dummy final sinks yields a compatible loosely connected record covering $\mathcal{C}$, with distinct components using disjoint variables. Consequently, for any site, the sum of $e^{-z}$ over all possible component records of weight $z$ touching (or covering an event touching) that site is at most $e^{-0.9z}$, and product bounds hold for any jointly realizable family of components.
\end{enumerate}
\end{lemma}
\begin{proof}
For part (1), encode a connected record on $k\le z/a$ occurrences by a plane spanning tree rooted at the incident occurrence, specifying for each tree edge a shared site in the parent footprint (at most $\exp(a^{0.96})$ choices) and the child name incident there (at most $\exp(\xi_i w)$ choices), together with the weights and a chronological permutation of the $k$ nodes ($O(k\log(2+W_{\max}A)) = o(a^{0.1})k$ bits). Because $a^{0.96}k\le a^{-0.04}z$, the log count is at most $(\xi_i+O(a^{-0.04}))z$.

For part (2), allow up to two intervening names per spanning-tree edge to handle conflict distance $3$ (each intervening name adds at most $W_{\max}a$ weight-equivalent choices, bounded by $10^8\eta$ per unit weight). To avoid the $\log k$ factor of a permutation at arbitrary $z$, note that the indegrees of the copies uniquely determine an acyclic orientation of the conflict edges (any discrepancy contains a directed cycle). Moreover, acyclicity forbids any $y\in N[x]$ from sitting between two copies of $x$ ($x^{(2)}\to y\to x^{(1)}\to x^{(2)}$), so the in-neighborhoods of identical copies $x^{(1)}<\dots<x^{(m_x)}$ are strictly nested, giving at most $\binom{\sum_{y\in N[x]} m_y}{m_x}$ choices for their indegrees. Hence the number of acyclic orientations is at most
\[
  \frac{\prod_x \bigl(\sum_{y\in N[x]} m_y\bigr)^{m_x}}{\prod_x m_x!} \;\le\; \bigl(e D_{\mathrm{conf}}\bigr)^{\sum_x m_x}
\]
by weighted AM--GM with weights $m_x/\sum m_y$, where the closed conflict degree satisfies $D_{\mathrm{conf}}\le e^{3W_{\max}\eta a}$ by the footprint size and incident count invariants. Combining tree choices and orientation bounds gives at most $\exp(10^9\eta z)$.

For part (3), every dummy sink was violated and had no variable modified by any selection, so it still holds at the end of the prefix and is compatible with all earlier selections. Because every node of $\mathcal{C}$ is at conflict distance at most $1$ from either a selection or a dummy sink, any two adjacent nodes of $\mathcal{C}$ correspond to record occurrences at conflict distance at most $3$, making the record loosely connected. Summing the compatibility bound $e^{-z}$ over the count of part (2) gives at most $e^{-(1-10^9\eta)z}\le e^{-0.9z}$.
\end{proof}

\paragraph{Nonfinal versus final schedules.}
At a \emph{nonfinal} level $i<f$, the resampling schedule executes two phases on the currently violated events:
\begin{enumerate}
  \item \emph{Snapshot phase:} Run $\ceil{B/a}$ synchronous rounds, in each round selecting every currently violated event that is a local minimum (under a fixed total order) among its conflicting currently violated neighbors, and advancing all selected events simultaneously. The state immediately after this phase is called the \emph{snapshot}.
  \item \emph{Local-MIS phase:} Run $\ceil{3A/a}$ synchronous rounds, in each round attempting to select a maximal independent set of the currently violated conflict graph using the bounded local algorithm of Lemma~\ref{lem:bip-local-mis} below, and advancing all selected events simultaneously.
\end{enumerate}
At the \emph{final} level $f$, we omit the local-MIS phase entirely and run only
\[
  q_* \;=\; \ceil{100\ceil{\log(4+N)}/a_f}
\]
synchronous local-minimum rounds, then check whether any violation remains.

Observe why both schedules drive down violations: if an event is violated after $q$ local-minimum rounds, its ever-violated component contains at least $q$ selections (in each preceding round, either a neighbor advanced or a descending chain in the violated graph led to a selection). Thus at the final level $f$ with fixed walk times, Lemma~\ref{lem:bip-dag-count}(3) bounds the probability that any violation touches a given site after $q_*$ rounds by $\sum_{z\ge q_* a_f} e^{-0.9z}\le N^{-80}$. Similarly, if every round in a sequence of $q$ local-MIS rounds is truly maximal, any surviving violation has a causal single-sink record with at least $q$ selections (weight at least $qa$).

\begin{lemma}[Bounded sequential local MIS]\label{lem:bip-local-mis}
At a nonfinal level $i<f$, equip every level-$i$ event name with an independent random scheduling string of $\ceil{10^9 A}$ bits (stored at its naming site as part of the level-$(i+1)$ draw and reused across all rounds). Let $P_{\mathrm{mis}} = 2^{\ceil{100 W_{\max}\eta a}}$ and $F_{\mathrm{mis}} = a^{20}$. There is a deterministic local rule simulated sequentially on the active violated conflict graph that inspects conflict distance at most $F_{\mathrm{mis}}$ and performs at most $P_{\mathrm{mis}}^{20} \le e^{10^{12}\eta a}$ operations per active name, always outputs an independent set of active names, and outputs a \emph{maximal} independent set at every active name $x$ whose $F_{\mathrm{mis}}$-ball in the active graph has size at most $P_{\mathrm{mis}}$ and carries pairwise distinct scheduling strings.
\end{lemma}
\begin{proof}
We simulate the network-decomposition bit phases of Rozho\v{n} and Ghaffari~\cite[Lemma~2.4]{RozhonG20} locally on the active conflict graph. First, in one gather of radius $2(\log P_{\mathrm{mis}})^{12}$, each active name reduces its $\ceil{10^9 A}$-bit string to an $O(\log P_{\mathrm{mis}})$-bit identifier consisting of a prime $p$ and its residue modulo $p$, picking the least prime that separates its string from every other string in the gathered ball. Since each pair of distinct $\ceil{10^9 A}$-bit strings shares fewer than $\ceil{10^9 A}$ prime divisors, the first $2 P_{\mathrm{mis}}\ceil{10^9 A}+1$ primes (all below $P_{\mathrm{mis}}^3$ by the prime number theorem) always contain a separating prime, found by trial division.

Next, run $\ceil{\log P_{\mathrm{mis}}}+2$ color classes sequentially on the remaining active vertices. Within one color class, each remaining vertex starts as a singleton cluster labeled by its reduced $b$-bit identifier ($b=O(\log P_{\mathrm{mis}})$). For each bit $1,\dots,b$ in order, clusters with bit $1$ (\emph{blue}) grow while adjacent vertices in clusters with bit $0$ (\emph{red}) apply to one neighboring growing blue cluster. A growing blue cluster accepts all applicants if their count exceeds its current size divided by $2b$, and otherwise removes its applicants from this color class and stops growing for this bit phase. Since cluster sizes grow by $(1+1/(2b))$ per acceptance and remain inside the local $P_{\mathrm{mis}}$-bounded ball, all clusters stop within $O(b\log P_{\mathrm{mis}})$ steps; after all $b$ bits, surviving clusters of distinct labels are nonadjacent and have radius $O(b^2\log P_{\mathrm{mis}})$ (carrying center IDs to distinguish remote clusters sharing a reduced label). Process each surviving cluster greedily against earlier colors to add vertices to the independent set, and pass removed vertices to the next color class. Charging each removal to the stopping blue cluster shows that in any ball, the uncolored (removed) count passed to the next color class drops by at least half per color class (relative to a ball enlarged by $O(b^2\log P_{\mathrm{mis}})$), so $\ceil{\log P_{\mathrm{mis}}}+2$ classes exhaust every valid ball within total conflict radius below $(\log P_{\mathrm{mis}})^{12} < F_{\mathrm{mis}}$.

To make the sequential cost unconditional even when a ball exceeds $P_{\mathrm{mis}}$ or identifiers collide, cap every flood at $P_{\mathrm{mis}}$ distinct sources (discarding excess by fixed order), apply default decisions on inconsistent messages, and drop any conflicting winners at the end. Transmitting lists across edges inside a $P_{\mathrm{mis}}$-capped ball costs at most $P_{\mathrm{mis}}^{20}$ operations per active vertex per step, and truncation never triggers under the stated ball and distinctness hypotheses.
\end{proof}

\subsection{Next-level bad events, determinism, and amplification}\label{sec:bip-next-events}

Given level-$i$ events, we define the level-$(i+1)$ bad events as follows. Lift any level-$i$ footprint to level $i+1$ by adjoining the level-$(i+1)$ local transport balls (including block links) needed to supply the coarse data to its sites; this adds radius and log size at most $h' = u_{i+1}^{0.023}$ per site. Around any site $x$, call the $\dist_{i+1}$-ball of radius $10h'$ its \emph{core} (note that $10F_{\mathrm{mis}}$ level-$i$ conflict steps fit inside $h'$ by~\eqref{eq:bip-trans-sep}), and set the dense-ball radius $D_* = \ceil{10^5 W_{\max}\eta B} + 100h'$. All record tests below are evaluated on the \emph{initial} level-$i$ tables of the current level-$(i+1)$ draw.

We include four families of level-$(i+1)$ events (all footprints padded with every site variable they contain):
\begin{enumerate}
  \item \emph{Collectibles (weight $z\in[A,3A]$):} Every compatible level-$i$ collectible of weight $z\in[A,3A]$ (with collector specified), on the lifted union of its occurrences and collector.
  \item \emph{Snapshot local tests and gated misses (weight $A$ or $5A$):} At each site $x$, the level-$(i+1)$ local residual tests (at tightened threshold $\epsilon_{i+1}/2$, omitting input-size tests since lower-level success implies them) evaluated on the level-$i$ \emph{snapshot}, with weight $A$ and footprint a ball of radius $10^3 W_{\max}\eta B + 20h'$ (enlarged by $u_i^{0.022} = o(B)$ to evaluate each level-$i$ output from site values). In addition, a \emph{gated miss} event of weight $5A$ triggers if a level-$(i+1)$ miss lies in the $u_{i+1}^{0.022}$-neighborhood of $x$ (which covers the $4J_{i+1}T_{i+1}$ no-miss radius required by~\eqref{eq:bip-return-spread}) \emph{and} either (a) some loosely connected compatible level-$i$ record of weight $[B,2B]$ touches the core of $x$ inside the $D_*$-ball, or (b) a specified compatible single-sink record of weight $[B,A)$ has its sink inside the $D_*$-ball (adjoining that lifted record to the footprint).
  \item \emph{Crowding events (weight $5A$):} At each site $x$, an existential test over the $D_*$-ball asking whether there exists a level-$i$ record of weight in $[100A,103A]$ inside the $D_*$-ball that partitions into loosely connected groups each touching the core of $x$ and having weight at least $B/2$, where occurrences of total weight at most $B^{0.6}$ may be \emph{marked} and left untested (while still counting toward table indices). In the unmarked version, use the $D_*$-ball alone; in the marked version, require additionally a specified compatible single-sink record of weight $[B,A)$ with sink in the $D_*$-ball, adjoining its lifted footprint.
  \item \emph{Identifier collisions (weight $W_{\max}A$):} Two sub-cases, both requiring two distinct level-$i$ names $u,v$ whose $\ceil{10^9 A}$-bit scheduling strings are equal: (a) \emph{light collision}, specified by a loosely connected compatible level-$i$ record of weight at most $103A$ made connected by a spanning tree using at most $10F_{\mathrm{mis}}$ intervening names (total $\dist_{i+1}$-diameter before lifting at most $5\eta A$), with $u$ and $v$ at conflict distance at most $1$ from the record; or (b) \emph{gated collision}, specified by a compatible single-sink level-$i$ record $\mathcal{I}(w)$ of weight in $[B,A)$ with sink $w$, together with $u$ and $v$ within conflict distance $2F_{\mathrm{mis}}$ of $w$ (footprint equal to the lifted $\mathcal{I}(w)$ plus $u,v$ and shortest conflict paths of length $\le 2F_{\mathrm{mis}}$ to $w$).
\end{enumerate}

\begin{lemma}[Deterministic correctness from avoiding level-$(i+1)$ events]\label{lem:bip-crowd}
Suppose no level-$(i+1)$ event in families 1--4 holds on a level-$(i+1)$ draw. Then:
\begin{enumerate}
  \item Every local-MIS round of the level-$i$ run is truly maximal on the active violated graph, and the level-$i$ run terminates with zero remaining violations.
  \item Every actual level-$(i+1)$ local test (both input bounds and final residuals at threshold $\epsilon_{i+1}$ on the final level-$i$ outputs) passes.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider the complete level-$i$ run and its ever-violated component records (with final dummies). Because family 1 does not hold, every compatible single-sink record has weight strictly below $A$ (otherwise taking a minimal sink whose ideal reaches $A$ and adding its predecessor ideals until first reaching $A$ produces a collectible of weight in $[A,3A]$).

We first claim that around every site $x$, all level-$i$ components of weight at least $B$ together contribute less than $100A$ total weight of occurrences lying within $2F_{\mathrm{mis}}$ conflict steps of the inner ball of radius $5h'$ around $x$. Suppose for contradiction that they contribute at least $100A$. Form the subgraph of record occurrences within loose distance $\ceil{2B/a}$ of any counted occurrence; every component meeting a counted occurrence has weight at least $B$ and lies within $D_*/4$. Traverse these components one by one from counted occurrences, adding predecessors of each visited node as follows: run backward BFS along directed conflicts among newly visited nodes, stopping at already included nodes; let $q_{\mathrm{lay}}=\ceil{3B/a}$. If the search reaches layer $q_{\mathrm{lay}}$, pick a layer between $q_{\mathrm{lay}}$ and $2q_{\mathrm{lay}}$ of minimum weight, include nodes through that layer, and \emph{mark} that layer (otherwise include the entire search). Each clipped search adds weight in $[B,A)$ and marks weight at most $A/q_{\mathrm{lay}}$. Stopping upon first reaching total weight $100A$ (and finishing the last group to weight at least $B/2$ if needed, adding less than $B/2+A$, so total weight lies in $[100A,103A]$) produces at most $103A/B$ clipped searches, hence total marked weight at most $(103A/B)(A/q_{\mathrm{lay}}) < B^{0.6}$. Every unmarked occurrence has all its immediate conflicting predecessors included (even across searches), so its table indices are exact. Moreover, if any node was marked, the corresponding full single-sink search provides a mark-free (fully compatible) anchor of weight in $[B,A)$. This witnesses a crowding event in family 3, a contradiction.

From this crowding bound, part (1) follows directly. First, if an active $2F_{\mathrm{mis}}$-ball ever contained more than $P_{\mathrm{mis}}$ active names, covering them by selections or dummies would place at least $P_{\mathrm{mis}}/D_{\mathrm{conf}} > 103A$ weight in one component inside the ball, contradicting the claim. Second, suppose two distinct active names $u,v$ within conflict distance $2F_{\mathrm{mis}}$ shared identical scheduling strings. Let $I$ be a maximal independent subset of a shortest active path between $u$ and $v$ (so $|I|\le 2F_{\mathrm{mis}}+1$), and consider the single-sink predecessor ideals $\mathcal{I}(w)$ for $w\in I$ (each of weight $<A$ since family 1 does not hold):
\begin{itemize}
  \item If some $w\in I$ has $|\mathcal{I}(w)|\ge B$, then $\mathcal{I}(w)$ together with $u,v$ (both within conflict distance $2F_{\mathrm{mis}}$ of $w$) witnesses a gated collision in family 4(b).
  \item Otherwise every $w\in I$ has $|\mathcal{I}(w)| < B$, so $R=\bigcup_{w\in I}\mathcal{I}(w)$ has total weight at most $|I|B \le (2F_{\mathrm{mis}}+1)B = o(A) < 103A$, diameter at most $2\eta B + O(F_{\mathrm{mis}}W_{\max}\eta a) \le 5\eta A$, and is connected by at most $10F_{\mathrm{mis}}$ intervening names along the active path, witnessing a light collision in family 4(a).
\end{itemize}
Hence Lemma~\ref{lem:bip-local-mis} guarantees maximality in every local-MIS round, so $\ceil{3A/a}$ rounds leave no violation (a surviving violation would have a single-sink record of weight at least $3A>A$).

For part (2), input bounds at level $i+1$ follow automatically from level-$i$ termination (Lemma~\ref{lem:bip-hier-init}). Consider any site $x$ at level $i+1$. If no level-$i$ output read by $x$'s transport computation changes after the snapshot, the snapshot test at threshold $\epsilon_{i+1}/2$ already certifies the actual residual at threshold $\epsilon_{i+1}$. If some read output \emph{does} change after the snapshot, backtracking that post-snapshot selection through the local-minimum rounds shows that its component has weight at least $B$ and meets the core of $x$. Running a loose BFS from this selection and adding each visited node's predecessor ideal either encounters a node whose single-sink ideal has weight in $[B,A)$ inside the $D_*$-ball (triggering gate~(b)), or adds weight less than $B$ per step until first landing in $[B,2B]$ (triggering gate~(a)). Thus the absence of gated miss events guarantees that no level-$(i+1)$ miss lies within distance $4J_{i+1}T_{i+1}$ (indeed within $u_{i+1}^{0.022}$) of $x$. By the crowding claim, fewer than $100A/a$ post-snapshot selections touch $x$'s neighborhood, and each affects at most $\exp(a^{O(1)}) < R_{i+1}^{0.001}$ level-$i$ residuals by~\eqref{eq:bip-scale-sep}. On small pieces without misses, zero-sum conservation directly certifies the residual bound; on remaining sets, equation~\eqref{eq:bip-return-spread} bounds the ideal change between snapshot and final outputs by $(100A/a)R_{i+1}^{0.001}\cdot 2d_{i+1}^4 R_{i+1}^{-0.9} < \epsilon_{i+1}/10$, and the two grid-rounding discrepancies add at most $2\epsilon_{i+1}/10$. Together with the snapshot bound $\epsilon_{i+1}/2$, the actual residual is below $\epsilon_{i+1}$.
\end{proof}

\begin{lemma}[Snapshot concentration and preservation of inductive invariants]\label{lem:bip-snapshot}
For every level $i\ge 0$, every level-$i$ event satisfies the three inductive invariants (probability $\le e^{-w}$ and sign-reversal invariance; $\dist_i$-diameter $\le\eta_i w$ and footprint size $\le\exp(a_i^{0.96})$; incident count $\le\exp(\xi_i w)$) with $\eta_i,\xi_i<\eta$.
\end{lemma}
\begin{proof}
At level $0$, a relevant miss occurs with probability $\exp(-\Omega(u_0^{0.04})+O(u_0^{0.022}))\ll e^{-a_0}$. Conditional on no miss and on the level-$0$ coins, independent fair signs give input failure probability $2\exp(-\Omega(r^{0.12}))$, and on remaining outputs the sum of squared sign coefficients is at most $4r R_0^{-0.9}$ by~\eqref{eq:bip-return-spread}, so Hoeffding's inequality bounds residual failure at $\epsilon_0/2$ by $\ll e^{-a_0}$; small pieces pass deterministically by zero sum when input bounds hold. Sign-reversal invariance holds because all shipments round toward zero.

For the inductive step $i\to i+1$, sign-reversal invariance is preserved: negating all ordinary sign cells leaves all partitions, violations, record checks, and schedules unchanged while negating all residuals. We verify the probability of snapshot residual tests (family 2): for any output site $y$ and the corresponding transport coefficients $w_x = M(v(x), y)\in[0, R_{i+1}^{-0.9}]$ (summed across blocks, so $\sum_x w_x\le d_{i+1}$), let $Y_x$ be the sum of the two actual level-$i$ residuals at site $x$ at the snapshot. First truncate the level-$i$ schedule at $b_* = \ceil{100\ln R_{i+1}/a} < \ceil{B/a}$ local-minimum rounds. Each truncated output reads a ball of radius at most $100 W_{\max}\eta a(b_*+1) + a^{O(1)}$, giving a dependency graph of closed degree $q'\le R_{i+1}^{0.001}$ by~\eqref{eq:bip-scale-sep}. Color this graph greedily with $q'$ colors; within each color, the truncated variables are independent, centered by sign-reversal symmetry, and bounded by $d_{i+1}^4$. Hoeffding's inequality with $\sum w_x^2\le d_{i+1}R_{i+1}^{-0.9}$ bounds the truncated sum exceeding $\epsilon_{i+1}/8$ by
\[
  2q'\exp\!\left(-\frac{\epsilon_{i+1}^2 R_{i+1}^{0.9}}{128 (q')^2 d_{i+1}^9}\right) \;\ll\; e^{-100A}.
\]
Any difference between the $b_*$-round truncation and the snapshot requires a level-$i$ component record of weight $z\ge 100\ln R_{i+1}$. Charge each such component record $R$ the maximum possible discrepancy $f(R) = 2d_{i+1}^4\sum_{x\in N(R)} w_x$ over sites $x$ within $a^{O(1)}$ of $R$'s footprint. Setting $\lambda = R_{i+1}^{0.5}$ gives $\lambda f(R) \le z/10$ by the ball-size bound, so $e^{\lambda f(R)}-1 \le \lambda f(R) e^{\lambda f(R)} \le \lambda f(R) e^{z/10}$. Expanding $\prod (1+(e^{\lambda f(R)}-1))$ over disjoint realized large component records, applying Lemma~\ref{lem:bip-dag-count}(3), and swapping sums over $R$ and $x$ yields
\[
  \ln\E\bigl[e^{\lambda|\text{diff}|}\bigr] \;\le\; \sum_{\text{large records }R} e^{-z(R)}(e^{\lambda f(R)}-1) \;\le\; 2\lambda d_{i+1}^5 R_{i+1}^{0.001} \sum_{z\ge 100\ln R_{i+1}} e^{-0.8z} \;=\; o(1).
\]
By Markov's inequality, $\Prb[|\text{diff}|>\epsilon_{i+1}/8] \le 2\exp(-\lambda\epsilon_{i+1}/8)\ll e^{-100A}$ by~\eqref{eq:bip-scale-sep}. Adding the level-$(i+1)$ miss probability $\exp(-\Omega(u_{i+1}^{0.04})+O(h'))\ll e^{-5A}$ covers all of family 2 (including gated misses and small pieces).

For family 1, compatibility gives probability at most $e^{-z}$. For family 3, merging any conflicting groups in a crowding record of weight $z\in[100A,103A]$ produces at most $2z/B$ pairwise variable-disjoint groups (hence no cross-group chronological edges, and all unmarked occurrences across groups read disjoint table cells) rooted in the core, costing $O((h'+\log A)z/B)=o(z)$ in the exponent plus $1$ bit per occurrence for marks, while compatibility on unmarked nodes gives probability at most $e^{-z+B^{0.6}}$; summing gives $\ll e^{-5A}$ even without the anchor. For family 4 (both sub-cases), two independent $\ceil{10^9 A}$-bit strings agree with probability $2^{-\ceil{10^9 A}}\ll e^{-W_{\max}A}$.

Finally, we check the diameter and incident-count coefficients across arbitrary height. Every lifted collectible of weight $z$ has diameter at most $\eta_i(z+W_{\max}a)+2h'$ and log incident count at most $(\xi_i+O(a^{-0.04}))(z+W_{\max}a)+O(h'+\log A)$. A crowding ball with attachment has diameter at most $\eta_i A + O(W_{\max}\eta B+h')$ at weight $5A$, and log incident count at most $(\xi_i+O(a^{-0.04}))A + O(W_{\max}B+h'+\log A)$ (rooting either at the core or on the attachment). A light collision record (family 4(a), weight $W_{\max}A$) has diameter at most $5\eta A + O(h'+W_{\max}\eta a)$ and, encoding its connected tree with the at most $10F_{\mathrm{mis}}$ intervening names subdividing its edges, log incident count at most $104\eta A$; a gated collision record (family 4(b), weight $W_{\max}A$) has diameter at most $\eta_i A + O(F_{\mathrm{mis}}W_{\max}\eta a + h')\le 2\eta A$ and log incident count at most $2\eta A + O(a^{21})\ll \eta W_{\max}A$. Footprint log sizes are $O(W_{\max}B+h'+\log A+a^{0.96}) < A^{0.96}$. Thus starting with $\eta_0,\xi_0<\eta/4$ and updating $\eta_{i+1}\le\max\{\eta_i,\eta/2\}+O(a^{-0.04}+A^{-0.05})$ (and likewise for $\xi_{i+1}$) keeps $\eta_i,\xi_i<\eta$ across all levels by summability of $a_i^{-0.04}$.
\end{proof}

\section{Bounded Local Replay, Concentration, and the Single Pass}\label{sec:bip-replay}

We now show how to execute the nested resampling hierarchy in linear expected work while enforcing a deterministic polynomial cap on every replay's dependency radius (Section~\ref{sec:bip-impl}), prove simultaneous high-probability concentration of total sparse work over all candidate walk-length vectors (Section~\ref{sec:bip-conc}), and complete the single-pass deferred-exposure algorithm to prove Theorem~\ref{thm:bipartite} (Section~\ref{sec:bip-pass}).

\subsection{Sparse detection and bounded differential local replay}\label{sec:bip-impl}

\paragraph{Local query bounds and sparse directories.}
At scale $a=a_i$, all level-$i$ event names incident to a specified site can be enumerated and evaluated locally in at most $\exp(10^{30}\eta a)$ operations: inductively at $A=a_{i+1}$, enumerating connected or loosely connected trees of weight $z\le 200A$ from a root costs at most $\exp(10^{14}\eta z)$ times a single factor $\exp(O(10^{30}\eta a))=\exp(o(B))$ (additive in the exponent, not multiplied by the node count $k$) to query parent directories per tree prefix, and simulating the level-$i$ snapshot on shrinking balls costs $\exp(o(A))$. Evaluating an output of the \emph{full} level-$i$ run (including all $\ceil{3A/a}$ local-MIS rounds) takes radius at most $a^{O(1)}A$ and work at most $\exp(a^{O(1)}A)$.

To avoid allocating empty arrays across levels, initial (index-$0$) random cells sit in a flat $O(2v)$ per-site header for $O(1)$ access during the initial pass, while resampled cells (indices $>0$) are stored in sparse nested per-site directories keyed by table-index paths, generated lazily on first read. An initial chronological traversal runs each inner algorithm once, saves its snapshot via an undo log, and passes only sparse violation lists and output arrays upward.

\paragraph{Initial detection via doubling catalogues.}
On a fresh draw at level $i+1$, we discover all initially violated level-$(i+1)$ events starting solely from the list of initially violated level-$i$ events (without scanning all sites):
\begin{itemize}
  \item \emph{Catalogue of compatible loose records up to weight $200A$:} Build records in doubling weight bins $[s,2s)$ starting from $s=a$. For $s\le 16 W_{\max}a$, grow rooted searches directly from initially violated level-$i$ names. For $s>16 W_{\max}a$, every loosely connected record of weight in $[s,2s)$ contains a loosely connected ideal of weight in $[s/8,s/2)$: if some node has single-sink ideal of weight at least $s/2$, pick a minimal such node $u$ (either some direct predecessor has ideal in $[s/8,s/2)$, or adding direct predecessors' ideals---all pairwise at conflict distance at most $2$ via $u$---lands in $[s/8,s/4)$); otherwise, if no single-sink ideal lies in $[s/8,s/2)$ then every ideal weighs less than $s/8$ and traversing the loose graph adding ideals lands in $[s/8,s/4)$. Hence every bin-$s$ record extends a record already in an earlier bin, and emitting each record only from its lexicographically least qualifying subrecord avoids duplicates. By Lemma~\ref{lem:bip-dag-count}(2), the expected number of starts at a site is $O(\exp(-s/(100W_{\max})))$, while each search costs at most $\exp(10^{30}\eta a + 10^{16}\eta s)$, giving exponentially small expected work per site. This catalogue immediately yields all collectibles (family 1), all light collision candidates (family 4(a), growing connectors of total diameter $\le 10 W_{\max}\eta z$ from the spanning tree), and all gated collision candidates (family 4(b): every trigger $\mathcal{I}(w)$ of weight $[B,A)$ lies in the catalogue with probability $\le e^{-B}$, and scanning all level-$i$ names within conflict distance $2F_{\mathrm{mis}}$ of $w$ costs $\exp(O(a^{21})) = \exp(o(B))\ll e^{B/2}$).
  \item \emph{Progressive doubling for crowding events and gated misses:} Every unmarked crowding event (after merging conflicting groups) contains a compatible loosely connected group of weight at least $B/2$ in the catalogue; every marked crowding event or gated miss has a compatible trigger of weight at least $B/2$ or $B$ in the catalogue. For each triggered center within $O(D_*)$ of a catalogue record, search progressively at thresholds $s = 2^j B/8$ up to $100A$ for a prefix of weight in $[s,4s]$ with at most $B^{0.6}$ marked weight (either one loosely connected record rooted anywhere in the $D_*$-ball, or a union of core-touching groups), continuing to $2s$ only on a positive result and testing the full predicate after the final threshold. Each threshold-$s$ search costs at most $\exp(10^{25}\eta s)$ and succeeds with probability at most $e^{-0.8s}$. Exact walk matrices for gated misses are evaluated only at triggered centers.
\end{itemize}
Summing over all bins and thresholds yields expected initial detection work $O(e^{-a/10^{10}})$ per site, uniformly in supplied labels. Executing the synchronous rounds at level $i$ scans only the active violation list (charging nonfinal scans to first insertion since the round count is $O(A)$ with $\log A=o(a)$, and charging final-level scans to the exponential component tail in $q$), costing $O(e^{-a/2})$ expected work per site.

\paragraph{Differential local replay with a deterministic radius switch.}
When a level-$(i+1)$ selection advances site tables, we must update the stored full level-$i$ history and outputs so that level $i+1$ has exact returned arrays. Recomputing the entire level-$i$ run from scratch is too slow, whereas exploring an unbounded connected component of differences breaks high-probability concentration. We combine a differential local replay with a deterministic switch.

First we record a general observation bound for intermediate states of the level-$(i+1)$ execution.

\begin{lemma}[Intermediate-state witness observation bound]\label{lem:bip-obs}
Consider any fixed predicate $\mathcal{E}$ on level-$(i+1)$ variables involving $m'$ sites that holds with probability $p$ on a fresh draw. Across an entire level-$(i+1)$ execution, the expected number of times $\mathcal{E}$ holds immediately before or after a selection of a fixed level-$(i+1)$ name $E_*$ is at most $p\exp\bigl((m'+\exp(A^{0.96}))e^{-A/2}\bigr)$.
\end{lemma}
\begin{proof}
Adjoin the observation as a dummy sink (together with $E_*$ as a simultaneous dummy or tested occurrence) to the chronological witness DAG of its preceding selections; distinct observations of $E_*$ have distinct occurrence counts of $E_*$ and hence distinct records. Peel the witness DAG into layers by repeatedly removing sinks, attaching each node in a layer to one conflicting parent in the previous layer via a shared site variable. Overcounting by allowing at most one child per variable slot of a parent, each slot inductively contributes at most $1+e^{-A/2}$ because
\[
  \sum_{w=A}^{W_{\max}A} e^{\eta w - w}\bigl(1+e^{-A/2}\bigr)^{\exp(A^{0.96})} \;\le\; e^{-A/2}.
\]
Multiplying over the at most $m'+\exp(A^{0.96})$ initial variable slots at the dummy and $E_*$ yields the bound.
\end{proof}

Now fix $K_{\mathrm{rep}} = 5$ (since the full-run bound above gives radius and log work at most $a^{O(1)}A \ll A^2 < A^{K_{\mathrm{rep}}-2}$ uniformly on every draw, regardless of whether local MIS succeeds, including any nested lower-level replays whose radius $O(a^5)$ and log work $O(a^5)$ are absorbed into $a^{O(1)}$ by~\eqref{eq:bip-trans-sep}).

When a level-$(i+1)$ selection edits its footprint (of diameter at most $W_{\max}\eta A$), external input changes to the level-$i$ run are confined within $O(h')$ of the footprint. We replay the level-$i$ rounds forward in chronological order inside a doubling metric ball starting at radius $100 W_{\max}\eta A$, storing only differences from the old history (retaining unchanged exterior histories by sharing and stopping before any difference or active-graph traversal reaches within buffer $10h'$ of the ball boundary).
\begin{itemize}
  \item \emph{Normal completion:} If the replay finishes at radius $x\le A^{K_{\mathrm{rep}}}$, commit the updated local history entries.
  \item \emph{Deterministic switch:} If doubling would exceed radius $A^{K_{\mathrm{rep}}}$, abandon differential replay and reconstruct directly: by the deterministic dependency bound applied in reverse, every site whose level-$i$ history or output can possibly change lies within radius $2A^{K_{\mathrm{rep}}-2}$ of the edited footprint. Enumerate those sites and recompute their old and new histories directly from the two input configurations, in deterministic radius $O(A^{K_{\mathrm{rep}}-2})$ and deterministic work $\exp(O(A^{K_{\mathrm{rep}}-2}))$.
\end{itemize}

\begin{lemma}[Bounded differential replay cost]\label{lem:bip-replay}
For every site at level $i+1$, the expected total maintenance work (including switched reconstructions) is $O(e^{-A/10})$, and on every random draw every replay has deterministic dependency radius $O(A^{K_{\mathrm{rep}}})$ and deterministic work at most $\exp(O(A^{K_{\mathrm{rep}}}))$.
\end{lemma}
\begin{proof}
Outside the initial and terminal $O(h')$ buffers, any site reached by the differential replay at distance $x\ge 100 W_{\max}\eta A$ from the starting selection must be connected to the edited footprint by a chain of overlapping footprints of ever-violated events from the old and new level-$i$ runs (inactive tests transmit nothing, and schedule messages travel only along active edges). Removing repeated components yields a simple two-colored chain of level-$i$ component records (one color for the old run, one for the new run). Because each component of weight $z_c$ has diameter at most $20 W_{\max}\eta z_c$, the combined weight $z$ of the chain satisfies $z \ge x/(100 W_{\max}\eta)$.

In a fresh draw, any disjoint-variable family of component records of weight $z_{\mathrm{old}}$ (or $z_{\mathrm{new}}$) has joint probability at most $e^{-z_{\mathrm{old}}}$ (or $e^{-z_{\mathrm{new}}}$) and lifted site count $z\exp(o(A))$. Applying Lemma~\ref{lem:bip-obs} separately to the old-run family and the new-run family, taking the geometric mean of the two observation bounds (which requires no independence between the two runs) yields at most $e^{-0.49 z}$, and taking a further geometric mean with the unconditional selection bound $e^{-w/2}$ for the starting name of weight $w\ge A$ yields at most $e^{-w/4 - 0.24 z}$. Counting the two-colored connected occurrence multiset by a plane tree (steps of metric length $\le 10 W_{\max}\eta a$, color bits, and indegree-based acyclic orientations per color as in Lemma~\ref{lem:bip-dag-count}(2)) bounds the expected number of observations reaching distance $x\ge 100 W_{\max}\eta A$ for a fixed starting selection of weight $w$ by
\[
  e^{-w/5}\exp\!\left(-\frac{x}{1000 W_{\max}\eta}\right).
\]
Doubling up to radius $x$ costs at most $\exp(100x+o(A))$. Integrating against the tail over $x\ge 100 W_{\max}\eta A$ and summing over all starting names of weight $w\in[A, W_{\max}A]$ (which number at most $e^{\eta w}$) gives $O(e^{-A/10})$ per site. Finally, triggering the switch requires a boundary request at radius exceeding $A^{K_{\mathrm{rep}}}/2$, so the same bound with $x = A^{K_{\mathrm{rep}}}/3$ gives probability at most $e^{-w/5}\exp(-A^{K_{\mathrm{rep}}}/(3000 W_{\max}\eta))$, easily absorbing the $\exp(O(A^{K_{\mathrm{rep}}-2}))$ reconstruction cost and contributing less than $e^{-A}$ per site in expectation.
\end{proof}

\subsection{Simultaneous concentration across all walk-length vectors}\label{sec:bip-conc}

To concentrate the total sparse work without conditioning on which walk lengths minimize cuts, we analyze the uncapped execution (padding stopped schedules with empty rounds) for a fixed hierarchy $H_0,\dots,H_f$, eligible list, top coarse partition, frozen first-proposal and small-piece decomposition tapes, and an \emph{arbitrary} fixed walk-time vector $\mathbf{t}=(t_0,\dots,t_f)\in \prod_{i=0}^f \{0,\dots,T_i-1\}$. All remaining randomness groups into independent site tapes across the at most $2v$ sites. Within each round, process winners in canonical order (by naming site via two radix-$\ceil{\sqrt{2v}}$ sorting passes costing $O(\sqrt{v})$ per round on the initial traversal, then by local description).

Assign every unit of extra work (catalogue bin starts, progressive dense-search stages, active round scans, local scheduling, selection updates, and differential or switched replay charges---defined purely by the chronological boundary requests, independent of memory layout) to its starting site and scale, multiplied by any fixed polynomial in $r$ needed to cover affected incidence scans. Let $Y(\mathbf{t})$ be the sum of all local work charges across all sites and levels $0,\dots,f$. By Section~\ref{sec:bip-impl} and Lemma~\ref{lem:bip-replay}, conditioning downward from higher first draws gives
\[
  \E\bigl[Y(\mathbf{t})\bigr] \;=\; O\!\left(v \sum_{i=0}^f e^{-a_i/10^{12}}\right).
\]

\begin{lemma}[Uniform concentration over all walk-length choices]\label{lem:bip-concentrate}
For every fixing of the graphs, eligible list, top coarse data, and frozen preparation tapes, simultaneously for \emph{all} walk-time vectors $\mathbf{t}\in\prod_{i=0}^f \{0,\dots,T_i-1\}$ (coupled on the same site tapes):
\begin{enumerate}
  \item Reliably (except with probability $2^{-\Omega(L)}$), every $Y(\mathbf{t})$ satisfies $Y(\mathbf{t})\le \E[Y(\mathbf{t})] + V_{\mathrm{dev}}$, where $V_{\mathrm{dev}}=v^{2/3}$; in particular, for the actual cut-minimizing walk times, the total extra work (including all sign and label edits) is reliably $O(v r^{-10})$, the initial work is reliably $O(v r^{0.94})$, and the returned level-$0$ partition cuts reliably $O(v s_0/Z_0)$ edges of $H_0$.
  \item The probability that any final-level violation remains at a given site for any walk-time vector $\mathbf{t}$ is at most $N^{-50}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix $\mathbf{t}$. Every scale $a_i$ ($i\le f$) is bounded by a fixed power of $\log\log N$. Because every nonfinal schedule, catalogue search, and capped replay has deterministic dependency radius polynomial in $a_f$ (Lemma~\ref{lem:bip-replay}), every site charge at levels $0,\dots,f-1$ depends only on site tapes within radius $a_f^{O(1)}$.

At the final level $f$, each of the $q_*=\ceil{100\ceil{\log(4+N)}/a_f}$ synchronous local-minimum rounds selects winners using only incident tests and their directly conflicting neighbors, whose footprints have diameter at most $W_{\max}\eta a_f$. Propagating variable indices backward by one round (or one partial serial winner pass) expands the dependency radius by at most $10 W_{\max}\eta a_f$. Adding the $a_f^{O(1)}$ internal evaluation radius once at the end, every site's total charge is determined by site tapes within metric radius
\[
  10 W_{\max}\eta a_f (q_* + 1) + a_f^{O(1)} \;\le\; 0.001\ln N
\]
for sufficiently large $N$ (since $W_{\max}\eta = 10^{-94}$). Because balls of radius $z$ contain at most $e^z$ sites, each of the at most $2v$ site tapes influences charges at at most $N^{0.001}$ sites, and each site's total charge has deterministic magnitude at most $N^{o(1)}$ (at most $q_*$ final rounds, $\sum_{w=a_f}^{W_{\max}a_f} e^{\eta w}$ names per site, and work $\exp(a_f^{O(1)})$ per charge). By McDiarmid's bounded-differences inequality and $v\ge N^{1/4}$,
\[
  \Prb\bigl[Y(\mathbf{t}) > \E[Y(\mathbf{t})] + V_{\mathrm{dev}}\bigr] \;\le\; 2\exp\!\left(-\frac{v^{1/3}}{N^{0.004}}\right).
\]
There are $\prod_{i=0}^f T_i = N^{o(1)}$ walk-time vectors $\mathbf{t}$. Taking a union bound over all $\mathbf{t}$ preserves the reliable probability $2^{-\Omega(L)}$, and the same union bound over the $N^{-80}$ per-site final-violation bound from Section~\ref{sec:bip-schedules} gives at most $N^{-50}$ per site. Intersecting with Lemma~\ref{lem:bip-hier-init}(1) for the cut-minimizing vector $\mathbf{t}^*$ and using $\log r\le u_0^{10^{-6}}$ (so $e^{-a_0/10^{12}}\ll r^{-10}$ and $V_{\mathrm{dev}}\ll v r^{-10}$ for large $N$) yields all bounds of part (1), including $O(v s_0/Z_0)$ returned reserve crossings by charging all incident edges of edited labels.
\end{proof}

\subsection{Single pass with deferred exposure and proof of Theorem~\ref{thm:bipartite}}\label{sec:bip-pass}

We now process a single spanning $d$-regular factor ($D_{\mathrm{base}} < d \le U_0$, $m'=vd/2$ edges, binary tree of depth $k=\log(d/D_{\mathrm{base}})$) in one pass. Independently give each edge a uniform $k$-bit tentative route label and at most one stop depth, taking depth $b$ (nominal degree $r=d/2^b$) with probability $p_r = 2^{-\ceil{0.30\log r}}$ and no stop with the remaining probability $1-\sum_r p_r > 0$. Implement the stop draw by a single dyadic draw tested from the \emph{bottom} of the tree upward: since $\sum_r p_r\log r = O(1)$ and nonstops are rejected in one comparison, generating all labels and stops takes $O(m')$ time reliably.

Partition edges into \emph{groups} according to the threshold interval $(U_{j+1},U_j]$ containing their stop degree, plus one \emph{final group} of nonstopping edges. Process groups in order of decreasing stop interval, and top-down within each group. An edge released at a node becomes free from that node downward. At an interval's own nodes, arriving stops are released and trimmed to maximum degree $4p_r r$ to form the node's reserve $H_0$, which then remains fixed for all subsequent groups. At every visited node $w$ (in the group's own interval or any preceding interval):
\begin{enumerate}
  \item release continuing edges incident to vertices whose continuing degree in this group exceeds $2r$;
  \item release continuing edges separated by any preceding group's final partition at $w$;
  \item run an independent signing application (Sections~\ref{sec:bip-transport}--\ref{sec:bip-conc}) on the remaining eligible edges using the fixed reserve $H_0$, releasing edges separated by the returned partition and sending committed edges to their signed children.
\end{enumerate}
Because all intervals strictly below $r$ have distinct power-of-two upper endpoints in $[D_{\mathrm{base}},r)$, a node of degree $r$ is visited by at most $1+\log(r/D_{\mathrm{base}})+1 \le 1+\log r$ groups; its reserve therefore receives at most $1+\log r$ fractional flows, each of load $o(1/\log r)$, so total absolute loads sum to less than $1$.

\begin{lemma}[Single-pass deferred-exposure execution]\label{lem:bip-single-pass}
For a $d$-regular bipartite multigraph factor with $D_{\mathrm{base}}<d\le U_0$ and $m'=vd/2$ edges ($v\ge N^{1/4}$), the single-pass algorithm runs in deterministic time $O(m')$ (under a linear work cap) and outputs a proper $d$-edge coloring except with probability at most $N^{-30}$.
\end{lemma}
\begin{proof}
We analyze the uncapped execution first, then apply the cap and final coloring verification.

\paragraph{Counting releases and first separations.}
At depth $b$ (nominal degree $r=d/2^b$, $q_{\mathrm{nd}}=d/r$ nodes), call a quantity \emph{negligible} if it is reliably $O(q_{\mathrm{nd}} v r^{-8})$. By Lemma~\ref{lem:bip-concentrate}(1), the total sign and label edits at depth $b$ are negligible, and summing over larger dyadic degrees shows that the number of edges whose routes were edited above depth $b$ is also negligible.

For each node $w$, let $F_w$ be the edges with original prefix $w$ and $S_w\subseteq F_w$ those stopping at $w$. Because $v\ge N^{1/4}$, Chernoff bounds give $|F_w|=O(vr)$ and $|S_w|=O(vp_r r)$ reliably, and binomial tails together with bounded differences (changing one edge shifts thresholded sums by $O(1+r)$) show that total incidences at vertices exceeding degree $2r$ in $F_w$ or $4p_r r$ in $S_w$ are negligible, even after adding changed arrivals.

For each group $g$ visiting depth $b$, consider along each root-to-$w$ path the common refinement of all preceding groups' final partitions together with group $g$'s own final (or initial, for aggregation) partitions, and let $X_w\subseteq F_w$ be the edges first separated at $w$ on their original paths. Notice why Step~2 above releases edges separated by preceding groups' partitions: node $w$'s reserve $H_0(w)$ was built during $w$'s own group $g_w\le g$, and releasing edges separated above $w$ by all preceding groups ensures that every edge in $S_w\cap X_w$ was never separated above $w$ in any group $\le g_w$, and therefore actually reached $H_0(w)$ and was cut by the refinement at $w$ (unless affected by edits, overflow, or trimming, all of which are negligible). Conditional on original labels, $S_w$ samples $F_w$ independently at rate $p_r$, and first separation is the difference of two crossing indicators on path refinements; hence Lemma~\ref{lem:bip-sampling}(2) yields simultaneously over all data-dependent refinements
\[
  p_r|X_w| \;\le\; |S_w\cap X_w| + 2E_w, \qquad E_w = O\bigl(v\sqrt{p_r r}+v\bigr) \text{ reliably}.
\]
Charging reserve cuts to their individual partitions (each cutting reliably $O(v s_0/Z_0)$ edges by Lemma~\ref{lem:bip-concentrate}(1)) and summing over groups gives total first separations at depth $b$ at most
\[
  O\Bigl(m'(1+\log r)^2\bigl(1/Z_0 + 1/\sqrt{p_r r}\bigr)\Bigr)
\]
plus negligible terms. Because $Z_0\ge (\log r)^{5000}$ and $p_r r = \Omega(r^{0.7})$, charging $O(1+\log r)$ work to each stop, overflow, route edit, and first separation sums to $O(m')$ reliably over all depths $b$.

\paragraph{Deferred-exposure aggregation.}
In a group's own interval $(U_{j+1},U_j]$, every edge in the group stops there, so inspecting each edge at every visited depth in the interval costs $O(1+\log U_j)$ per stop; because $\log U_j\le r^{10^{-6}}$ for $r\in(U_{j+1},U_j]$, the total cost over all intervals is reliably $O(m')$.

For all preceding intervals of a group (above lower boundary degree $U_j$), the reserves at those nodes are already fixed, and the initial signing partitions depend only on those fixed reserves and fresh preparation coins (never on ordinary edges). We therefore prepare the group's initial signing partitions at those nodes in advance and build vertex identifiers for the common path refinements down to each node via successive counting sorts in $O(v)$ time per node. Each edge of the group tests in $O(1)$ time whether its endpoints share the same refinement identifier at the bottom boundary of the preceding intervals; only if they differ does it climb \emph{up} the path to locate its first separation. Because common path refinements are monotone along root-to-boundary paths, climbing from boundary degree $U_j$ up to a separation at degree $r\ge 2U_j$ takes at most $\log(r/U_j)\le\log r$ steps, bucketing the edge at its separation node or at the boundary. Summing bucket counts bottom-up gives the arriving degrees and initial child sign counts at every node without scanning edges per interval.

To support edits and overflow releases during top-down processing, store each vertex's incident edges in depth-first bucket order in a doubly linked list, together with per-subtree counts and first/last element pointers for every node in the active tree. On descending into a child, detach its contiguous sublist in $O(1)$ time; deleting an edge unlinks it and decrements counts up the remaining path to the current node, while inserting into a newly nonempty bucket climbs up to the nearest occupied sibling or ancestor to read the adjacent bucket's first/last pointer and splices in at $O(1+\log r)$ total cost. Notice that although descendant precomputed partitions were used to bucket edges, exposing route bits one depth at a time and signing tapes one node at a time proves exact \emph{deferred exposure}: descendant partitions can relocate an edge's bucket within a child subtree, but never alter the two child counts at the current node, its eligible list, or its initial signs. Thus Lemma~\ref{lem:bip-concentrate} applies conditionally at every node. Summing initial call, directory, and flow costs over all depths gives $O\bigl(\sum_r (d/r)v(1+\log r)r^{0.94}\bigr)=O(m')$.

\paragraph{Checking, rounding, and failure probability.}
After all groups complete, verify all coarse routing witnesses and all local tests; by Lemma~\ref{lem:bip-concentrate}(2), across the $O(N)$ calls in the factor, the probability that any final test fails is at most $N^{-40}$ (plus reliable exceptions). Round each node's accumulated reserve flow to $\{-1,0,+1\}$ in $O(\log R_0)$ Euler scans (Lemma~\ref{lem:dyadic-round}(1)), costing reliably $O(m')$ across all reserves, and complete the splits top-down with inherited free edges via Corollary~\ref{cor:zero-finish} ($O(\log r)$ visits per release, totaling $O(m')$). Color the resulting $D_{\mathrm{base}}$-regular leaf factors by Gabow's Euler halving (Lemma~\ref{lem:euler-basic}(2)) in $O(m'\log D_{\mathrm{base}})=O(m')$ time. Under a sufficiently large linear work cap $C_{\mathrm{cap}}m'$ (clipping flood limits like $P_{\mathrm{mis}}$ above the cap and checking the final coloring explicitly), the failure probability is at most $N^{-30}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bipartite}]
Apply Proposition~\ref{prop:bip-thin} in deterministic $O(n+m)$ time to reduce $G$ to $O(1+\sqrt{\log M})$ power-of-two regular queries of total size $O(m)$, each satisfying $v\ge N^{1/4}$. Solve every query with $N<\max\{M^{1/2}, N_0\}$ or degree $D\le D_{\mathrm{base}}$ directly by Lemma~\ref{lem:euler-basic}(2), costing $O(M)$ time in total.

For each remaining query ($N\ge\max\{M^{1/2}, N_0\}$, $D>D_{\mathrm{base}}$), one \emph{attempt} runs Lemma~\ref{lem:bip-init} (if $D>U_0$) to obtain $D/U_0$ spanning $U_0$-regular factors (each preserving $v\ge N^{1/4}$), runs Lemma~\ref{lem:bip-single-pass} on every factor with disjoint palettes, and checks the complete $D$-edge coloring directly, all under a deterministic linear timeout $O(N)$. By a union bound over Lemma~\ref{lem:bip-init} and at most $N$ factors in Lemma~\ref{lem:bip-single-pass}, each independent attempt succeeds except with probability at most $N^{-10}\le M^{-5}$.

Execute up to $\ceil{\log(2+D)}$ independent attempts on the query, stopping upon the first verified coloring, and falling back to Lemma~\ref{lem:euler-basic}(2) (costing $O(N\log(2+D))$) only if all attempts fail. This guarantees termination with a proper $D$-edge coloring on every run and worst-case time $O(N\log(2+D))$ per query, hence $O(1+n+m\log(2+\Delta))$ overall. For any fixed $c\ge 1$, set $k=\ceil{c}+2$. If $\ceil{\log(2+D)}\le k$, even the fallback fits in $O_c(N)$ time; otherwise, exceeding $k$ linear-time attempts requires $k$ independent failures, which occurs with probability at most $M^{-5k}$. Taking a union bound over the $O(1+\sqrt{\log M})$ queries gives total failure probability at most $(n+m)^{-c}$ for all sufficiently large $M$ (absorbing bounded $M$ into the constant $C_c$). The same uniform algorithm works for every $c\ge 1$, and combining the case $c=2$ with the worst-case $O(1+n+m\log(2+\Delta))$ bound yields expected running time $O(1+n+m)$.
\end{proof}

\section{Bounded-Degree Shannon Coloring and Sparse Splitting}\label{sec:shannon-base}

Sections~\ref{sec:shannon-base}--\ref{sec:shannon-density} prove Theorem~\ref{thm:shannon}. In this section we establish two deterministic building blocks: a linear-time reduction that yields a deterministic $O(1+n+m(1+\log(1+\Delta)))$-time $\floor{3\Delta/2}$-edge-coloring algorithm (which settles the bounded-degree base case $\Delta<\Delta_0(\eps)$ in linear time), and a single-pass deterministic splitting procedure that shrinks the degree bound of an $M$-edge bipartite multigraph from $d$ to $\polylog(d)$ in $O(M+d)$ time while controlling both vertex degrees and parallel multiplicities.

\subsection{Deterministic Shannon coloring for bounded degree}\label{sec:shannon-bounded}

For even $\Delta$, the classical Euler--K\H{o}nig reduction~\cite{KarloffS87} splits each vertex into out- and in-copies after a balanced orientation, $\Delta/2$-colors the resulting bipartite multigraph, and $3$-colors each resulting degree-$\le 2$ subgraph. For odd $\Delta=2k+1$, doing so directly uses $3(k+1)=\floor{3\Delta/2}+2$ colors. We shave the two extra colors by first removing a greedy maximal matching and handling the resulting degree-$3$ vertices via the following linear-time lemma.

\begin{lemma}[Thread lemma]\label{lem:shannon-thread}
Let $H=(V,E)$ be a loopless multigraph with $\Delta(H)\le 3$ in which no edge joins two vertices of degree $3$. Then a proper $3$-edge coloring of $H$ can be computed deterministically in $O(1+|V|+|E|)$ time.
\end{lemma}
\begin{proof}
Partition $V$ into $X=\{v\in V: d_H(v)=3\}$ and $Y=V\setminus X$ (so every $y\in Y$ has $d_H(y)\le 2$). Because $X$ is independent, $E$ partitions into the bipartite subgraph $D$ of edges between $X$ and $Y$ and the subgraph $F$ of edges with both endpoints in $Y$. Every $x\in X$ has $d_D(x)=3$, and every $y\in Y$ has $d_D(y)+d_F(y)\le 2$.

First compute a balanced orientation of $D$ in linear time (Lemma~\ref{lem:euler-basic}(1)). Every $x\in X$ has out-degree $d^+_D(x)\ge 1$, while every $y\in Y$ has in-degree $d^-_D(y)\le 1$. Choosing one outgoing arc $s_x$ for each $x\in X$ produces a matching $S=\{s_x:x\in X\}$ (distinct edges of $S$ have distinct tails in $X$, and no $y\in Y$ can be the head of two arcs). Assign color $3$ to $S$. In the bipartite multigraph $D-S$, every vertex has degree at most $2$, so its components are paths and even cycles, which we $2$-color with $\{1,2\}$ by alternating colors along each component.

Next color the components of $F$ (each a path or cycle, since $\Delta(F)\le 2$). Any cycle component $K$ of $F$ has $d_F(y)=2$ at every vertex $y\in K$, hence no incident edge in $D$, so $K$ is isolated in $H$ and can be $3$-colored directly (alternating colors $1,2$ and giving color $3$ to the last edge if $K$ is an odd cycle). Any path component $y_0 y_1 \cdots y_r$ of $F$ ($r\ge 1$) has $d_F(y_i)=2$ (hence $d_D(y_i)=0$) at every internal vertex $y_1,\dots,y_{r-1}$ and $d_F=1$ (hence $d_D\le 1$) at each endpoint $y_0,y_r$. Coloring its edges greedily from $y_0 y_1$ to $y_{r-1}y_r$ from $\{1,2,3\}$ forbids at most two colors at each edge (for $r=1$, at most one incident edge of $D$ at each endpoint $y_0,y_1$; for $r\ge 2$, the preceding path edge and at most one incident edge of $D$ at $y_0$ or $y_r$). Every step takes linear time.
\end{proof}

\begin{proposition}[Deterministic $O(n+m\log(2+\Delta))$ Shannon coloring]\label{prop:shannon-bounded}
There is a deterministic algorithm that properly $\floor{3\Delta/2}$-edge colors every loopless multigraph $G=(V,E)$ with $n$ vertices, $m$ edges, and maximum degree $\Delta$ in time $O(1+n+m(1+\log(1+\Delta)))$. In particular, for every fixed constant $\Delta_0$, graphs with $\Delta<\Delta_0$ are properly $\floor{3\Delta/2}$-edge colored in deterministic $O_{\Delta_0}(1+n+m)$ time.
\end{proposition}
\begin{proof}
If $m=0$ ($\Delta=0$), output the empty coloring in $O(1+n)$ time; if $\Delta=1$, color all edges with color $1$ in $O(1+n+m)$ time. Assume $\Delta\ge 2$ and put $k=\floor{\Delta/2}\ge 1$.

If $\Delta=2k$ is even, set $M=\emptyset$ and $U=\emptyset$. If $\Delta=2k+1$ is odd, greedily scan $E$ in $O(n+m)$ time to find a maximal matching $M$, assign color $3k+1$ to $M$, and let $U=\{u\in V: d_G(u)=\Delta\text{ and }u\notin V(M)\}$. By maximality of $M$, $U$ is an independent set in $G$. In $G'=G-M$, every $u\in U$ has degree $2k+1$ and every $v\notin U$ has degree at most $2k$.

Compute a balanced orientation of $G'$ (Lemma~\ref{lem:euler-basic}(1)). Every $v\notin U$ has $d^+(v),d^-(v)\le k$, while every $u\in U$ has $\{d^+(u),d^-(u)\}=\{k,k+1\}$; for each $u\in U$, pick one edge $e_u$ on its heavy side (outgoing if $d^+(u)=k+1$, incoming if $d^-(u)=k+1$). Since $U$ is independent, no edge is selected by both endpoints. Form a bipartite multigraph $B$ with bipartition $(\{v^+:v\in V\}\cup\{u^s:u\in U,\ d^+(u)=k+1\},\; \{v^-:v\in V\}\cup\{u^s:u\in U,\ d^-(u)=k+1\})$: for each oriented edge $e=a\to b$ of $G'$, create an edge $\beta(e)$ joining $a^s$ (if $a\in U$ and $e=e_a$) or $a^+$ (otherwise) to $b^s$ (if $b\in U$ and $e=e_b$) or $b^-$ (otherwise). Then $|V(B)|\le 3n$, $|E(B)|\le m$, and $\Delta(B)\le k$.

Compute a proper $k$-edge coloring $\psi$ of $B$ (after discarding isolates) using the deterministic algorithm of Cole, Ost, and Schirra~\cite{ColeOS01} in $O(n+m(1+\log k))$ time. Bucket the edges of $G'$ by color $j\in[k]$ into subgraphs $H_1,\dots,H_k$. Because $\psi$ is proper on $B$, each vertex $v\in V$ receives at most one edge of $H_j$ at each of its copies ($2$ copies if $v\notin U$, $3$ copies if $v\in U$). Thus every $H_j$ has $\Delta(H_j)\le 3$ and all degree-$3$ vertices of $H_j$ lie in the independent set $U$. Compactly relabeling each nonempty $H_j$ using a shared zeroed length-$n$ array (Section~\ref{sec:prelim}) and applying Lemma~\ref{lem:shannon-thread} yields a proper $3$-edge coloring of $H_j$ using colors $\{3j-2,3j-1,3j\}$ in $O(|E(H_j)|)$ time. Together with color $3k+1$ on $M$ when $\Delta$ is odd, this gives a proper $\floor{3\Delta/2}$-edge coloring of $G$ in $O(1+n+m(1+\log(1+\Delta)))$ time.
\end{proof}

\subsection{Single-pass sparse degree-reduction splitting}\label{sec:shannon-wave}

We now present the deterministic single-pass splitting procedure that partitions an $M$-edge bipartite multigraph of degree at most $d$ into $p$ parts of degree $\polylog(d)$ in $O(M+d)$ time. We first group edges using two incidence rank orders so that both the size of each star--group intersection and the total number of intersections are small.

\begin{lemma}[Two-order prefix grouping]\label{lem:shannon-group}
Let $G$ be a bipartite multigraph with $M$ edges, $V_0$ nonisolated vertices (with dense identifiers in $[V_L]$ on the left and $[V_R]$ on the right, $V_L+V_R=V_0$), and maximum degree at most $d$, where $d\ge 2$. Set $\ell=\ceil{\log d}$, and let $k\in[\ell^2, d]$ be an integer. In deterministic $O(M+d)$ time, one can partition $E(G)$ into groups such that every group meets every vertex star in at most $k$ edges, and the total number of nonempty star--group intersections (cells) is $O((V_0\ceil{d/k}+M/k)\ell)$.
\end{lemma}
\begin{proof}
Arbitrarily number the edges in each right star from $0$, and give each edge the coarse right rank $y=\floor{\text{right\_rank}/k}\in\{0,\dots,\ceil{d/k}-1\}$ (written as an $\ell$-bit integer with leading zeros). Using a single global radix sort on $(\text{left\_vertex}, y)$, sort all left stars by $y$, number each left star's edges from $0$ in that order, and assign coarse left rank $x=\floor{\text{left\_rank}/k}\in\{0,\dots,\ceil{d/k}-1\}$.

Using a single global radix sort on $(\text{right\_vertex}, x, y)$, group every right vertex's incident edges by $(x,y)$ in sorted order. Separately for each occurring value of $x$ at a right vertex, start with the interval of all incident edges sharing that $x$, and recursively split any interval of size greater than $k$ by the next bit of $y$ (from most to least significant), discarding empty children and stopping as soon as an interval has size at most $k$. Termination is guaranteed because at most $k$ edges at a right vertex share any single value of $y$. Assign every edge in a stopping interval the global group key
\[
  (x,\; \text{length of stopping prefix of }y,\; \text{value of stopping prefix of }y),
\]
omitting the right vertex. At any right vertex this key identifies a single terminal interval of size at most $k$; at any left vertex fixing $x$ already limits the count to at most $k$.

To count cells, each right vertex starts at most $\ceil{d/k}$ intervals, and across all right vertices at most $M/k$ intervals can be split at each of the $\ell$ bit depths, giving at most $V_0\ceil{d/k}+2\ell M/k$ right cells. Along any left star of degree $a$, both $x$ and $y$ are nondecreasing, so the number of distinct pairs $(x,y)$ occurring at that left vertex is at most $\ceil{a/k}+\ceil{d/k}$; each pair can belong to at most $\ell+1$ prefix lengths, giving at most $(\ell+1)(V_0\ceil{d/k}+M/k+V_0)$ left cells. Finding each split point in a sorted interval by binary search costs $O(\ell)$ time per split, totaling $O(M\ell^2/k)=O(M)$ since $k\ge\ell^2$. Three global counting sorts on the three fields (each of range $O(d)$) assign dense group identifiers in $O(M+d)$ time.
\end{proof}

Next, during binary halving of grouped edges, we need a sparse sign-repair routine whose running time depends only on the vertices whose imbalance exceeds a threshold $\tau_{\mathrm{rep}}$, rather than on the full graph size.

\begin{lemma}[Sparse star-only sign repair]\label{lem:shannon-repair}
Let $G$ be a bipartite multigraph of maximum degree at most $h$ with edge signs in $\{+1,-1\}$, and let $2\le \tau_{\mathrm{rep}}\le h$ be an integer. Call vertices of degree exceeding $\tau_{\mathrm{rep}}$ \emph{heavy}, let $H_{\mathrm{cnt}}$ be the number of heavy vertices, and let $A_{\mathrm{imb}}$ be the sum of absolute signed degrees over all heavy vertices. Given the list of heavy vertices and their signed degrees, together with constant-time access to endpoints, signs, and incidence lists (and reusable pre-allocated zeroed scratch arrays cleared on touched entries), one can flip a subset of edge signs so that every vertex has absolute signed degree at most $\tau_{\mathrm{rep}}+1$ in deterministic time
\[
  O\bigl(1 + H_{\mathrm{cnt}} + (h/\tau_{\mathrm{rep}})^2 A_{\mathrm{imb}}\bigr),
\]
reporting only the flipped edges.
\end{lemma}
\begin{proof}
Check the heavy vertices first and return immediately if all have absolute signed degree at most $\tau_{\mathrm{rep}}$; otherwise $A_{\mathrm{imb}}>\tau_{\mathrm{rep}}$. Orient $+1$ edges left-to-right and $-1$ edges right-to-left, giving every arc initial weight $1$ on the grid $R_{\mathrm{rep}}^{-1}\Z$, where $R_{\mathrm{rep}}$ is the smallest power of two at least $4h/\tau_{\mathrm{rep}}$. Maintain the divergence (outgoing minus incoming weight) only at heavy vertices, storing non-unit arc weights only for touched arcs.

In Phase~1, mark all heavy vertices in the scratch array for $O(1)$ lookup, and while some heavy vertex $v$ has $\divg(v)>\tau_{\mathrm{rep}}$, decrease the weight of every positive-weight outgoing arc at $v$ by $1/R_{\mathrm{rep}}$. This reduces $\divg(v)$ by at most $h/R_{\mathrm{rep}}\le \tau_{\mathrm{rep}}/4$, so $\divg(v)$ stays strictly above $3\tau_{\mathrm{rep}}/4 > 0$. For each decreased outgoing arc $v\to u$, $|\divg(v)|$ drops by $1/R_{\mathrm{rep}}$ while $|\divg(u)|$ increases by at most $1/R_{\mathrm{rep}}$ (and by $0$ if $u$ is light); hence $\sum_{u\text{ heavy}}|\divg(u)|$ never increases, and because divergences at other vertices only move upward during Phase~1, every vertex swept at least once still has $\divg(v)>3\tau_{\mathrm{rep}}/4$ at the end of Phase~1. Therefore at most $4A_{\mathrm{imb}}/(3\tau_{\mathrm{rep}})$ vertices are ever swept, each at most $R_{\mathrm{rep}}$ times (as its outgoing weights decrease monotonically). Phase~2 symmetrically reduces positive incoming weights at heavy vertices with $\divg(v)<-\tau_{\mathrm{rep}}$ while preserving the upper bound $\tau_{\mathrm{rep}}$. Light vertices automatically stay within $[-\tau_{\mathrm{rep}},\tau_{\mathrm{rep}}]$ by degree. Updating a linked list of violated heavy vertices costs $O(1 + H_{\mathrm{cnt}} + R_{\mathrm{rep}} h A_{\mathrm{imb}}/\tau_{\mathrm{rep}})$ time and touches $O(h A_{\mathrm{imb}}/\tau_{\mathrm{rep}})$ arcs.

Interpret $(1-w_e)/2\in[0,1]\cap(2R_{\mathrm{rep}})^{-1}\Z$ as the fractional reversal of each touched arc $e$. Applying Lemma~\ref{lem:dyadic-round}(1) to these reversal fractions on the touched arcs alone (noting that reversing an arc changes endpoint divergences by $\pm 2$, so each rounding pass at denominator $2^j$ changes any vertex divergence by at most $2\cdot 2^{-j}$) rounds all fractions to $\{0,1\}$ in $O((hA_{\mathrm{imb}}/\tau_{\mathrm{rep}})\log(2R_{\mathrm{rep}}))$ time while perturbing every vertex divergence by strictly less than $\sum_{j\ge 1} 2^{1-j} = 2$. Since final divergences are integers, every vertex finishes with $|\divg(v)|\le \tau_{\mathrm{rep}}+1$. Flipping the signs of arcs rounded to $1$ completes the repair within the stated time bound.
\end{proof}

Combining Lemmas~\ref{lem:shannon-group} and~\ref{lem:shannon-repair} on chunked stars yields our single-pass deterministic degree-reduction split.

\begin{lemma}[Single-pass sparse degree-reduction split]\label{lem:shannon-wave}
For sufficiently large $d$, set $\ell=\ceil{\log d}$, $k=\ell^{12}$, and let $p$ be the largest power of two not exceeding $d/k^4$. Given a bipartite multigraph with $M$ edges, maximum degree at most $d$, and densely numbered nonisolated vertices, one can deterministically partition its edges into $p$ parts in $O(M+d)$ time such that every vertex star and every parallel class of original size $w$ has at most
\[
  \frac{w}{p} + \frac{3d}{p\ell^2}
\]
edges in each part.
\end{lemma}
\begin{proof}
Sort each left star by right endpoint (via counting sort) and concatenate all left stars into one array; separately concatenate all right stars into a second array. To balance the $\ell^2$ chunking overhead against the $(h/\tau_{\mathrm{rep}})^2$ repair overhead across $\ell$ halving levels, we choose chunk size $s_{\mathrm{ch}}=\floor{d/\ell^2}$, repair threshold $\tau_{\mathrm{rep}}\approx b/\ell^6$, cell cap $k=\ell^{12}$, and minimum node degree $b\ge 2k^4$. Cut each array into contiguous \emph{chunks} of $s_{\mathrm{ch}}$ edges (with a possibly shorter final chunk), and form the chunk bipartite multigraph $G_{\mathrm{ch}}$ on $V_{\mathrm{ch}}=O(1+M\ell^2/d)$ vertices by joining each edge's two chunks. Applying Lemma~\ref{lem:shannon-group} to $G_{\mathrm{ch}}$ (whose maximum degree is at most $s_{\mathrm{ch}}\le d$) with $k=\ell^{12}$ partitions $E(G_{\mathrm{ch}})$ into groups with cell size at most $k$ and total initial cell count $O((V_{\mathrm{ch}}\ceil{d/k}+M/k)\ell)=O((M+d)\ell^3/k)$ in $O(M+d)$ time.

We perform $\log p$ levels of binary splits on $G_{\mathrm{ch}}$. At depth $j<\log p$, write $b=d/2^j\ge 2k^4$, and maintain inductively that every chunk in every depth-$j$ node has degree at most $2b$. Inside a depth-$j$ node with $M'$ edges, set $h=\ceil{2b}$ and $\tau_{\mathrm{rep}}=\ceil{b/\ell^6}$, and call chunks of degree exceeding $\tau_{\mathrm{rep}}$ heavy. Assign each current group a sign in $\{+1,-1\}$ greedily one by one so as to minimize the running sum of squared signed degrees on heavy chunks: if group $g$ has $w_{vg}\le k$ edges at heavy chunk $v$, choosing the sign that makes $\sum_{v\text{ heavy}} w_{vg} s_v\le 0$ increases $\sum_{v\text{ heavy}} s_v^2$ by at most $\sum_{v\text{ heavy}} w_{vg}^2 \le k\sum_v w_{vg}$. Summing over all groups yields $\sum_{v\text{ heavy}} s_v^2 \le 2M'k$. Because there are at most $H_{\mathrm{cnt}}\le 2M'/\tau_{\mathrm{rep}}$ heavy chunks, Cauchy--Schwarz gives
\[
  A_{\mathrm{imb}} \;=\; \sum_{v\text{ heavy}}|s_v| \;\le\; \sqrt{H_{\mathrm{cnt}}\cdot 2M'k} \;\le\; 2M'\sqrt{k/\tau_{\mathrm{rep}}} \;\le\; \frac{2M'\ell^3}{k^{3/2}},
\]
using $\tau_{\mathrm{rep}}\ge b/\ell^6\ge 2k^4/\ell^6$. Now invoke Lemma~\ref{lem:shannon-repair}: its running time and the number of flipped edges are both bounded by
\[
  O\bigl(1 + H_{\mathrm{cnt}} + (h/\tau_{\mathrm{rep}})^2 A_{\mathrm{imb}}\bigr) \;=\; O\!\left(1 + \frac{M'\ell^{15}}{k^{3/2}}\right).
\]
Split the node's edges according to the repaired signs, detaching each flipped edge into its own private singleton group (preserving cell size $\le k$ and sending every surviving group intact to one child).

Each child chunk receives at most half its parent's degree plus $(\tau_{\mathrm{rep}}+1)/2\le b/\ell^6$ (for large $d$). By induction on $j$, a chunk of initial size $a$ has size at most $a/2^j + 2j(d/2^j)/\ell^6$ at depth $j\le\ell$, confirming the degree invariant $2b$ and giving final size at most $a/p + 2d/(p\ell^5)$. Every original vertex star is a contiguous interval in one of the two arrays, and every parallel class is a contiguous interval in the left array; an interval of length $w\le d$ intersects at most $\ceil{w/s_{\mathrm{ch}}}+2 \le 2\ell^2$ chunks (for large $d$) of combined initial size at most $w+2s_{\mathrm{ch}}$. Summing the final chunk bounds yields at most $(w+2s_{\mathrm{ch}})/p + 4d/(p\ell^3) \le w/p + 3d/(p\ell^2)$ edges per part.

To implement the binary tree in $O(M+d)$ total time, store each nonempty cell with its count and a doubly linked incidence list linked into both its group (which holds the group's sign, giving $O(1)$ sign lookup per edge) and its chunk (so Lemma~\ref{lem:shannon-repair} traverses a heavy chunk's incidences through its nonempty cells without copying signs). Surviving cells move whole without scanning their contents, so all bookkeeping outside Lemma~\ref{lem:shannon-repair} costs $O(1)$ per node, cell, and flipped edge. Empty nodes flip zero edges; hence across all $O(p)$ internal nodes and $\log p\le \ell$ depths, total repair work is $O(p + M\ell^{16}/k^{3/2})$ and total flipped edges are $O(M\ell^{16}/k^{3/2})$, so the cell count at every level is $O((M+d)\ell^3/k + M\ell^{16}/k^{3/2})$. Scanning this across $\ell$ levels costs $O((M+d)\ell^4/k + M\ell^{17}/k^{3/2}) = O(M+d)$ because $k=\ell^{12}$ (hence $k^{3/2}=\ell^{18}$) and $p\ell\le d\ell/k^4\le d$.
\end{proof}

\section{Two-Star Tabulated Potential and Linear-Time Deterministic Binning}\label{sec:shannon-table}

Iterating Lemma~\ref{lem:shannon-wave} down to constant degree would take $\Theta(\log^*\Delta)$ linear passes. Instead, we stop after just \emph{two} applications of Lemma~\ref{lem:shannon-wave}, which already bring the piece degree down to $f = O((\log\log\Delta)^{48})$. At this doubly logarithmic scale, the complete load vectors of both endpoints of an edge fit into a single word-RAM table index, and a precomputed lookup table finishes the partition in deterministic linear time.

\subsection{A lookup table for two stars with distance-interpolated repair}\label{sec:shannon-tab}

\begin{lemma}[Two-star tabulated partitioning]\label{lem:shannon-tab}
Fix a rational $\xi\in(0,1/4)$. For every sufficiently large fixed integer $L_{\mathrm{tab}}$ and all sufficiently large integers $q$, set $h=q L_{\mathrm{tab}}$. Any bipartite multigraph $G$ with $M$ edges, densely numbered nonisolated vertices, and maximum degree at most $h$ can be partitioned deterministically into $q$ labels so that every vertex has at most $(1+\xi)L_{\mathrm{tab}}$ incident edges of each label. Assuming a pair of vertex count vectors fits in a single machine word (i.e., $2q\ceil{\log(c+1)}\le w$ for $c=\ceil{(1+\xi/4)L_{\mathrm{tab}}}$), the algorithm runs in $O_{\xi,L_{\mathrm{tab}}}(1+M)$ time plus $2^{O_{\xi,L_{\mathrm{tab}}}(h)} h^{O_{\xi,L_{\mathrm{tab}}}(1)}$ preprocessing time and space.
\end{lemma}
\begin{proof}
Fix a power of two $R\ge 4/\xi$, set $r=R+2$ (chosen so the $O(M/q^r)$ frozen-vertex bound dominates the $O(h^R)$ breadth-first neighborhood multiplied by $q$ labels in the repair step below), $\rho=\xi/20$, $c=\ceil{(1+\xi/4)L_{\mathrm{tab}}}$, and $p_{\mathrm{tab}}=1/((1-2\rho)q)$. Because $\xi<1/4$, we have $2\rho=\xi/10<1/40$ and hence $(1-2\rho)^{-1} < 1+\xi/8$.

\paragraph{Greedy pass with high-moment potential.}
At each vertex maintain the vector $x=(x_1,\dots,x_q)$ of current counts per label (initially zero), and write $t=\sum_{i=1}^q x_i$. Call a label $i$ \emph{full} at a vertex if $x_i=c$, and \emph{freeze} a vertex as soon as at least $\rho q$ of its labels are full. Scan the edges in input order: skip any edge incident to a frozen vertex, and for every other edge assign a label $i\in[q]$ that is below $c$ at both endpoints, incrementing $x_i$ at both endpoints. Since each active endpoint has fewer than $\rho q$ full labels, strictly more than $(1-2\rho)q = 1/p_{\mathrm{tab}}$ labels are simultaneously available.

To guide the greedy choice so that very few vertices freeze, define for integers $0\le t\le h$ and $x\ge 0$ the exact rational quantity (with $F(t,x)=1$ whenever $x\ge c$)
\[
  F(t,x) \;=\; \Prb\bigl[x + \operatorname{Bin}(h-t, p_{\mathrm{tab}}) \ge c\bigr],
  \qquad S(x_1,\dots,x_q) \;=\; \sum_{i=1}^q F(t,x_i),
  \qquad S_0 \;=\; q F(0,0).
\]
(Here the binomial distribution serves purely to define deterministic rational weights.) At $t=0$, the binomial mean is $h p_{\mathrm{tab}} = L_{\mathrm{tab}}/(1-2\rho) \le (1+\xi/8)L_{\mathrm{tab}}$, which lies below $c$ by at least $(\xi/8)L_{\mathrm{tab}}$, while its variance is at most $2L_{\mathrm{tab}}$. By Chebyshev's inequality, $F(0,0)\le 128/(\xi^2 L_{\mathrm{tab}})\le \rho/4$ for sufficiently large $L_{\mathrm{tab}}$, so $S_0\le \rho q/4$.

Set the linear time-allowance rate $a=\rho/(4L_{\mathrm{tab}})$ and define the vertex potential
\[
  Y \;=\; S - S_0 - a t, \qquad W \;=\; (\max\{Y,0\})^r.
\]
Consider processing an active edge, and analyze the expected change in $W$ at an endpoint if we selected an available label uniformly at random. Each label's count is incremented with probability at most $p_{\mathrm{tab}}$. Expanding one step of the binomial gives $F(t,x) = (1-p_{\mathrm{tab}})F(t+1,x) + p_{\mathrm{tab}}F(t+1,x+1)$, so by monotonicity of $F(t+1,\cdot)$, the expected change $\E[S'-S]$ is nonpositive. Moreover, advancing the horizon from $t$ to $t+1$ decreases each summand by at most $p_{\mathrm{tab}}$ (total decrease at most $q p_{\mathrm{tab}} = (1-2\rho)^{-1}<2$), while incrementing the chosen label increases its term by at most $1$; hence $-2\le S'-S\le 1$. Thus $Z=Y'-Y$ satisfies $|Z|\le 3$ and $\E[Z]\le -a$. We claim $\E[W'-W]\le C$ for a constant $C=C(\xi,L_{\mathrm{tab}},r)$: whenever $Y\ge 3$, expanding $(Y+Z)^r$ gives $\E[W'-W] \le -ra Y^{r-1} + O_r(Y^{r-2})$, which is bounded above for all $Y\ge 3$, and when $Y<3$ we have $W'\le 6^r$.

Our deterministic rule chooses the available label minimizing $W'(u)+W'(v)$ (breaking ties by smallest index). By averaging over available labels, each processed edge increases $\sum_{v} W(v)$ by at most $2C$, and skipped edges leave all potentials unchanged. Whenever a vertex freezes, at least $\rho q$ of its counts equal $c$ (so $S\ge \rho q$), while $S_0\le \rho q/4$ and $at\le a h = \rho q/4$, forcing $Y\ge \rho q/2$ and $W\ge (\rho q/2)^r$. Therefore the total number of frozen vertices is at most
\[
  \frac{2CM}{(\rho q/2)^r} \;=\; O_{\xi,L_{\mathrm{tab}},r}\!\left(\frac{M}{q^r}\right).
\]

\paragraph{Tabulating the rule.}
Encode a vertex's count vector $x\in\{0,\dots,c\}^q$ in $q\ceil{\log(c+1)} = O_{\xi,L_{\mathrm{tab}}}(h)$ bits (so a pair of count vectors fits in a single machine word). Enumerate all pairs of codes (skipping invalid or $t=h$ states and marking frozen states as skip). Writing $p_{\mathrm{tab}}=N_p/D_p$ in lowest terms, precompute the integer table $\widetilde{F}(t,x) = D_p^{h-t} F(t,x)$ via the recurrence $\widetilde{F}(t,x) = (D_p-N_p)\widetilde{F}(t+1,x) + N_p\widetilde{F}(t+1,x+1)$ (scaling by $D_p^t$ to obtain common denominator $D_p^h$), and compute $W$ and the minimizing label in exact rational arithmetic on integers of $O_{\xi,L_{\mathrm{tab}},r}(h\log(2+h))$ bits. Even with schoolbook arithmetic, constructing the table takes $2^{O_{\xi,L_{\mathrm{tab}}}(h)} h^{O_{\xi,L_{\mathrm{tab}}}(1)}$ time and space, after which each edge in the greedy pass takes $O(1)$ time.

\paragraph{Distance-interpolated boundary repair.}
We now re-assign edges near the frozen vertices so that every vertex meets every label at most $(1+\xi)L_{\mathrm{tab}}$ times, without exceeding the label capacities already fixed outside the repaired neighborhood. Run breadth-first search in $G$ from the set of frozen vertices, truncating distances at $R$ (assigning distance $R$ to unreachable vertices), and set $\alpha_v = \dist(v,\text{frozen})/R \in [0,1]$. Give every edge $e=uv$ fractional \emph{retention weight} $w_e = \min\{\alpha_u,\alpha_v\} \in R^{-1}\Z \cap [0,1]$ on its greedy label (skipped edges touch a frozen vertex, so they receive $w_e=0$). Observe that for every vertex $v$ and every incident edge $e=uv$---including skipped edges, since a skipped edge at $v$ implies either $\alpha_v=0$ or $\alpha_v=1/R$---we have $w_e \in [\alpha_v - 1/R,\, \alpha_v]$. Leave all edges with $w_e=1$ permanently assigned to their greedy labels.

Separately for each old label $i\in[q]$, apply bipartite dyadic Euler rounding (Lemma~\ref{lem:dyadic-round}(2)) to the subgraph of edges of label $i$ with fractional retention weights $w_e\in(0,1)$, rounding each $w_e$ to $\{0,1\}$ while changing the retained count at every vertex by strictly less than $1$. Because each vertex originally had at most $c$ edges of label $i$ (and none if $\alpha_v=0$), the number of retained edges of label $i$ at $v$ is at most $\alpha_v c + 1$. Moreover, summing the lower bound $w_e\ge \alpha_v-1/R$ over all $d_G(v)$ edges at $v$ and subtracting the rounding loss $<1$ per label shows that the degree $u_v$ of $v$ in the subgraph $U$ of \emph{unretained} (including skipped) edges satisfies
\[
  u_v \;\le\; \min\Bigl\{h,\; \bigl(1-\alpha_v + 1/R\bigr)h + q\Bigr\}.
\]

Redistribute the unretained subgraph $U$ freshly across $[q]$ as follows. Let $s$ be the least power of two at least $q\sqrt{L_{\mathrm{tab}}}$. Apply Lemma~\ref{lem:euler-basic}(2) iteratively $\log s$ times to split $U$ into $s$ fine parts, each of degree at most $u_v/s + 1$ at vertex $v$. Bundle the $s$ fine parts as evenly as possible into the $q$ labels (at most $s/q+1$ parts per label). Using $u_v/s \le h/(q\sqrt{L_{\mathrm{tab}}}) = \sqrt{L_{\mathrm{tab}}}$ and $s/q \le 2\sqrt{L_{\mathrm{tab}}}$, each label receives at most
\[
  \left(\frac{s}{q}+1\right)\left(\frac{u_v}{s}+1\right) \;\le\; \frac{u_v}{q} + 3\sqrt{L_{\mathrm{tab}}} + 1
\]
unretained edges at $v$. Adding the retained count at $v$ gives a final count per label at most
\[
  (\alpha_v c + 1) + \bigl(1-\alpha_v + 1/R\bigr)L_{\mathrm{tab}} + 1 + 3\sqrt{L_{\mathrm{tab}}} + 1
  \;\le\; L_{\mathrm{tab}} + \frac{\xi}{4}L_{\mathrm{tab}} + \frac{\xi}{4}L_{\mathrm{tab}} + 3\sqrt{L_{\mathrm{tab}}} + 4
  \;\le\; (1+\xi)L_{\mathrm{tab}}
\]
for sufficiently large $L_{\mathrm{tab}}$, since $c\le (1+\xi/4)L_{\mathrm{tab}}+1$ and $1/R\le \xi/4$.

Finally, check the repair time. The BFS uses $O(1+M)$ time on $G$. Every edge with $w_e<1$ has an endpoint at distance below $R$ from a frozen vertex; the number of such edges is at most $O_{\xi,L_{\mathrm{tab}}}(M/q^r)\cdot\sum_{j=1}^R h^j = O_{\xi,L_{\mathrm{tab}}}(M q^{R-r})$. Restricting to this subgraph via compact relabeling, scanning it once per old label ($q$ times) and once per fine part ($s=O_{L_{\mathrm{tab}}}(q)$ times) costs $O_{\xi,L_{\mathrm{tab}}}(M q^{R+1-r}) = O_{\xi,L_{\mathrm{tab}}}(M)$ time because $r=R+2$ (with $O(q+s)=O_{\xi,L_{\mathrm{tab}}}(h)\le 2^{O_{\xi,L_{\mathrm{tab}}}(h)}$ absorbed into table preprocessing).
\end{proof}

\subsection{Two-pass linear-time deterministic binning}\label{sec:shannon-bins}

Applying Lemma~\ref{lem:shannon-wave} twice followed by one invocation of Lemma~\ref{lem:shannon-tab} gives our deterministic linear-time binning procedure.

\begin{lemma}[Deterministic linear-time binning]\label{lem:shannon-bins}
Fix rationals $\sigma,\tau,\eta\in(0,1)$, and let $K$ be a sufficiently large fixed power of two. Let $H$ be a loopless multigraph of size at most $N$ (vertices plus edges) and maximum degree at most $P$, where $\sigma\Delta\le P\le \Delta\le N$ ($P$ given as a rational fitting in $O(1)$ words). For sufficiently large $\Delta$ (depending on $\sigma,\tau,\eta,K$), one can deterministically partition $E(H)$ into $b$ edge-disjoint bins $J_1,\dots,J_b$ in $O_{\tau,\eta}(N)$ time (listing only nonisolated vertices in each bin) such that
\[
  P \;\le\; K b \;\le\; (1+2\tau)P, \qquad \Delta(J_j) \;\le\; K, \qquad w_{J_j}(u,v) \;\le\; \frac{w_H(u,v)}{b} + \eta K
\]
for every bin $J_j$ and every unordered pair $\{u,v\}$ of multiplicity $w_H(u,v)$ in $H$. (If $E(H)=\emptyset$, the same bin count $b$ is computed with empty bins.)
\end{lemma}
\begin{proof}
Set $\xi = \min\{\tau,\eta\}/10$, fix $L_{\mathrm{tab}}$ sufficiently large for Lemma~\ref{lem:shannon-tab}, and choose $K$ large enough that $4(1+\xi)L_{\mathrm{tab}} \le \xi K$. Give $H$ a balanced orientation (Lemma~\ref{lem:euler-basic}(1)) and split every vertex $v$ into outgoing and incoming copies $v^+,v^-$ to form a bipartite multigraph of maximum degree at most $d_0=\ceil{P/2}$ (retaining edge identifiers and omitting isolates via compact relabeling).

Apply Lemma~\ref{lem:shannon-wave} \emph{twice} in succession, each time to the disjoint union of the current pieces, replacing each piece by $p_t$ subpieces ($t=0,1$) and updating the degree bound via $d_{t+1} = \ceil{(1+3/\ell_t^2)d_t/p_t}$, where $\ell_t=\ceil{\log d_t}$ and $p_t$ is the largest power of two at most $d_t/\ell_t^{48}$. For sufficiently large $\Delta$, we have $\ell_t^{48}\le d_{t+1}\le 3\ell_t^{48}$ and $1\le p_t d_{t+1}/d_t \le 1+4/\ell_t^2$. After both applications, setting $r_{\mathrm{pc}} = p_0 p_1$ and $f = d_2$, we obtain
\[
  d_0 \;\le\; r_{\mathrm{pc}} f \;\le\; (1+\xi)d_0, \qquad f \;=\; O\bigl((\log\log\Delta)^{48}\bigr), \qquad f\to\infty \text{ as }\Delta\to\infty.
\]
Moreover, because the additive term $3d_t/(p_t\ell_t^2)$ in Lemma~\ref{lem:shannon-wave} is at most $d_{t+1}-d_t/p_t$, induction shows that every original star or directed parallel class of size $a$ has size at most $a/r_{\mathrm{pc}} + f - d_0/r_{\mathrm{pc}} \le a/r_{\mathrm{pc}} + \xi f$ in every final piece. Forming nonempty vertex copies by counting sorts on (old vertex, piece) costs $O(N)$ time (with $r_{\mathrm{pc}}=O(\Delta)$ piece arrays).

Now set $q = \ceil{(1+\tau/2)\cdot 2f/K}$, $h = q L_{\mathrm{tab}}$, and $b = r_{\mathrm{pc}} q$. Concatenate the left stars of all $r_{\mathrm{pc}}$ pieces (each sorted by opposite vertex copy) into one array and all right stars into a second array, cut each array into chunks of $h$ consecutive edges, and run Lemma~\ref{lem:shannon-tab} once on the resulting chunk bipartite multigraph. Because $h = O((\log\log\Delta)^{48}) = o(\log\Delta)$, every pair of count vectors fits in a single machine word of length $w=\Omega(\log(2+\Delta))$ for large $\Delta$, and the preprocessing cost $2^{O_{\xi,L_{\mathrm{tab}}}(h)}h^{O_{\xi,L_{\mathrm{tab}}}(1)} = \Delta^{o(1)}$ fits within $O(N)$.

Assign each edge to bin $(\text{piece}, \text{label})\in [r_{\mathrm{pc}}]\times[q]$. Within any single piece, every star or directed parallel class of size $z$ forms a contiguous interval in at least one array, meeting at most $z/h + 2$ chunks and hence contributing at most $(1+\xi)(z/q + 2L_{\mathrm{tab}})$ edges to any label. Combining the two vertex copies $v^+,v^-$ (each of size at most $f$ in a piece) bounds every vertex degree in a bin by
\[
  2(1+\xi)\!\left(\frac{f}{q} + 2L_{\mathrm{tab}}\right) \;\le\; \frac{1+\xi}{1+\tau/2}\,K + \xi K \;\le\; K,
\]
using $4(1+\xi)L_{\mathrm{tab}}\le \xi K$ and $\xi\le \tau/10$. For any unordered pair $\{u,v\}$ of original multiplicity $w=w_H(u,v)$ split into directed counts $w_1+w_2=w$, combining both directions using the piece bound $w_s/r_{\mathrm{pc}}+\xi f$ gives bin multiplicity at most
\[
  (1+\xi)\!\left(\frac{w}{b} + \frac{2\xi f}{q} + 4L_{\mathrm{tab}}\right)
  \;\le\; \frac{w}{b} + \xi\frac{w}{b} + (1+\xi)\xi K + \xi K \;\le\; \frac{w}{b} + \eta K,
\]
since $w/b\le P/b\le K$, $2f/q\le K$, and $\xi\le\eta/10$. Finally, for large $\Delta$ we have $K/(2f)\le\xi$, giving $P\le 2r_{\mathrm{pc}} f \le Kb \le (1+\tau/2+\xi)(1+\xi)(P+2)\le (1+2\tau)P$. Listing only nonisolated vertices per bin by counting sort completes the algorithm in $O(N)$ deterministic time.
\end{proof}

\section{Odd-Set Contraction, Hard-Core Matchings, and Proof of Theorem~\ref{thm:shannon}}\label{sec:shannon-density}

In this section we combine the deterministic binning procedure of Lemma~\ref{lem:shannon-bins} with three deterministic tools---linear-time odd-set contraction and expansion (Section~\ref{sec:shannon-contract}), a bounded-dependence hard-core matching rule on constant-degree bins (Section~\ref{sec:shannon-hardcore}), and constant-list derandomization via signed Euler-tour halving (Section~\ref{sec:shannon-choose})---and prove Theorem~\ref{thm:shannon} via a constant-phase reduction (Section~\ref{sec:shannon-proof}).

Throughout this section, we use the Goldberg--Seymour theorem of Chen, Jing, and Zang~\cite[Theorem~1.1]{ChenJZ25} \emph{existentially}: every finite loopless multigraph $J$ admits a proper edge coloring with
\begin{equation}\label{eq:gs}
  \max\bigl\{\Delta(J)+1,\; \ceil{\Gamma(J)}\bigr\}
\end{equation}
colors.

\subsection{Linear-time odd-set contraction and expansion}\label{sec:shannon-contract}

\begin{lemma}[Reducing odd-set density in linear time]\label{lem:shannon-density}
Fix rationals $\kappa,\sigma\in(0,1)$ and let $\sigma\Delta\le P\le\Delta\le N$ have fixed bounded denominator (so comparisons against $(1+\kappa)P$ and $\gamma_{\mathrm{hvy}} P$ take $O(1)$ time). For sufficiently large $\Delta$, given a loopless multigraph $U$ of size at most $N$ and $\Delta(U)\le P$, one can deterministically construct in $O_{\kappa,\sigma}(N)$ time a loopless multigraph $H$ of size at most $N$ with $\Delta(H)\le P$ and $\Gamma(H)\le (1+\kappa)P$, together with contraction records such that any proper $q$-edge coloring of $H$ with $q=O(\Delta)$ expands deterministically in $O_{\kappa,\sigma}(N)$ time to a proper coloring of $U$ with at most $\max\{q,\ceil{\Gamma(U)}\}$ colors.
\end{lemma}
\begin{proof}
Starting from $U$, while the current maximum odd-set density $\theta$ exceeds $(1+\kappa)P$, select a maximizing odd set $S$ of size $2r+1$ and contract $S$ to a single vertex $x$, deleting the $k=r\theta$ internal edges and preserving the identifiers of all boundary edges. Since $d(x)\le (2r+1)P - 2r\theta < P$, maximum degree stays at most $P$. Nor can the maximum odd-set density increase: any odd set of size $2s+1$ containing $x$ lifts to an odd set of size $2(s+r)+1$ before contraction with exactly $r\theta$ additional internal edges, so its post-contraction density is at most $\theta$. Moreover, $(1+\kappa)P < \theta \le \frac{|S|}{|S|-1}P$ forces $|S|\le A := \ceil{1+1/\kappa}$. Each contraction drops more than $P$ edges, so there are at most $N/P = O_\sigma(N/\Delta)$ contractions.

\paragraph{Locating maximizers via the heavy-pair graph.}
Maintain the simple graph $L_{\mathrm{hvy}}$ of unordered pairs whose current multiplicity is at least $\gamma_{\mathrm{hvy}} P$, where $\gamma_{\mathrm{hvy}} = \kappa/(4A)$. Clearly $\Delta(L_{\mathrm{hvy}})\le 1/\gamma_{\mathrm{hvy}}$. We claim every maximizing odd set $S$ with density $\theta>(1+\kappa)P$ induces a connected subgraph of $L_{\mathrm{hvy}}$. Otherwise, $L_{\mathrm{hvy}}[S]$ has some component $X$ of odd size; setting $Y=S\setminus X$ (nonempty and of even size), maximality on $X$, the degree bound on $Y$, and the absence of heavy pairs between $X$ and $Y$ give
\[
  e(S) \;\le\; \frac{|X|-1}{2}\,\theta + \frac{|Y|}{2}\,P + |Y|A\gamma_{\mathrm{hvy}} P \;<\; \frac{|S|-1}{2}\,\theta,
\]
contradicting maximality of $S$.

At each nonisolated vertex (\emph{anchor}) of $L_{\mathrm{hvy}}$, maintain records of all connected odd sets in $L_{\mathrm{hvy}}$ containing that anchor of sizes $3$ through $A$ and density above $(1+\kappa)P$. There are $O_\kappa(1)$ such sets inside the radius-$A$ ball of each anchor, and their densities are computed in $O_\kappa(\Delta)$ time per anchor by scanning incidence lists. Initialize $L_{\mathrm{hvy}}$ by counting sorts on endpoints (at most $2N/(\gamma_{\mathrm{hvy}} P)$ anchors) and bucket all records in doubly linked lists indexed by the exact integer key $\theta\cdot A! = O_\kappa(\Delta)$. Because the true maximum density never increases, a single downward bucket scan locates each maximizer in $O_\kappa(\Delta)$ total scan time. After contracting $S$ to $x$ (reusing one vertex identifier from $S$ and maintaining doubly linked incidence lists with opposite pointers), scan the at most $A\Delta$ boundary edges of $S$ using a scratch array cleared on touched entries to count the new multiplicity of every outside neighbor $u$ to $x$ and detect any newly heavy pairs $\{u,x\}$. Unlink all old bucket records owned by anchors within distance $A$ of $S$ in the old $L_{\mathrm{hvy}}$ (including deleted vertices of $S$) or within distance $A$ of $x$ in the new $L_{\mathrm{hvy}}$, update $L_{\mathrm{hvy}}$, and recompute records for those surviving anchors. There are $O_\kappa(1)$ such anchors, so each contraction costs $O_\kappa(\Delta)$ time, totaling $O_{\kappa,\sigma}(N)$.

\paragraph{Coloring the contraction graph and expanding.}
For each contracted set $S$ (just before contraction), let $W$ be the loopless multigraph on $S\cup\{z\}$ (at most $A+1$ vertices) retaining all edges internal to $S$ and reattaching every boundary edge of $S$ to $z$. Then $\Delta(W)\le P$, odd sets inside $S$ have density at most $\theta$, and for any even $X\subset S$ of size $2s\ge 2$ with $Y=S\setminus X$ we have $e(Y)\le (r-s)\theta$ and hence
\[
  e(X) + e(X,z) \;\le\; 2sP - e(X) - e(X,Y) \;=\; 2sP - k + e(Y) \;\le\; 2sP - s\theta \;\le\; s\theta.
\]
Thus $\Gamma(W)=\theta$ and $\ceil{\theta}\ge \Delta(W)+1$, so~\eqref{eq:gs} guarantees that $W$ admits a proper $\ceil{\theta}$-edge coloring.

To construct such a coloring in $O_\kappa(\Delta)$ time despite $W$ having $O(\Delta)$ edges, form the linear system $M_W u = b_W$ with one column per matching of the complete simple graph on $S\cup\{z\}$ (including the empty matching), whose rows are the $0/1$ indicators on unordered pairs followed by a final all-ones row, and with right-hand side $b_W$ listing the pair multiplicities of $W$ followed by $\ceil{\theta}$. Nonnegative integer solutions $u$ correspond exactly to proper $\ceil{\theta}$-edge colorings of $W$. Because $M_W$ comes from a finite family depending only on $\kappa$, there is a constant integer $B_0=B_0(\kappa)\ge 1$ such that every linearly dependent subset of columns of $M_W$ admits a nonzero integer linear dependence $h$ with $\|h\|_\infty\le B_0$. Consider a nonnegative integer solution $u$ minimizing $|\{i: u_i\ge B_0\}|$. Its large-entry columns $\{i: u_i\ge B_0\}$ must be linearly independent: otherwise, a dependence $h$ supported on them satisfies $\sum_i h_i=0$ (by the last row), so some $h_i>0$, and replacing $u$ by $u - \min_{h_i>0}\floor{u_i/h_i}\cdot h$ preserves nonnegativity while lowering at least one entry below $B_0$, a contradiction. Enumerating all independent column subsets and all integer assignments in $\{0,\dots,B_0-1\}$ off the subset, then solving the unique fixed-dimensional rational linear system on the subset (requiring $O_\kappa(1)$ words since entries of $b_W$ are $O(\Delta)$), finds an exact nonnegative integer solution in $O_\kappa(1)$ arithmetic operations, and assigning copies to matchings takes $O_\kappa(\Delta)$ time.

To expand a proper $q$-coloring of $H$, work on a common palette of size $\max\{q,\max\ceil{\theta}\}\le \max\{q,\ceil{\Gamma(U)}\}$ and undo contractions in reverse order. When expanding $x$ back to $S$, the boundary edges carry distinct colors at $x$ in the current coloring and distinct colors at $z$ in the stored coloring of $W$; extending this partial bijection to a full permutation of the palette and applying it to $W$ aligns all boundary colors and inserts the internal edges without conflict in $O_\kappa(\Delta)$ time per contraction.
\end{proof}

\subsection{A bounded-dependence hard-core matching rule}\label{sec:shannon-hardcore}

On each constant-degree bin $J$ with $\Delta(J)\le K$ and $\Gamma(J)\le (1+\delta)K$, we adapt Kahn's hard-core matching method~\cite{Kahn96,KahnK97,AminiEH13,IliopoulosS20} to prepare, in deterministic linear time, a local matching rule whose edge-inclusion marginals exceed $(1-4\delta)/K$.

\begin{lemma}[Bounded-dependence matching rule]\label{lem:shannon-sample}
Fix an integer $K\ge 2$ and a rational $\delta\in(0,1/20)$. Let $J=(V_J,E_J)$ be a loopless multigraph with $\Delta(J)\le K$ and $\Gamma(J)\le (1+\delta)K$. In deterministic $O_{K,\delta}(|V_J|+|E_J|)$ time, one can construct a local matching rule that takes one independent uniform bit-string of constant length $B_{\mathrm{bits}}(K,\delta)$ per edge of $J$, always outputs a valid matching $M\subseteq E_J$ on every assignment of the strings, and satisfies:
\begin{enumerate}
  \item $\Prb[e\in M] \ge (1-4\delta)/K$ for every $e\in E_J$;
  \item each edge's membership indicator depends on an explicit list of at most $O_{K,\delta}(1)$ edge strings and is evaluable in $O_{K,\delta}(1)$ time; and
  \item each edge string appears on at most $O_{K,\delta}(1)$ lists.
\end{enumerate}
\end{lemma}
\begin{proof}
For positive edge activities $\lambda=(\lambda_e)_{e\in E_J}$, the \emph{hard-core distribution} on the set $\mathcal{M}(J)$ of matchings of $J$ assigns each $M\in\mathcal{M}(J)$ probability $\prod_{e\in M}\lambda_e / Z(J)$, where $Z(J)=\sum_{M\in\mathcal{M}(J)}\prod_{e\in M}\lambda_e$. Write $y_e = \Prb[e\in M]$ for the edge marginals, $p_v$ for the probability that vertex $v$ is unmatched, and $p_{uv}$ for the probability that both $u$ and $v$ are unmatched. Notice that $y_e = \lambda_e p_{uv}$ for every edge $e=uv$.

\paragraph{Step 1: Self-contained bounded-degree activity bound.}
Suppose $y$ lies in $(1-\delta)$ times the matching polytope $\mathcal{P}_{\mathrm{match}}(J)$ (the convex hull of indicator vectors of matchings). Then $p_v\ge\delta$ for every $v$. Following Kahn and Kayll~\cite{KahnK97} (cf.~\cite[Lemma~6.3]{AminiEH13}), we first establish the vacancy inequality $p_{uw}p_v \le p_{uv} + p_{vw}$ for any three distinct vertices $u,v,w$: draw independent hard-core matchings $M_1,M_2$ and swap their edges on the connected component of $v$ in $M_1\triangle M_2$. This is a measure-preserving involution; if $M_1$ leaves $u,w$ free and $M_2$ leaves $v$ free, the component of $v$ is an isolated vertex or an alternating path ending at $v$, and neither $u$ nor $w$ can be an internal vertex of this path (since both are free in $M_1$), so the path contains at most one of $u,w$, and after swapping $M_1$ leaves $v$ and at least one of $u,w$ free.

Put $R_{\mathrm{hc}}=\ceil{2/\delta}$ and $T_{\mathrm{hc}}=\ceil{8(2/\delta)^{R_{\mathrm{hc}}}/\delta^2}$. In the subgraph $J_{>T_{\mathrm{hc}}}=\{e\in E_J:\lambda_e>T_{\mathrm{hc}}\}$, every edge $uv$ has $p_{uv}\le 1/T_{\mathrm{hc}}$. Inducting along a simple path of length $j$ in $J_{>T_{\mathrm{hc}}}$ via $p_{uw}\le (p_{uv}+p_{vw})/\delta$ gives $p_{xy}\le (2/\delta)^{j-1}/T_{\mathrm{hc}}$. If any connected component of $J_{>T_{\mathrm{hc}}}$ contained $R_{\mathrm{hc}}$ vertices, then every pair inside a connected $R_{\mathrm{hc}}$-subset would satisfy $p_{xy}\le \delta^2/8$, and inclusion--exclusion would force the probability of some vertex being free to exceed $R_{\mathrm{hc}}\delta - \binom{R_{\mathrm{hc}}}{2}\delta^2/8 > 1$ (since $2\le R_{\mathrm{hc}}\delta < 3$), a contradiction. Thus every component $C$ of $J_{>T_{\mathrm{hc}}}$ has fewer than $R_{\mathrm{hc}}$ vertices and at most $KR_{\mathrm{hc}}$ incident edges $E_{\mathrm{inc}}(C)$ in $J$. Let $A_C$ be the maximum weight of a matching inside $C\cap J_{>T_{\mathrm{hc}}}$ under weights $\ln\lambda_e$. Conditioning on the matching outside $E_{\mathrm{inc}}(C)$ leaves every vertex of $C$ free (so every matching inside $C$ remains valid), hence the conditional log-partition function is at least $A_C$, yet equals the expected conditional log-weight plus conditional entropy (at most $KR_{\mathrm{hc}}\ln 2$). By maximality of the component $C$, every edge in $E_{\mathrm{inc}}(C)\setminus(C\cap J_{>T_{\mathrm{hc}}})$ has $\lambda_e\le T_{\mathrm{hc}}$. Averaging over the conditioning gives
\[
  A_C \;\le\; KR_{\mathrm{hc}}\ln(2T_{\mathrm{hc}}) + \sum_{e\in C\cap J_{>T_{\mathrm{hc}}}} y_e\ln\lambda_e
      \;\le\; KR_{\mathrm{hc}}\ln(2T_{\mathrm{hc}}) + (1-\delta)A_C,
\]
where the last inequality uses $y\in(1-\delta)\mathcal{P}_{\mathrm{match}}(J)$. Since each single edge in $C\cap J_{>T_{\mathrm{hc}}}$ is a valid matching, every edge of $J$ satisfies
\begin{equation}\label{eq:hc-activity}
  \lambda_e \;\le\; \Lambda \;:=\; (2T_{\mathrm{hc}})^{\ceil{KR_{\mathrm{hc}}/\delta}}.
\end{equation}
Furthermore, any vector $y$ with $0\le y_e\le (1-2\delta)/K$ lies in $(1-\delta)\mathcal{P}_{\mathrm{match}}(J)$: replacing each edge of $J$ by $r$ parallel copies scales both $\Delta$ and $\Gamma$ by $r$, so~\eqref{eq:gs} yields an $(r(1+\delta)K+1)$-edge coloring; choosing a uniform color class and thinning independently gives marginal $(1-2\delta)/(K(1-\delta))$ per edge for large $r$.

\paragraph{Step 2: Local estimates and linear-time activity calibration.}
Set $t := (1-3\delta)/K$ and $\zeta := \delta/(16K)$, and fix integer exponents $k_- < 0 < k_+$ so that the rational grid endpoints $\lambda_- := (1+\zeta)^{k_-} < t$ and $\lambda_+ := (1+\zeta)^{k_+} > \Lambda$ are themselves grid points (with $1 = (1+\zeta)^0$ on the grid). For any subgraph $W\subseteq J$ with activities in $[\lambda_-,\lambda_+]$, write $F_W(v)=Z(W-v)/Z(W)$ for the vacancy probability at $v$. Separating possible partners of $v$ yields the tree recursion (for each edge $e=uv\in E(W)$)
\begin{equation}\label{eq:hc-tree}
  F_W(v) \;=\; \frac{1}{1+\sum_{e'=vw\in E(W)} \lambda_{e'} F_{W-v}(w)}, \qquad y_e(W) \;=\; \lambda_e F_W(u) F_{W-u}(v).
\end{equation}
Clearly $F_W(v)\in[c_*,1]$ where $c_*=(1+K\lambda_+)^{-1}$. In logarithmic coordinates, the map $(x_e)\mapsto -\ln(1+\sum_e \lambda_e e^{x_e})$ has sum of absolute partial derivatives at most $1-c_*$, so truncating~\eqref{eq:hc-tree} at fixed depth $\ell_{\mathrm{rec}}(K,\delta)$ with leaf values $1$ computes exact rational estimates $\widehat y_e$ within any prescribed absolute error in $O_{K,\delta}(1)$ time.

On the grid $\{(1+\zeta)^k : k_-\le k\le k_+\}$, initialize all $\lambda_e=1$. Maintaining estimates $\widehat y_e$ within error $\zeta$, whenever some edge has $\widehat y_e > t+2\zeta$ (and $\lambda_e>\lambda_-$) move $\lambda_e$ down one grid step, and whenever $\widehat y_e < t-2\zeta$ (and $\lambda_e<\lambda_+$) move $\lambda_e$ up one grid step. Each move changes the potential $\Phi(\lambda)=\ln Z(J)-t\sum_e\ln\lambda_e$ (whose first and second partial derivatives in $\ln\lambda_e$ are $y_e-t$ and $y_e(1-y_e)\le 1$) by at most $-\frac{1}{2}\zeta\ln(1+\zeta)$. Because $\Phi(\lambda)$ has range $O_{K,\delta}(|E_J|)$, the algorithm terminates in $O_{K,\delta}(|E_J|)$ steps (updating only estimates within radius $\ell_{\mathrm{rec}}$ of each moved edge). At termination, no downward move is eligible, so $y_e\le t+3\zeta < (1-2\delta)/K$ for every edge (as $y_e\le\lambda_-<t$ at the lower grid endpoint $\lambda_-$). By Step~1, this forces $\lambda_e\le\Lambda<\lambda_+$ everywhere, so no edge is stuck at the upper endpoint $\lambda_+$ and hence $y_e\ge t-3\zeta$ everywhere as well. Fix these calibrated activities $\lambda$.

\paragraph{Step 3: Uniform residual covariance bound.}
In any subgraph $W\subseteq J$ with activities $\lambda$, let $I_e$ be the exact hard-core indicator of $e\in E(W)$. We claim that for every $f\in E(W)$,
\begin{equation}\label{eq:hc-cov}
  \sum_{e\in E(W)} |\cov_W(I_e,I_f)| \;\le\; C_* \;:=\; 1 + 2/c_*.
\end{equation}
First couple the hard-core laws on $W$ and $W-v$: expose $v$ in $W$; if $v$ is free, copy the matching to $W-v$; if $v$ is matched by $vw$, recursively couple the conditional law on $W-v-w$ with $W-v$ (deleting $w$) and add $vw$ on the $W$ side. Inducting on $|V(W)|$ bounds $\E[|M_W\triangle M_{W-v}|]\le 1/c_*$, since $(1-c_*)(1+1/c_*)\le 1/c_*$. Composing two vertex-deletion couplings for the endpoints of $f$ and adding $f$ couples the law conditioned on $I_f=1$ with the unconditioned law with expected symmetric difference at most $C_*$; multiplying by $\Prb[I_f=1]$ yields~\eqref{eq:hc-cov}.

\paragraph{Step 4: Random-order approximate conditionals and bounded-depth truncation.}
Consider a sequential experiment that scans the $l=|E_J|$ edges in a uniform random order: skip any edge blocked by an earlier selected edge; otherwise, in the residual graph $W$ (unprocessed edges with endpoints of selected edges removed), compute a fixed-depth ($\ell_{\mathrm{coin}}$) estimate from~\eqref{eq:hc-tree} and round it to a $B_{\mathrm{coin}}(K,\delta)$-bit dyadic fraction $\widetilde y_e(W)$ satisfying
\[
  |\widetilde y_e(W) - y_e(W)| \;\le\; \beta\, y_e(W)\bigl(1-y_e(W)\bigr), \qquad \beta C_* \;\le\; \frac{\delta}{4K},
\]
and include $e$ using an independent $B_{\mathrm{coin}}$-bit coin seed (possible with constant $\ell_{\mathrm{coin}}, B_{\mathrm{coin}}$ since $y_e(W)\ge\lambda_- c_*^2$ and $1-y_e(W)\ge c_*$). Fix any edge $f$ and track the exact hard-core conditional probability $Y$ of including $f$ given the observed prefix and decisions so far. At step $l-r+1$ (when $r$ edges remain unprocessed), if $f$ is already decided then $Y$ does not change. Conditional on $f$ being among the $r$ unprocessed edges (an event of unconditional probability $r/l$ under a uniform permutation, since decisions depend only on the processed prefix), the next edge $e$ is uniformly random over the $r$ unprocessed edges. Write $Y_1 = \Prb_W[I_f=1\mid I_e=1]$ and $Y_0 = \Prb_W[I_f=1\mid I_e=0]$ (with $Y = y_e Y_1 + (1-y_e)Y_0$); conditional on an unblocked $e$, the expected drift of $Y$ under the approximate coin $\widetilde y_e$ has magnitude
\[
  |\widetilde y_e - y_e|\,|Y_1 - Y_0| \;\le\; \beta\, y_e(1-y_e)|Y_1 - Y_0| \;=\; \beta\,|\cov_W(I_e, I_f)|,
\]
which holds also when $e=f$. Averaging over $e$ via~\eqref{eq:hc-cov} and multiplying by the probability $r/l$ that $f$ is unprocessed gives expected step drift at most $(\beta C_*/r)\cdot(r/l) = \beta C_*/l$. Summing over $r=l,\dots,1$ shows that $f$'s final inclusion probability differs from $y_f$ by at most $\beta C_*\le \delta/(4K)$.

Evaluating $\widetilde y_e(W)$ inspects the $\ell_{\mathrm{coin}}$-ball of $e$ in the line graph of $J$, and knowing which edges in that ball are still unblocked depends on decisions on edges within line-graph distance $d_{\mathrm{eval}}=\ell_{\mathrm{coin}}+1$ (defining a dependency graph of maximum degree $B_1=O_{K,\delta}(1)$ on $E_J$). Choose $h_0=O_{K,\delta}(1)$ so that $B_1^{h_0}/(h_0+1)!\le \delta/(4K)$. Couple independent continuous ranks $U_e\in[0,1)$ to $B_{\mathrm{rank}}$-bit discrete ranks $R_e=\floor{2^{B_{\mathrm{rank}}} U_e}$ (defining the discrete total order by $(R_e, \text{ID}(e))$), choosing $B_{\mathrm{rank}}=O_{K,\delta}(1)$ large enough that the probability of any rounded rank tie inside an edge's $h_0$-ball is at most $\delta/(4K)$. Define the local rule at $e$: if the $h_0$-ball contains a strictly descending path of length $h_0$ starting at $e$ in the discrete order, output $0$; otherwise evaluate the sequential decision recursively on earlier neighbors (using only the ranks of unprocessed neighbors inside the $h_0$-ball). Because every predecessor reachable along a descending path of length $j\ge 1$ has maximum descending path length below $h_0-j$, its evaluation is untruncated and matches the full sequential experiment on the discrete order; hence the output is always a valid matching. Whenever the continuous order has no descending path of length $h_0$ from $e$ and no rounded tie in its $h_0$-ball, the rule agrees with the continuous-order experiment, giving
\[
  \Prb[e\in M] \;\ge\; t - 3\zeta - \frac{\delta}{4K} - 2\cdot\frac{\delta}{4K} \;\ge\; \frac{1-4\delta}{K}.
\]
Each edge's determining list consists of the $(B_{\mathrm{rank}}+B_{\mathrm{coin}})$-bit strings in its $h_0$-ball, constructible and evaluable in $O_{K,\delta}(1)$ time per edge.
\end{proof}

\subsection{Constant-list derandomization and signed Euler-tour halving}\label{sec:shannon-choose}

\begin{lemma}[Deterministic matching selection across bins]\label{lem:shannon-choose}
Fix $K\ge 2$ and $\delta\in(0,1/20)$ as in Lemma~\ref{lem:shannon-sample}. Given edge-disjoint loopless multigraphs $J_1,\dots,J_b$ on common vertex set $V$ (each given by its list of edges on nonisolated vertices) with $\Delta(J_j)\le K$ and $\Gamma(J_j)\le (1+\delta)K$, one can deterministically select one matching $M_j\subseteq E(J_j)$ in each bin so that every vertex $v\in V$ is covered at least
\[
  \frac{1-4\delta}{K}\sum_{j=1}^b d_{J_j}(v) - 2
\]
times, in deterministic time $O_{K,\delta}\bigl(|V| + b + \sum_{j=1}^b |E(J_j)|\bigr)$.
\end{lemma}
\begin{proof}
Using a shared zeroed length-$|V|$ scratch array, compactly relabel the nonisolated vertices of each nonempty bin $J_j$ and invoke Lemma~\ref{lem:shannon-sample} in $O_{K,\delta}(|E(J_j)|)$ time. Inside each bin, construct the bounded-degree conflict graph on edge strings by joining any two strings that co-occur on some edge's determining list, and greedily vertex-color it with a constant number $C_{\mathrm{conf}}(K,\delta)$ of colors. Assigning one shared $B_{\mathrm{bits}}$-bit string to all variables of the same color and enumerating all $L_{\mathrm{list}} = 2^{B_{\mathrm{bits}} C_{\mathrm{conf}}}$ assignments (a constant power of two) produces in each bin $J_j$ a list of $L_{\mathrm{list}}$ valid matchings (with repetitions) whose uniform average matches the exact per-edge marginal $\ge (1-4\delta)/K$. Thus every vertex $v$ receives at least $L_{\mathrm{list}}\frac{1-4\delta}{K}\sum_j d_{J_j}(v)$ total coverages across all lists.

We now halve the list length simultaneously across all bins in $\log L_{\mathrm{list}}$ rounds. In one round, pair up the matchings in every bin's current list. For each pair $(M',M'')$, the multiset union $M'\uplus M''$ decomposes into alternating even cycles (including $2$-cycles for common edges) and alternating paths. Choosing one of the two alternating halves of each component always covers every cycle vertex and every path interior vertex exactly once (preserving half of its $2$ coverages). On each path component, choosing an alternating half corresponds to assigning $0/1$ endpoint-coverage bits subject to a single constraint: an odd-length path requires its two endpoints to receive the \emph{same} bit, while an even-length path requires them to receive \emph{different} bits.

Form an auxiliary multigraph $H_{\mathrm{aux}}$ on $V$ containing one edge joining the two endpoints of every path component across all pairs and all bins, tagged \texttt{SAME} (odd path) or \texttt{DIFF} (even path). In each connected component of $H_{\mathrm{aux}}$, attach a dummy vertex to all odd-degree vertices (if any) with arbitrary tags, and trace a single Euler tour of the entire component by Hierholzer's algorithm (starting at the dummy vertex if present): choose the first departure bit freely, propagate across each traversed edge according to its tag, and at every intermediate visit depart with the complement of the arrival bit. Only the wraparound between final arrival and initial departure can fail to complement, so every real vertex of auxiliary degree $d$ receives at least $d/2-1$ ones. Applying these endpoint bits selects one valid matching per pair, replacing $C_v$ coverages at $v$ by at least $C_v/2 - 1$. Over $\log L_{\mathrm{list}}$ rounds, the cumulative loss per vertex is at most $\sum_{r=0}^{\log L_{\mathrm{list}}-1} 2^{-r} < 2$, yielding the claimed coverage bound in $O_{K,\delta}(|V|+b+\sum_j |E(J_j)|)$ deterministic time.
\end{proof}

\subsection{Multi-phase reduction and proof of Theorem~\ref{thm:shannon}}\label{sec:shannon-proof}

\begin{proof}[Proof of Theorem~\ref{thm:shannon}]
Given any fixed real $\eps\in(0,1/2)$, replace $\eps$ by a fixed rational $\eps'\in(0,\eps]$ (so $\floor{(1+\eps')\Delta}\le\floor{(1+\eps)\Delta}$ and $O_{\eps'}(\cdot)=O_\eps(\cdot)$); thus we may assume $\eps$ is rational. The first statement of Theorem~\ref{thm:shannon} follows immediately from the second by fixing $\eps=1/4$, since the second statement guarantees at most $\floor{3\Delta/2}$ colors for all $\Delta$ (both for $\Delta<\Delta_0(1/4)$ via Proposition~\ref{prop:shannon-bounded} and for $\Delta\ge\Delta_0(1/4)\ge 4$, where every triple has at most $\floor{3\Delta/2}$ edges and every odd set of size at least $5$ has density at most $5\Delta/4$, so $\max\{\ceil{\Gamma(G)},\floor{5\Delta/4}\}\le\floor{3\Delta/2}$).

Set the constant rational parameters
\[
  \delta = \frac{\eps}{100}, \qquad A_{\mathrm{odd}} = \Ceil{1+\frac{2}{\delta}}, \qquad
  \eta = \tau = \frac{\delta}{4 A_{\mathrm{odd}}}, \qquad \sigma = \frac{\eps}{10}.
\]
Choose a fixed power-of-two bin degree bound $K\ge 1/\delta$ sufficiently large for Lemma~\ref{lem:shannon-bins} with $(\sigma,\tau,\eta)$. Define the geometric phase factor and degree bounds
\[
  f_0 = 1 - \frac{1-5\delta}{K}, \qquad P_i = f_0^i \Delta, \qquad T_{\mathrm{ph}} = \min\{i\ge 0 : P_i \le \sigma\Delta\}.
\]
The number of phases $T_{\mathrm{ph}}$ is a constant depending only on $\eps$, and every $P_i$ has fixed bounded denominator. Let $\Delta_0(\eps)\ge \max\{4,\, 2K/(\delta\sigma)\}$ be a threshold large enough for Lemmas~\ref{lem:shannon-bins} and~\ref{lem:shannon-density} across all $T_{\mathrm{ph}}$ phases.

If $\Delta < \Delta_0(\eps)$, run Proposition~\ref{prop:shannon-bounded} directly to compute a proper $\floor{3\Delta/2}$-edge coloring in deterministic $O_\eps(1+n+m)$ time (meeting the theorem's guarantee for $\Delta<\Delta_0(\eps)$).

Assume now that $\Delta\ge\Delta_0(\eps)$, and write $N=n+m$ (so $\Delta\le N$). Initialize $U_0=G$. For each phase $i=0,1,\dots,T_{\mathrm{ph}}-1$, maintaining $\Delta(U_i)\le P_i$ and $|V(U_i)|+|E(U_i)|\le N$:
\begin{enumerate}
  \item Apply Lemma~\ref{lem:shannon-density} to $U_i$ with parameters $\kappa=\delta/2$ and degree bound $P_i$, obtaining $H_i$ with $\Delta(H_i)\le P_i$ and $\Gamma(H_i)\le (1+\delta/2)P_i$ (storing the contraction records).
  \item Apply Lemma~\ref{lem:shannon-bins} to $H_i$ at bound $P_i$, partitioning $E(H_i)$ into $b_i$ edge-disjoint bins $J_1,\dots,J_{b_i}$ with $P_i\le K b_i\le (1+2\tau)P_i$ and $\Delta(J_j)\le K$. Every bin $J_j$ satisfies $\Gamma(J_j)\le (1+\delta)K$: for odd sets of size $s>A_{\mathrm{odd}}$, $sK/(s-1)\le (1+\delta)K$ automatically; for odd $3\le s\le A_{\mathrm{odd}}$, summing the pair-multiplicity bound of Lemma~\ref{lem:shannon-bins} over the $\binom{s}{2}$ pairs in $S$ gives
  \[
    \frac{2e_{J_j}(S)}{s-1} \;\le\; \frac{2e_{H_i}(S)}{(s-1)b_i} + s\eta K \;\le\; (1+\delta/2)\frac{P_i}{b_i} + A_{\mathrm{odd}}\eta K \;\le\; (1+\delta)K.
  \]
  \item Apply Lemma~\ref{lem:shannon-choose} to $J_1,\dots,J_{b_i}$ to select $b_i$ edge-disjoint matchings, assign them $b_i$ distinct colors reserved in positions $\{L_i+1,\dots,L_i+b_i\}$ (where $L_i=\sum_{j<i} b_j$), and delete them from $H_i$ to form $U_{i+1}$. Because the bins exhaust $H_i$, every vertex of degree $d\le P_i$ in $H_i$ has remaining degree in $U_{i+1}$ at most
  \[
    d - \frac{1-4\delta}{K}\,d + 2 \;\le\; \left(1-\frac{1-4\delta}{K}\right)P_i + 2 \;\le\; f_0 P_i \;=\; P_{i+1}
  \]
  for $\Delta\ge\Delta_0(\eps)$. Moreover, edge deletion ensures $\Gamma(U_{i+1})\le \Gamma(H_i)\le (1+\delta/2)P_i$.
\end{enumerate}

At termination, $\Delta(U_{T_{\mathrm{ph}}})\le \sigma\Delta$. Bin $U_{T_{\mathrm{ph}}}$ once more via Lemma~\ref{lem:shannon-bins} at bound $P=\sigma\Delta$, obtaining $b_{T_{\mathrm{ph}}}$ bins with $K b_{T_{\mathrm{ph}}}\le (1+2\tau)\sigma\Delta$ and $\Delta(J)\le K$. Since $K$ is a fixed power of two, for each bin compute a balanced orientation (Lemma~\ref{lem:euler-basic}(1)), split the resulting degree-$\le K/2$ bipartite graph into $K/2$ matchings by $\log(K/2)$ balanced binary splits (Lemma~\ref{lem:euler-basic}(2)), yielding $K/2$ degree-$\le 2$ subgraphs of the bin, and $3$-color each using fresh colors (paths and even cycles use $2$ colors, odd cycles use $3$). This colors $U_{T_{\mathrm{ph}}}$ deterministically in $O_\eps(N)$ time using at most $\frac{3}{2}K b_{T_{\mathrm{ph}}}\le 3\sigma\Delta$ fresh colors above $L_{T_{\mathrm{ph}}}$.

Now expand the contractions in reverse order for $i=T_{\mathrm{ph}}-1,\dots,0$. At step $i$, all colors on $U_{i+1}$ lie strictly above $L_{i+1}$ and the $b_i$ deleted matchings use $\{L_i+1,\dots,L_{i+1}\}$, so $H_i$ is colored entirely within the suffix palette strictly above $L_i$; applying Lemma~\ref{lem:shannon-density} on this suffix leaves $\{1,\dots,L_i\}$ free for phases $0,\dots,i-1$. Inductively, the total number of colors used on $U_0=G$ is at most
\[
  \max\Bigl\{L_{T_{\mathrm{ph}}} + 3\sigma\Delta,\; \max_{0\le i < T_{\mathrm{ph}}}\bigl(L_i + \ceil{\Gamma(U_i)}\bigr)\Bigr\}.
\]
Summing the geometric series for $L_i$ gives
\[
  L_i \;=\; \sum_{j<i} b_j \;\le\; \frac{1+2\tau}{K}\sum_{j<i} P_j
      \;=\; \frac{1+2\tau}{1-5\delta}(\Delta - P_i)
      \;\le\; \left(1+\frac{\eps}{10}\right)(\Delta - P_i).
\]
For $i=0$, $L_0=0$ gives $\ceil{\Gamma(G)}$. For $1\le i<T_{\mathrm{ph}}$, using $(1+\delta/2)/f_0 \le 1+\eps/10$ and $\Gamma(U_i)\le (1+\delta/2)P_{i-1} = ((1+\delta/2)/f_0)P_i$, we obtain
\[
  L_i + \ceil{\Gamma(U_i)} \;\le\; \left(1+\frac{\eps}{10}\right)(\Delta-P_i) + \left(1+\frac{\eps}{10}\right)P_i + 1 \;=\; \left(1+\frac{\eps}{10}\right)\Delta + 1 \;\le\; (1+\eps)\Delta.
\]
Finally, $L_{T_{\mathrm{ph}}} + 3\sigma\Delta \le (1+\eps/10)\Delta + 3(\eps/10)\Delta \le (1+\eps)\Delta$. By integrality, the number of colors is at most $\max\{\ceil{\Gamma(G)},\floor{(1+\eps)\Delta}\}$, which is also at most $\floor{3\Delta/2}$ for $\Delta\ge\Delta_0(\eps)\ge 4$ (as $\eps<1/2$). Because $T_{\mathrm{ph}}=O_\eps(1)$ and every step in each phase runs in deterministic $O_\eps(N)$ time, the total running time is $O_\eps(1+n+m)$.
\end{proof}

\section{Data Structures, Separable Fans, and Multigraph Preparation}\label{sec:vizing-prep}

Sections~\ref{sec:vizing-prep}--\ref{sec:vizing-analysis} prove Theorem~\ref{thm:vizing}. Given a loopless multigraph $G=(V,E)$ with $n$ vertices, $m$ edges, maximum degree $\Delta$, and maximum multiplicity $\mu$, if $m=0$ we return the empty coloring in $O(1+n)$ time. Otherwise discard isolated vertices and compact vertex identifiers in $O(1+n+m)$ time, so $m>0$, $Q=\Delta+\mu\le 2m$, and there are at most $2m$ active vertices. Define
\[
  D \;=\; \ceil{\log(2+\Delta)}, \qquad h \;=\; 2^{\ceil{\log(2D)}} \in [2D,4D), \qquad J \;=\; \log h.
\]
Throughout Part~III, a \emph{partial $[q]$-coloring} $\chi$ assigns colors in $[q]$ to some edges and leaves the remaining edges \emph{blank} (uncolored), maintaining properness on all colored edges.

\subsection{Sparse binary tries and chunked bounded-path sequences}\label{sec:vizing-ds}

\paragraph{Sparse binary tries.}
We store edges in doubly linked lists by color and maintain at each vertex sparse binary tries keyed by $O(\log q)$-bit integers (colors, reservations, and fixed tuples bounded by $\poly(2+q)$; thus $O(\log q)$ time per operation in Section~\ref{sec:vizing-sparse} where $q\le 2m$, and $O(D)$ time when $q=Q=\Delta+\mu$). Because present and reserved color sets at any vertex are disjoint, maintaining subtree counts of occupied keys (either in a combined occupancy trie or by summing subtree counts across the present and reserved tries) finds a key absent from both sets in $O(\log q)$ (respectively $O(D)$) time by descending into any half-interval containing an unoccupied index. All vertex-indexed scratch arrays are initialized once and cleared on touched entries.

\paragraph{Chunked $2$--$3$ tree sequences for bounded-length paths.}
Both our sparse-completion routine (Section~\ref{sec:vizing-sparse}) and our palette-transfer algorithm (Sections~\ref{sec:vizing-transfer}--\ref{sec:vizing-analysis}) maintain dynamic collections of vertex-disjoint paths and cycles (two-color components or exceptional-run sequences) and require fast local edits and bounded-length queries without paying $\log m$ per operation.

\begin{lemma}[Chunked $2$--$3$ tree bounded-path structure]\label{lem:vizing-chunks}
Let $R\ge 2$ be a scale parameter and consider a dynamic collection of unoriented paths and cycles on $U$ items, where items may carry Boolean marks. One can maintain the collection so that:
\begin{enumerate}
  \item Initial construction takes $O(1+U)$ deterministic time.
  \item Each elementary link, cut, point mark update, or subpath reversal (via two cuts and two links) takes $O(\log(2+R))$ worst-case deterministic time, and reports both endpoints and lengths of the $O(1)$ affected old and new paths (not cycles) of length strictly less than $R$.
  \item Given an item together with an initial direction (one of its incident edges, or the unique inward direction from an endpoint), testing whether the directed interval of at most $R$ items contains a mark (and locating the first mark), or finding the opposite endpoint when the path has length less than $R$ (or certifying length at least $R$ or a cycle), takes $O(\log(2+R))$ deterministic time.
  \item Rescaling from $R$ to a larger scale $R'>R$ takes $O((1+U/R)\log(2+R'))$ deterministic time.
\end{enumerate}
\end{lemma}
\begin{proof}
Decompose every path or cycle into a doubly linked list of \emph{chunks} in edge order, with each chunk storing between $R$ and $3R$ items (except that a component of size less than $R$ forms a single chunk; cycles store a cyclic closure link). Neighbor links between chunks record which ends meet, so no global orientation is needed (lazy reversal bits align mismatched orientations whenever two chunks are joined). Represent each chunk by a $2$--$3$ tree (every internal node has $2$ or $3$ children and all leaves lie at equal depth) with parent pointers, subtree item counts, subtree mark counts, and lazy reversal bits, with direct leaf pointers from items.

\emph{Logarithmic split and join.} Joining two $2$--$3$ trees of heights $h_1\le h_2$ adds a new $2$-child root when $h_1=h_2$; when $h_1<h_2$, it descends the outer spine of the taller tree to depth $h_2-h_1-1$ (a node at height $h_1+1$), attaches the shorter tree as a child of that node, and splits $4$-child nodes upward. This costs $O(1+(h_2-h_1))$ time and raises the maximum height by at most $1$; moreover, whenever the height increases strictly, the new root has only $2$ children. To split a chunk tree of height $O(\log(2+R))$ at a position, push lazy reversal flags along the root-to-leaf path, collect the left and right side subtrees by height, and reassemble each side bottom-up by joining the at most two siblings at each height $j=0,1,\dots$ into a running accumulator. We claim that before processing height-$j$ siblings, the accumulator has height at most $j+1$: starting from height at most $j+1$, joining one height-$j$ sibling gives height at most $j+2$, and if it reaches $j+2$ the new root has $2$ children, so joining a second height-$j$ sibling at height $j$ cannot overflow that root. Hence every join where the accumulator is taller has height difference at most $2$, while joins where the accumulator is shorter telescope against the accumulator's nondecreasing height. Therefore splitting takes $O(\log(2+R))$ time.

\emph{Updates, queries, and rescaling.} Cutting or linking an edge splits or joins $O(1)$ chunks, opening cycles as needed and merging any fragment smaller than $R$ with a neighbor (bisecting any merge exceeding $3R$, and repeating once if two fragments merge below $R$), costing $O(\log(2+R))$ time. Any nonempty path of length less than $R$ occupies a single chunk, so inspecting the $O(1)$ chunks before and after an edit reports all affected old and new short paths directly. Any directed interval of at most $R$ items crosses at most $2$ chunks, giving $O(\log(2+R))$ query time. Maintaining a list of all chunks of size at least $R$ (which includes every multi-chunk component) allows rescaling to $R'>R$ by scanning only those $O(U/R)$ chunks and re-chunking via joins and splits in $O((1+U/R)\log(2+R'))$ time.
\end{proof}

\subsection{Separable fans, direct activation, and multigraph preparation}\label{sec:vizing-fans}

Following Assadi, Behnezhad, Bhattacharya, Costa, Solomon, and Zhang~\cite{AssadiBBCSZ25,AssadiBBCSZ26} and Costa~\cite{Costa25}, we work with separable u-fans. A \emph{slot} $(v,c)$ is \emph{available} if color $c$ is missing at vertex $v$. A \emph{fan} (u-fan) consists of two blank edges $uv,uw$ on three distinct vertices $u,v,w$ together with three reserved available slots $(u,a)$, $(v,b)$, $(w,b)$ with $a\ne b$. We call $u$ its \emph{center}, $v,w$ its \emph{leaves}, and $(a,b)$ its ordered \emph{type}. A family of fans is \emph{separable} if no blank edge and no slot is used by more than one fan. Discarding (\emph{releasing}) a fan simply frees its blank edges and reserved slots without modifying the coloring.

For any two distinct colors $a,x$, the subgraph of edges colored $a$ or $x$ consists of paths and even cycles. Flipping the $(a,x)$-path starting at an available slot $(v,a)$ interchanges $a$ and $x$ on every edge of the path; at the two endpoints, the missing colors switch and any reservations on those two end slots follow the switch (for a trivial zero-edge path at $v$, simply interchange the reservations on $(v,a)$ and $(v,x)$). Flips on disjoint color pairs, or on distinct components of the same color pair, commute and preserve separability.

\begin{lemma}[Direct activation]\label{lem:vizing-direct}
In a separable family of fans:
\begin{enumerate}
  \item A single fan of type $(a,b)$ can be activated to color one of its blanks using at most one $(a,b)$-path flip, destroying at most one other fan in the family and creating no new blanks.
  \item Given $s$ fans of a single ordered type $(a,b)$ where colors $a$ and $b$ have $m'$ colored edges in total, one can deterministically color at least $s/4$ blanks in $O(D(1+s+m'))$ time, releasing the remaining fans of type $(a,b)$, destroying at most one outside fan per newly colored blank (i.e., per activated fan), and changing no surviving outside reservation.
\end{enumerate}
\end{lemma}
\begin{proof}
For part (1), flip the $(a,b)$-path starting at center $u$ (making $b$ missing at $u$) and assign color $b$ to the blank $uv$ or $uw$ whose leaf is \emph{not} the opposite endpoint of the flipped path. Only the opposite end slot of the path (or $(u,b)$ if the path is trivial) can belong to another fan, so at most one other fan is lost.

For part (2), traverse the $(a,b)$-components touching the $s$ fans in $O(D(1+s+m'))$ time using the color edge lists and sparse binary tries. Each fan touches at most $3$ components, and each component contains end slots of at most $2$ fans of type $(a,b)$, so each fan conflicts with at most $3$ other fans of type $(a,b)$. Greedily selecting a maximal conflict-free subset activates at least $s/4$ fans simultaneously on disjoint components, releasing the unselected fans of type $(a,b)$ and discarding any outside fan whose reservation is hit at a flipped path's opposite end.
\end{proof}

Next we present the deterministic multigraph fan-preparation routine, adapting~\cite[Sections~6--7 and Appendix~A]{AssadiBBCSZ25} (see also~\cite[Section~8.7]{Costa25}) with deterministic binary tries and even-length vertex-disjoint alternating prefixes.

\begin{lemma}[Deterministic multigraph fan preparation]\label{lem:vizing-prepare}
Let $Q=\Delta+\mu$ with $\Delta\ge 1$. Given a proper partial $[Q]$-coloring with $\lambda>0$ blanks, one can deterministically modify the coloring in $O(D(m+\Delta\lambda))$ time, never increasing the blank count, and either decrease the number of blanks by at least $\lambda/20$ or output a separable family of at least $\lambda/8$ fans.
\end{lemma}
\begin{proof}
Assign every blank edge a \emph{single} record by choosing one endpoint as its center and reserving an available slot there, distinct across all singles at that vertex; throughout the proof, a \emph{record} means an active single or an already-formed fan. Whenever $d_0(v)$ blanks touch $v$, at least $\mu+d_0(v)$ colors are missing at $v$, while all active records reserve at most $d_0(v)$ slots at $v$ (each single uses $1$ slot on $1$ blank, and each fan uses $1$ center slot for $2$ blanks and $1$ leaf slot per blank), so at least $\mu$ unreserved missing (\emph{spare}) colors always exist at $v$. Process center colors $\alpha\in[Q]$ in order, taking all surviving singles whose center reservation is $\alpha$ (their centers are distinct).

\paragraph{Growing and disjointifying Vizing stars.}
For a single at center $u$, grow a Vizing star with distinct leaves $v_1,\dots,v_k$ and designated edges $e_i=uv_i$ ($e_1$ being the blank): at each new leaf $v_i$, select a set $C_i$ of $\mu$ spare colors (via the sparse binary trie in $O(\mu D)$ time) and enqueue them for inspection. Stop if any color in $C_i$ is missing at $u$, or if $C_i$ intersects $\bigcup_{r<i} C_r$. Otherwise, after $i$ leaves, all $i\mu$ colors in $\bigcup_{r\le i} C_r$ are present at $u$, whereas at most $i\mu-1$ colored edges at $u$ go to $\{v_1,\dots,v_i\}$ (since $e_1$ is blank and every pair has multiplicity at most $\mu$). Hence dequeuing colors from the queue finds a color in $\bigcup_{r\le i} C_r$ appearing on a colored edge $e_{i+1}=u v_{i+1}$ to a new leaf $v_{i+1}$; record parent $p(i+1)\le i$ with $\chi(e_{i+1})\in C_{p(i+1)}$. \emph{Rotating to $v_j$} shifts colors backward along the parent chain from $1$ to $j$ and blanks $e_j$, preserving colors at $u$ and consuming only spare leaf slots. Since each color in $[Q]$ is enqueued and inspected at most once, growing a star takes $O(D\Delta)$ time.

Maintain a set of vertex-disjoint kept stars while scanning the singles of group $\alpha$. If the next single's center $u$ already lies as a leaf in a kept star, rotate that kept star to $u$, color the resulting blank with $\alpha$, and retire both singles and the kept star. (In particular, if a parallel single at $u$ shares its blank endpoints with a kept star centered at $u'$, then $u$ is already leaf $v_1$ of $u'$'s star and is handled immediately here.) Otherwise grow $u$'s star until it finishes or first hits a kept star: if it hits a kept center, apply the same rule with roles swapped; if it hits a kept leaf $v$, rotate both stars to $v$ (producing two blanks whose other endpoints both miss $\alpha$), retire both singles and stars, and either color one blank with $\alpha$ (if $\alpha$ is missing at $v$, discarding any other record reserving $(v,\alpha)$) or pick a spare color at $v$ to form a fan centered at $v$ with leaves the two former centers and leaf reservations $\alpha$. For every kept star whose final set $C_k$ contains a color missing at its center, rotate to $v_k$, color with that color, retire the single, and discard at most one other record at the center.

\paragraph{Growing vertex-disjoint even alternating prefixes.}
Every remaining kept star has a repeated color $\beta\in C_i\cap C_k$ ($i<k$) with $\alpha\notin\bigcup_{r\le k} C_r$. Note two local operations on the $(\beta,\alpha)$-path from $u$:
\begin{itemize}
  \item \emph{Rule~1 (full path):} Flip the entire $(\beta,\alpha)$-path from $u$. If it does not end at $v_i$, rotate to $v_i$ and finish with $\beta$; if it ends at $v_i$ (necessarily even length), rotate to $v_k$ and finish with $\beta$ (if the parent chain uses the original first $\beta$-edge, its new color $\alpha$ is now free at $v_i$).
  \item \emph{Rule~2 (truncated flip):} If the next edge after any (even or odd) prefix of the $(\beta,\alpha)$-path from $u$ has been blanked, flip the prefix strictly before the blank, rotate to $v_i$, and finish with $\beta$. Flipping that prefix frees $\beta$ at $u$ and leaves the endpoint immediately before the blank proper (its incident edge of the swapped color was just blanked), requiring no leaf witness outside the intact prefix.
\end{itemize}
Starting from $a$ remaining stars, maintain vertex-disjoint even $(\beta,\alpha)$-prefixes (initially just each star's center, so every non-center prefix vertex is covered by a prefix $\alpha$-edge). Run passes visiting each active star once, stopping as soon as at most $a/2$ stars remain (discarding those leftovers). At the current end $z$ of a prefix, attempt to extend by $\beta$ ($zx$) and then $\alpha$ ($xy$):
\begin{enumerate}
  \item If either edge is absent, apply Rule~1 to the full path, retire the star and single, discard any record whose reservation is hit at the terminal vertex, and retire any other active star containing the terminal vertex.
  \item If $xy$ is unused by all prefixes, append $zx$ and $xy$ to the prefix (neither $x$ nor $y$ is another center since they have $\alpha$ present).
  \item If another prefix (with color $\gamma$) enters $xy$ at the \emph{same} end $x$ via $z'x$, blank $zx$ and $z'x$, apply Rule~2 to both even prefixes up to $z$ and $z'$ (freeing $\alpha$ at the distinct vertices $z,z'$ and $\beta$ at $x$), retire both stars and singles, and form a new fan centered at $x$ with blank edges $xz,xz'$ and reservations $(x,\beta),(z,\alpha),(z',\alpha)$.
  \item If another prefix enters $xy$ at the \emph{opposite} end $y$, blank $xy$ and apply Rule~2 to both odd prefixes through their incoming edges at $x$ and $y$ (completing two singles and blanking one edge, a net gain of $+1$ colored edge), retiring both stars and singles.
\end{enumerate}
In every case, Rule~1 and Rule~2 flips involve only colors $\alpha$ and $\beta$; since $\alpha\notin\bigcup_{r\le k} C_r$ and $\beta\notin C_r$ for $r<i$, flipping the prefix never disturbs $C_r$ ($r<i$) or $v_i$'s parent chain (except possibly the first $\beta$-edge in Rule~1 when the path ends at $v_i$, which is handled by rotating to $v_k$). Moreover, no prefix or star rotation alters a star edge of another active star, because other active centers miss $\alpha$ and can only be hit as terminal vertices in Case~1, which retires them immediately; hence all surviving stars and prefixes remain intact and vertex-disjoint.

\paragraph{Time and accounting.}
After $t$ passes, each surviving prefix uses $t$ distinct $\alpha$-edges. Letting $m_\alpha$ denote the initial number of edges of color $\alpha$, because each coloring modification retires at least one single and alters any color's edge count by $O(1)$, color $\alpha$ has at most $m_\alpha+O(\lambda)$ edges throughout, bounding the number of passes by $O(1+(m_\alpha+\lambda)/a)$ when $a>0$. Charging clearing and flips to prior extensions and summing over $\alpha\in[Q]$ gives $O(m+Q\lambda+\Delta\lambda)$ total elementary operations, hence $O(D(m+\Delta\lambda))$ time with sparse binary tries.

Let $C$ be the net decrease in blanks and $F$ the number of fans ever formed. Each operation retires at most $2$ singles per fan and at most $3$ singles per net colored edge (including terminal-vertex retirements), while end-of-group discards total at most $\lambda/2$. Thus $\lambda/2\le 2F+3C$. Since at most $C$ previously created fans can be destroyed, if $C<\lambda/20$ then at least $F-C \ge \lambda/8$ separable fans survive.
\end{proof}

\section{Deterministic Sparse Completion of Partial Multigraph Colorings}\label{sec:vizing-sparse}

In this section we prove a self-contained deterministic completion theorem for partial multigraph colorings with at most $m/q^{c_0}$ uncolored edges (called \emph{holes} in this section). It adapts the multi-step Vizing chain method of Bernshteyn and Dhawan~\cite{BernshteynD25} and Dhawan~\cite{Dhawan24} to deterministic worst-case $O(m\log q)$ time by finishing almost all search paths through a $5$-color infrequent reserve $H$ and jumping over runs of exceptional cuts using the chunked sequence structure of Lemma~\ref{lem:vizing-chunks}.

\begin{theorem}[Deterministic sparse completion]\label{thm:vizing-sparse}
There is an absolute integer $c_0\ge 1$ such that for any loopless multigraph $G$ with $m>0$ edges, maximum degree $\Delta$, maximum multiplicity $\mu$, and any palette size $\Delta+\mu\le q\le 2m$, any proper partial $[q]$-coloring of $G$ with at most $m/q^{c_0}$ holes can be completed to a proper $[q]$-coloring of $G$ in deterministic time $O(m\log q)$.
\end{theorem}

\subsection{Single-step recoloring in a fixed coloring}\label{sec:vizing-step}

Fix a proper partial $[q]$-coloring $\chi$ for a batch of searches. For each ordered adjacent pair $(y,z)$, assign the parallel copies between $y$ and $z$ distinct \emph{proposals} from the colors missing at $z$ in $\chi$ (at least $\mu$ exist, chosen in increasing color order). A \emph{state} is either:
\begin{itemize}
  \item a \emph{root state}: a hole $e_0=xy$ with one designated pivot $y$; or
  \item an \emph{internal state}: an oriented colored edge $e_0=xy$ of color $\beta=\chi(e_0)$ together with an incoming color $\alpha\ne\beta$ present at \emph{both} $x$ and $y$, with \emph{incoming pair} $\{\alpha,\beta\}$ and \emph{far pivot} $y$. (Intuitively, we arrive here by cutting $e_0$ out of an $\{\alpha,\beta\}$-path and flipping the prefix strictly before $e_0$.)
\end{itemize}
The \emph{star} $F$ of a state consists of $y$ and all its neighbors in $G$.

From any state, build a sequence of distinct spokes $e_i=y v_i$ starting with $v_0=x$: let $p_i$ be the proposal of $e_i$. Stop with a \emph{direct finish} if $p_i$ is missing at $y$ (or equals $\beta$ for an internal state). Otherwise stop at the first \emph{repetition} $p_i=p_j=b$ ($i<j$, with $v_i\ne v_j$ since parallel copies have distinct proposals). Otherwise take $e_{i+1}$ to be the spoke at $y$ of color $p_i$. At a repetition, define the \emph{outgoing pair} $\{a,b\}$ by:
\begin{itemize}
  \item \emph{Exceptional state:} if the state is internal and $b=\alpha$, set $a=\beta$ (so outgoing pair equals incoming pair). Because the spoke sequence depends only on the oriented edge $e_0$ and not on $\alpha$, there is \emph{at most one exceptional state per oriented colored edge}.
  \item \emph{Ordinary state:} otherwise choose a fixed color $a$ missing at $y$ in $\chi$ (so $\{a,b\}$ is disjoint from any incoming pair).
\end{itemize}
Trace the $\{a,b\}$-path $W$ in $\chi$ from $v_i$ (which misses $b$); if it reaches $y$, discard it and trace from $v_j$ instead. On the chosen trace from $v_\ell$ ($\ell\in\{i,j\}$), we either flip the complete path (if it avoids $y$) or \emph{cut} at an edge of the path whose two colors are both present at both ends (flipping the prefix strictly before the cut, uncoloring the cut edge, and advancing to the internal state on the oriented cut edge with far pivot). In either case shift the fan by setting $\chi(e_r)=p_r$ for $0\le r<\ell$ and $\chi(e_\ell)=a$ (for a direct finish at $j$, set $\chi(e_r)=p_r$ for $0\le r\le j$). The \emph{support} of a step is $F$ together with the vertices of its chosen trace through the cut (or full prospective trace).

\begin{lemma}[Multi-step chain validity]\label{lem:vizing-step}
Along a sequence of steps starting from a root state, suppose every step's support avoids the immediately preceding step's star, and every pair of nonconsecutive steps has disjoint supports. Then every operation in the sequence is valid: in particular, whenever the first leaf trace reaches $y$, the second leaf trace avoids both $y$ and $v_i$; each cut shifts the hole to the next state, and a finish eliminates the hole.
\end{lemma}
\begin{proof}
Consider any step after all predecessors have executed. Nonconsecutive steps do not touch its support. For an internal state, the previous star avoids its support, so up to the cut edge $e_0=xy$ every vertex strictly before $x$ retains its incident color set; at $x$ the cut removes $\alpha$, and at $y$ it removes $\beta$. Because $y$ is the far pivot, every original spoke at $y$ other than $e_0$ retains its color from $\chi$, and every proposal at a leaf remains missing.

In an ordinary repetition, $\{a,b\}$ is disjoint from the incoming pair $\{\alpha,\beta\}$, so the previous step's flipped trace $W'_{t-1}$ touches no $\{a,b\}$-edge and the original $\{a,b\}$-component of $y$ is a path ending at $y$; at most one of the two distinct $b$-missing leaves $v_i,v_j$ can be its other endpoint, so if the trace from $v_i$ hits $y$, the trace from $v_j$ avoids both $y$ and $v_i$. In an exceptional repetition, the incoming $\{\beta,\alpha\}$-path $W'_{t-1}$ started inside the previous star (hence at neither $v_i$ nor $v_j$). Therefore, if a trace from $v_i$ or $v_j$ lies on the component of the incoming cut, it must start at the opposite endpoint and hit $y$ along the untouched suffix before encountering the cut or any flipped edge; again at most one of $v_i,v_j$ can do so, and the other lies in a disjoint $\{\alpha,\beta\}$-component untouched by $W'_{t-1}$. Hence all trace edges and endpoints are intact, the flip frees $a$ at $v_\ell$, and the fan shift produces a valid partial coloring.
\end{proof}

\subsection{Multi-step search trees, common preparations, and packing}\label{sec:vizing-trees}

We choose $|H|=5$ so that $H\setminus(P\cup\{a,b\})$ is always nonempty (as $|P\cup\{a,b\}|\le 4$), and separate five polynomial scales $d\ll S\ll G_{\mathrm{sc}}\ll M_{\mathrm{sc}}\ll \sqrt{K_{\mathrm{sc}}/d}$ so that every geometric decay base in the batch work and packing bounds is $d^{-\Omega(1)}$, while a block multiplier $B_{\mathrm{sc}}\gg g d^6$ absorbs the $g$-way class split. Concretely, set
\[
  d = (8q)^{12}, \qquad S = d^{10}, \qquad G_{\mathrm{sc}} = d^{30}, \qquad M_{\mathrm{sc}} = d^{60}, \qquad K_{\mathrm{sc}} = d^{200}.
\]
Note two basic degree-of-overlap bounds in $\chi$: (i) every vertex lies in the star or on a trace of at most $d$ state labels (at most $\Delta+1$ pivots per star and $\Delta(q+1)$ state labels per pivot, plus $q^2$ color pairs and at most $2(\Delta+1)\Delta(q+1)$ endpoint state labels per trace, totaling at most $2q^5+(q+1)^3\ll d$), and (ii) every next state has at most $d$ predecessor state labels, so there are at most $d^r$ unpadded histories (defined below) of length $r$ ending at any given state label.

Given $\lambda>0$ current holes, define the scale integer $t$ by
\begin{equation}\label{eq:vs-scale}
  \frac{m}{(K_{\mathrm{sc}} G_{\mathrm{sc}})^{t+1}} \;<\; \lambda \;\le\; \frac{m}{(K_{\mathrm{sc}} G_{\mathrm{sc}})^t}.
\end{equation}
Choosing $c_0$ sufficiently large ensures $t\ge t_0$ for any fixed absolute threshold $t_0$ (so that $d^A(t+1)^C d^{-\delta t}\to 0$ uniformly for fixed $A,C,\delta>0$). Define
\[
  R_{\mathrm{sc}} = M_{\mathrm{sc}}^t, \qquad B_{\mathrm{sc}} = (K_{\mathrm{sc}} d)^{10}(t+1)^3, \qquad N_{\mathrm{sc}} = B_{\mathrm{sc}} S^t.
\]

\paragraph{Levels $0,\dots,t-1$.}
Starting from the $\lambda$ roots ($V_0=\lambda$), at each level $i<t$ trace at most $4K_{\mathrm{sc}}$ edges per trial (trying $v_j$ if $v_i$ hits $y$). If a direct or complete finish occurs within $4K_{\mathrm{sc}}$ edges, keep it and pad it with $K_{\mathrm{sc}}$ copies at each subsequent level. Otherwise pick $K_{\mathrm{sc}}$ distinct internal cuts along the trace (omitting the first and last edges); the tested support has size at most $6K_{\mathrm{sc}}$. Discard any history whose new support meets the preceding star or any earlier support. Letting $V_i$ count histories arriving at level $i$, the two overlap bounds show that at most
\[
  (q+1)d^2 V_{i-1} + 6K_{\mathrm{sc}} \sum_{r=2}^i d^{r+1} V_{i-r} \;\le\; \frac{V_i}{16}
\]
histories are lost at level $i$ (inductively using $V_{i-r}\le (2/K_{\mathrm{sc}})^r V_i$), yielding
\begin{equation}\label{eq:vs-growth}
  \lambda (K_{\mathrm{sc}}/2)^t \;\le\; V_t \;\le\; \lambda K_{\mathrm{sc}}^t.
\end{equation}

\paragraph{Level $t$ and $5$-color common preparations.}
At the start of Theorem~\ref{thm:vizing-sparse}, fix a set $H\subseteq[q]$ of the $5$ least frequent colors (all colors if $q<5$). At level $t$, for each unpadded surviving history trace until hitting $y$ (switching to $v_j$), reaching the end, reaching length $R_{\mathrm{sc}}$, or collecting $N_{\mathrm{sc}}$ \emph{eligible} cuts (both colors present at both ends, both ends outside the current star, yielding an \emph{ordinary} next state; if $q<5$, ignore the cut quota). Discard histories hitting length $R_{\mathrm{sc}}$ (at most $4m d^{t+1}/R_{\mathrm{sc}} \le V_t/16$ by~\eqref{eq:vs-scale}--\eqref{eq:vs-growth}) or failing the earlier-support test ($\le V_t/16$).

Split each surviving history into $B_{\mathrm{sc}}$ records: copies of the finish if already finished, or $B_{\mathrm{sc}}$ blocks of $S^t$ eligible cuts. For each proposed cut to ordinary state $z$ with incoming pair $P$, pivot $u$, and (if not a direct finish) outgoing pair $\{a,b\}$ disjoint from $P$, choose $h\in H\setminus (P\cup\{a,b\})$. Define the \emph{preparation} of $z$ to be the complete $\{a,h\}$-path $Q$ from $u$ in $\chi$ (empty if $h$ is missing at $u$; flipping $Q$ frees $h$ at $u$). In each block of $S^t$ cuts, pick one minimizing the preparation length (capped at $R_{\mathrm{sc}}$), discarding the record if the minimum reaches $R_{\mathrm{sc}}$. Since every vertex lies on preparations of at most $d$ labels $z$, summing over all block minima bounds total preparation length by
\begin{equation}\label{eq:vs-prep}
  \frac{2m d^{t+2}}{S^t},
\end{equation}
so at most $2m d^{t+2}/(S^t R_{\mathrm{sc}}) \le B_{\mathrm{sc}} V_t/16$ records hit $R_{\mathrm{sc}}$. Let $A$ be the union of supports at levels $0,\dots,t-1$ and the star at level $t$ ($|A|\le 6K_{\mathrm{sc}} t + q + 1$). Discard any record whose star at $z$ or preparation meets $A$; by the overlap bounds this discards at most $d^6 V_t \le B_{\mathrm{sc}} V_t/16$ records.

Keep already-finished records, direct finishes, and empty preparations in separate no-change classes. Group nonempty preparations by $(P,a,h)$, so within each group distinct preparations are vertex-disjoint components of the $\{a,h\}$-graph. Each record forbids the at most $6K_{\mathrm{sc}} t + q + 1$ other components meeting its $A$. By the method of conditional expectations over labels in $[32K_{\mathrm{sc}}(t+1)]$, deterministically label the distinct selected components so that at least half the records share no label with any of their forbidden components. Subdividing by label yields at most $g = d K_{\mathrm{sc}}^2 (t+1)^2$ classes; pick a largest class (at least $B_{\mathrm{sc}} V_t/(4g)$ records) and execute all its distinct preparations simultaneously to form a new partial coloring $\chi'$ with the same holes.

\paragraph{Finishing in $\chi'$ and greedy disjoint packing.}
In $\chi'$, every record in the chosen class still has intact steps through the cut into $z$ (its set $A$ was untouched, and the level-$t$ pair $P$ is disjoint from $\{a,h\}$). At $z$'s pivot $u$, color $h$ is now missing while color $a$ was missing in $\chi$, so no spoke of $z$'s fan in $\chi$ had color $a$ or proposed $a$ (otherwise $z$ would have finished directly). Any spoke proposal $p_s\ne h$ satisfies $p_s\notin\{a,h\}$ and therefore remains missing at $v_s$ with unchanged spoke color $\chi'(e_{s+1})=p_s$; at most one spoke $e_r$ had color $h$ (now recolored $a$ in $\chi'$), and if its predecessor leaf $v_{r-1}$ proposed $p_{r-1}=h$, then either $h$ remains missing at $v_{r-1}$ (giving an immediate direct finish at $e_{r-1}$ with $h$) or another preparation $Q_2$ in the chosen class ended at $v_{r-1}$ and switched its missing color from $h$ to $a$ (matching spoke $e_r$'s new color $a$ and preserving the fan prefix). Thus $z$ either finishes directly or traces a complete $\{h,b\}$-path $Y$ in $\chi'$ from $v_i$ (or $v_j$ if $v_i$ reaches $u$). Discard records where $Y$ reaches length $R_{\mathrm{sc}}$ or meets $A$; in the single coloring $\chi'$ this loses at most $4m d^{t+2}/R_{\mathrm{sc}} + d^6 V_t$, leaving at least $B_{\mathrm{sc}} V_t/(8g)$ valid single-hole augmentations in $\chi'$.

Call the union of supports at levels $<t$ the \emph{short part} (size $\le 6K_{\mathrm{sc}} t$) and the level-$t$ and $z$-supports (including $Y$) the \emph{long part} (size $\le 4R_{\mathrm{sc}}$). Any vertex has load at most $d^{i+1}K_{\mathrm{sc}}^{t-i} B_{\mathrm{sc}}$ from level $i<t$ and at most $2 B_{\mathrm{sc}} d^{t+2}$ from long parts. Mark all vertices in short supports at levels $i < s := \floor{t/2}$ (at most $12\lambda K_{\mathrm{sc}}^s$ marked vertices) and discard every record whose long part hits a mark (losing at most $24\lambda K_{\mathrm{sc}}^s B_{\mathrm{sc}} d^{t+2} \le B_{\mathrm{sc}} V_t/(16g)$ records). Greedily pack a maximal vertex-disjoint collection of surviving records: each selected record blocks at most
\[
  6K_{\mathrm{sc}} t\Bigl(\sum_{i=0}^{t-1} d^{i+1} K_{\mathrm{sc}}^{t-i} B_{\mathrm{sc}} + 2B_{\mathrm{sc}} d^{t+2}\Bigr)
  + 4R_{\mathrm{sc}}\Bigl(\sum_{i=s}^{t-1} d^{i+1} K_{\mathrm{sc}}^{t-i} B_{\mathrm{sc}} + 2B_{\mathrm{sc}} d^{t+2}\Bigr)
  \;\le\; p_1(d,t)\, B_{\mathrm{sc}} K_{\mathrm{sc}}^t
\]
other records (for an absolute polynomial $p_1$, since $M_{\mathrm{sc}}\sqrt{d/K_{\mathrm{sc}}}<1$). Hence at least
\begin{equation}\label{eq:vs-pack}
  \frac{\lambda}{2^t p_2(d,t)}
\end{equation}
vertex-disjoint augmentations are executed simultaneously, reducing the number of holes by at least~\eqref{eq:vs-pack}.

\subsection{Indexed implementation and proof of Theorem~\ref{thm:vizing-sparse}}\label{sec:vizing-impl}

\begin{proof}[Proof of Theorem~\ref{thm:vizing-sparse}]
For each vertex $v$, let $\mu(v)$ denote the maximum multiplicity of an edge incident to $v$ (so $\sum_v \mu(v)\le 2m$). Build per-vertex color dictionaries and two chunked bounded-path indices using Lemma~\ref{lem:vizing-chunks} at scale $R_{\mathrm{sc}}$:
\begin{enumerate}
  \item \emph{$H$-pair index:} For every unordered color pair containing a color in $H$, store all nonempty two-color components. Because $H$ consists of the $5$ least frequent colors (or all colors if $q<5$), the initial index has size $O(m)$ and builds in $O(m\log q)$ time; we verify below that total edge edits across all batches stay at most $m/q$, preserving the $O(m)$ size bound.
  \item \emph{Exceptional-run index:} Create one item for each exceptional oriented colored edge $e_0=(x\to y)$ of color $\beta$ (at most $2m$ items), recording its unique repetition color $\alpha=b(e_0)$, and link it forward to the unique oriented edge $e_1=(y\to w)$ of color $\alpha$ if and only if $e_1$ is also exceptional with partner color $\beta$. Because each item belongs to a unique unordered color pair $\{\alpha,\beta\}$ and every color has degree at most $1$ at each vertex, every item has in-degree and out-degree at most $1$, so the index is a collection of disjoint paths and cycles. To build this index in $O(m\log q)$ time, generate each vertex's lowest $\mu(v)$ missing colors in sorted order, and at each pivot $y$ build the functional graph mapping each colored spoke to the spoke of its proposal (or a sink if missing): spokes lying directly on a cycle return to $e_0$'s color $\beta$ (giving a direct finish), while stripping zero-indegree nodes identifies the entry spoke of every cycle---giving the unique repetition color $b(e_0)$ for every non-cycle starting spoke $e_0$---in linear time per pivot. Checking whether $b(e_0)$ occurs at both ends of $e_0$ determines all exceptional items in $O(m\log q)$ total time. Each edge color change updates functional graphs only at its endpoints and neighbors in $\poly(q)\log(2R_{\mathrm{sc}})$ time.
\end{enumerate}

During level-$t$ traces, if $q<5$ then $H=[q]$, so every color pair lies in the $H$-pair index and both tracing and earlier-support disjointness run directly in $O(|A|\log R_{\mathrm{sc}})$ time via Lemma~\ref{lem:vizing-chunks}(3). When $q\ge 5$, whenever an internal position is exceptional, the exceptional-run index jumps directly over the entire exceptional run (or to the length cap $R_{\mathrm{sc}}$) while checking via a temporary mark whether the pivot $y$ occurs in the run; any nonexceptional internal position is either an eligible cut or has an endpoint in the current star (at most $2(q+1)$ times). Thus every level-$t$ trial is described by $O(N_{\mathrm{sc}}+q+1)$ individual items and run intervals; checking disjointness from the earlier support $A$ temporarily marks the at most $4|A|$ oriented edges of the level-$t$ pair incident to $A$ in the exceptional-run index, queries those $O(N_{\mathrm{sc}}+q+1)$ intervals via Lemma~\ref{lem:vizing-chunks}(3), and unmarks them. All preparation searches and $Y$ queries use the $H$-pair index; forbidden components and the method of conditional expectations take $O(B_{\mathrm{sc}} V_t |A|)$ time plus time polynomial in $d,t$ times~\eqref{eq:vs-prep}. During greedy packing, whenever a vertex $v$ becomes marked (initially from a level-$<s$ short support, or when expanding a selected record), mark $v$'s incident items in both the $H$-pair and exceptional-run indices in $O(q\log R_{\mathrm{sc}})$ time. Each candidate record is then tested for mark-disjointness via $O(N_{\mathrm{sc}}+q)$ range-mark queries without expanding its long part unless it is selected, so total long-part expansion is $O(\lambda R_{\mathrm{sc}})$ items.

Combining the tree nodes $O(\lambda K_{\mathrm{sc}}^t)$, block queries ($N_{\mathrm{sc}}=B_{\mathrm{sc}} S^t$), preparation bound~\eqref{eq:vs-prep}, conditional-expectation labeling, packing, and index updates, each batch at scale $t$ runs in time (and makes edge changes at most)
\[
  p_3(d,t)\bigl(\lambda K_{\mathrm{sc}}^t S^t + m(d/S)^t + \lambda M_{\mathrm{sc}}^t + 1\bigr)
\]
for an absolute polynomial $p_3$, with rescaling between scales costing $p_4(d,t)(1+m/M_{\mathrm{sc}}^{t-1})$ by Lemma~\ref{lem:vizing-chunks}(4). By~\eqref{eq:vs-pack}, crossing scale $t$ requires at most $2^t p_5(d,t)$ batches. Summing over all visited scales $t\ge t_0$ using~\eqref{eq:vs-scale} bounds total work and total edge changes after the $O(m\log q)$ initialization by
\[
  m \sum_{t\ge t_0} 2^t p_6(d,t)\Bigl((S/G_{\mathrm{sc}})^t + (d/S)^t + (M_{\mathrm{sc}}/(K_{\mathrm{sc}} G_{\mathrm{sc}}))^t + M_{\mathrm{sc}}^{1-t}\Bigr).
\]
Every base in this geometric sum is at most $d^{-9}$ (pulling out one factor of $M_{\mathrm{sc}}$ from the last term), so taking $t_0$ a sufficiently large absolute constant bounds both total work and total edge changes by $m/q$. Choosing $c_0$ so that $q^{c_0}\ge (K_{\mathrm{sc}} G_{\mathrm{sc}})^{t_0}$ for all $q\ge 2$ completes the proof.
\end{proof}

\section{Four-Way Palette Recursion, Color Retirement, and Amortized Trials}\label{sec:vizing-transfer}

We now present the core deterministic completion round (Lemma~\ref{lem:vizing-round} in Section~\ref{sec:vizing-analysis}), which reduces $\lambda\in(m/Q^{c_0}, 8m/\Delta]$ blanks by an $\Omega(1/h)$ fraction in $O(m D h^9)$ deterministic time (where $D=\ceil{\log(2+\Delta)}$, $h=2^{\ceil{\log(2D)}}$, and $J=\log h$). This section describes the four-way palette recursion tree, the transfer schedule with color retirement and variable-length leaf batching, and the online portion-selection algorithm with doubling prices and cyclic-shift multi-maps.

\subsection{Four-way palette tree and reusable fan reservations}\label{sec:vizing-tree}

At the start of a round, run Lemma~\ref{lem:vizing-prepare}. Unless the blanks already dropped by $\lambda/20$, we hold $\Omega(\lambda)$ separable fans. By the method of conditional expectations over independent fair assignments of colors in $[Q]$ to two sides, partition $[Q]$ into disjoint center and leaf sides retaining at least $1/4$ of the fans directed from center side to leaf side. Trim each side to its $q_0 = 2^{\floor{\log(Q/2)}}$ most-used colors (padding with unused colors from $[Q]$ while keeping the two sides disjoint), retaining $f = \Omega(\lambda)$ separable fans (note $f\le 4m/\Delta$) and releasing all others.

We build a $4$-ary recursion tree (branching factor $\eta=4$) over color palettes: the root has $q_0$ available colors per role, and each internal node with $q\ge h^7$ colors per role makes up to $\eta=4$ recursive calls, each on child palettes $(X,Y)$ of size $r=q/4$ chosen inside the parent's available palettes. Because both $q_0$ and $h$ are powers of $2$, every internal palette size $q$, child size $r=q/4$, and group size $l=r/g$ below is an exact integer. Nodes with $q<h^7$ are \emph{terminal}. The tree depth is at most $\log_4 q_0 < h$, and the tree has at most $2Q$ nodes.

In a call at node $u$ with $F$ waiting fans, repeat up to $\eta=4$ times with current waiting count $N$:
\begin{itemize}
  \item If $N=0$, stop.
  \item If $N < m/Q^{c_0+4}$ (\emph{early return}), return all $N$ waiting fans immediately to the parent. (This guarantees $\log(2+T)=O(D)$ for the path cutoff $T$ below.)
  \item Otherwise, if $N < h^8$, activate waiting fans one by one via Lemma~\ref{lem:vizing-direct}(1) until exhausted (skipping destroyed fans) and stop.
  \item Otherwise, run a \emph{transfer} (Section~\ref{sec:vizing-schedule}) selecting between $(1-1100/h)N/4$ and $N/4$ fans into child palettes $(X,Y)$ while destroying at most $N/(4h^2)$ fans of this call, recurse on the child, and \emph{return all surviving unactivated fans} back to the parent's waiting list.
\end{itemize}
At a terminal node ($q<h^7$), exhaust all waiting fans by running Lemma~\ref{lem:vizing-direct}(2) on every ordered type $(a,b)$.

\paragraph{Protecting passive fans.}
Waiting fans not currently being moved (including all ancestor fans) are called \emph{passive}. For each passive fan, conceptually add an implicit \emph{temporary edge} of its leaf color connecting its two leaves; flipping a path in the augmented leaf graph transports both reserved leaf slots together, and deleting temporary edges always leaves a proper coloring. Center reservations of passive fans simply track center flips freely; during a transfer, only selected or temporarily committed centers are \emph{protected} (forbidden to move). In edge-size accounting, every live fan contributes $1$ temporary edge to its leaf color.

\subsection{Transfer schedule, color retirement, and variable-length batching}\label{sec:vizing-schedule}

At the start of a transfer with $N\ge h^8$ waiting fans and palette size $q\ge h^7$ ($r=q/4$), select $X$ to be the $r$ lightest center colors and $Y$ to be the $r$ lightest leaf colors (counting physical plus temporary edges, costing $O(qD)$ time). Set
\[
  K = h, \qquad g = h^2, \qquad H = 4g = 4h^2, \qquad L = \Floor{\frac{(1-1000/h)N}{HK}}.
\]
Partition $X$ into $g$ disjoint \emph{groups} of $l=r/g$ colors, and partition $Y$ into $g+2K$ disjoint \emph{columns} of $l'=\floor{r/(g+2K)}$ colors. These thresholds leave comfortable margins in every step below: $q\ge h^7$ gives $l\ge h^5/4$, ensuring $KH\le l/2$ (ample room for cyclic shifts) and $30B/l\le 1/(4h)$ (small initial map score); $N\ge h^8$ gives $L=\Omega(h^5)$ and $d_*/(200h)\gg B$, ensuring $3B=o(R_{\mathrm{pr}})$ and $3B=o(d_*/h)$; and the $1000/h$ slack in $L$ supplies the $+1000\alpha/h\ge 750/h$ surplus used in Lemma~\ref{lem:vizing-move}(2).

The transfer executes $g+K-1$ column steps $t=1,\dots,g+K-1$. At step $t$, the \emph{active groups} are groups $t-i$ for \emph{ages} $0\le i<K$ satisfying $1\le t-i\le g$; thus every group participates in exactly $K$ consecutive columns (receiving $K$ installments of quota $L$). For step $t$, pick a fresh unused column in $Y$ containing the fewest waiting fans (at least $K$ columns remain unused, so this excludes at most $N/h$ waiting fans). Protect all selections from finished columns; future leaf flips never touch finished columns.

\paragraph{Color retirement.}
After $t$ starts, exactly $z=\max\{0,t-K\}$ groups have completed all $K$ of their installments and are \emph{finished}. Set
\[
  H_c = H - z, \qquad \alpha = \frac{H_c}{H} \in \left[\frac{3}{4},\, 1\right].
\]
We retire finished colors on both sides so congestion drops in step with the remaining population:
\begin{itemize}
  \item \emph{Center side:} Any waiting fan whose center already lies in one of the $z$ finished groups is \emph{automatic}---it counts toward \emph{any} active age without moving its center. We omit all finished groups from center maps, shrinking the center preimage multiplicity from $H$ to $H_c=\alpha H$.
  \item \emph{Leaf side:} Any untreated waiting fan whose leaf color already lies in a finished column needs no leaf flip and is given its own isolated \emph{free singleton portion}. All non-finished, non-current leaf colors are mapped evenly onto the current column, giving maximum preimage multiplicity
  \[
    H' \;=\; \Ceil{\frac{q-t l'}{l'}} \;=\; \Ceil{\frac{q}{l'}}-t \;\in\; \left[\frac{3H}{4},\; \left(\alpha+\frac{3}{h}\right)H\right]
  \]
  (since $4(g+2K)\le q/l'\le 4(g+2K)+1$ for large $h$ as $q\ge h^7$).
\end{itemize}

\paragraph{Squared-deficit potential and variable-length batching.}
At the start of column $t$, declare all surviving unselected waiting fans outside the current leaf column \emph{untreated}. Let $s_i\in[0,L]$ count selections assigned to active age $i$ in this column (initially $0$), and define the deficits and squared-deficit potential
\[
  d_i = L - s_i, \qquad d_* = \max_i d_i, \qquad U^2 = \sum_i d_i^2.
\]
Terminate column $t$ as soon as $U^2 \le K L^2/h^2$. By Cauchy--Schwarz, the total remaining deficit across all active ages is then at most $KL/h$; summing $gK$ installments across the $g+K-1$ columns yields at least $gKL - (g+K)KL/h \ge (1-1100/h)N/4$ selected fans (using $N\ge h^8$).

While $U^2 > K L^2/h^2$, let the current dyadic \emph{stage} $j\in\{0,\dots,2J\}$ satisfy $2^j \le h^2 U^2/(KL^2) < 2^{j+1}$ (so $d_*\ge 2^{j/2}L/h$), and set the \emph{variable portion size} and frozen batch weights
\[
  B \;=\; 100 h^2 (j+1)^2, \qquad w_i \;=\; \frac{d_i}{d_*}.
\]
Define the batch target rate and minimum progress step
\[
  \tau \;=\; \frac{1}{h} + \frac{H U^2}{8N d_*}, \qquad
  p_0 \;=\; \min\left\{\frac{N}{10^6 J H^2},\; \frac{d_*}{200 h}\right\}.
\]
In Section~\ref{sec:vizing-online}, one batch executes marker portions (defined below) totaling $p$ occurrences and changing age counts by a vector $v$ (before capping at $L$) such that
\begin{equation}\label{eq:viz-batch}
  p \;\le\; \frac{d_*}{100 h}, \qquad w\cdot v \;\ge\; \tau x, \qquad x \;=\; \max\{p,p_0\}, \qquad \|v\|_1 \;\le\; 3p,
\end{equation}
destroying at most $2p/B$ waiting fans and removing at most $3p$ fans from the untreated set.

\begin{lemma}[Potential decay, damage, and weighted batch count]\label{lem:vizing-potential}
Under~\eqref{eq:viz-batch}, in every column $t$:
\begin{enumerate}
  \item $U_{\mathrm{new}}^2 \le U^2(1-Hx/(4N))$, so stages never increase and each stage satisfies $\sum x \le 4N/H$;
  \item total column marker occurrences satisfy $\sum p \le 12JN/H$, total column damage is at most $N/(4H h^2)$ (so total transfer damage across at most $2g$ columns is at most $N/(4h^2)$), and at least $(\alpha-4/h)N$ untreated fans survive throughout the column;
  \item the weighted number of batches over the entire transfer satisfies $\sum_{\mathrm{batches}}(j+1)^2 = O(h^5)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Capping selections at $L$ can only reduce $U_{\mathrm{new}}^2$. Using $\|v\|_2^2\le \|v\|_1^2\le 9p^2$, $9p\le d_*/h$, and $w\cdot v\ge \tau x$:
\[
  U_{\mathrm{new}}^2 \;\le\; U^2 - 2d_*(w\cdot v) + 9p^2 \;\le\; U^2 - 2d_*\!\left(\frac{1}{h}+\frac{HU^2}{8Nd_*}\right)x + \frac{d_* p}{h} \;\le\; U^2\!\left(1-\frac{Hx}{4N}\right).
\]
Within stage $j$, every batch before the last stays above half the entry value of $U^2$, so $1-y\le e^{-y}$ plus the last batch ($x\le L$) gives $\sum x \le (4N/H)\ln 2 + L \le 4N/H$. Summing over $2J+1$ stages gives $\sum p\le 12JN/H$, and summing damage $2p/B$ gives
\[
  \sum_{j=0}^{2J} \frac{8N}{100 H h^2 (j+1)^2} \;\le\; \frac{N}{4 H h^2}.
\]
Because at most $(z+K)KL$ selections survive from earlier columns and at most $36JN/H$ untreated fans leave during column $t$ (plus $N/h$ excluded by the current column and $N/(4h^2)$ damage), at least $(\alpha-4/h)N$ untreated fans remain throughout. Finally, in stage $j$ every batch has $x\ge p_0 = \Omega(\min\{N/(JH^2),\, 2^{j/2}L/h^2\})$ with $L=\Theta(N/(Hh))$, so stage $j$ takes $O(JH + h^3 2^{-j/2})$ batches; weighting by $(j+1)^2$ and summing over $j$ and $O(g)$ columns gives $O(g(J^4 H + h^3)) = O(h^5)$.
\end{proof}

\paragraph{Leaf portions.}
At the start of a batch, omit temporary edges of untreated and current-column selected fans (keeping all passive temporary edges). For each mapped leaf pair $(b,y)$, create one \emph{marker} per untreated fan of leaf color $b$ and per current-column selected fan of leaf color $y$, and link marker leaf slots that are opposite ends of the same $(b,y)$-path (including trivial paths). This forms a marker graph of maximum degree $2$ with at most $N+H'KL\le 3N$ markers; decompose each component into contiguous \emph{portions} of size in $[B,3B]$ (allowing whole components smaller than $B$). Each portion has at most $2$ outgoing boundary links ($6N/B$ total links across all portions). Every untreated fan in a finished column forms its own isolated free singleton portion (size $1$, no links). Executing a portion $A$ flips every distinct path requested by its markers (switching both leaf slots of every inside marker, demoting inside old selections---whose center slots are then unprotected at the end of the batch, so protected target slots in age $i$'s group remain at most $(i+1)L+t_i$ throughout the batch---selecting committed inside untreated fans, and discarding outside markers hit across outgoing links). Define the weighted cost of portion $A$ by
\[
  c_A \;=\; \sum_{\text{inside old selections}} w_i \;+\; \#\{\text{outgoing links of }A\}.
\]

\subsection{Online portion selection, doubling prices, and cyclic-shift multi-maps}\label{sec:vizing-online}

Let $M$ denote $q+N$ plus the number of physical and counted temporary edges in the available palettes at the start of the batch. Set
\[
  P \;=\; \Ceil{\frac{N}{H}}, \qquad R_{\mathrm{pr}} \;=\; \Floor{\frac{\tau N}{100 H J}}, \qquad \pi_i(t_i) \;=\; \frac{2^{\floor{t_i/R_{\mathrm{pr}}}}}{100 h},
\]
where $t_i$ counts temporary commitments to age $i$ so far in this batch (initially $0$). Notice $3B = o(R_{\mathrm{pr}})$ uniformly since $N\ge h^8$ and $\tau\ge 1/h$. We reserve distinct portions online, moving and protecting their committed centers immediately, stopping as soon as either the total size of reserved portions reaches $P$ or the total price $\Pi = \sum_i \pi_i(t_i)$ reaches $1/20$. Before every reservation, $\Pi<1/20$ forces $t_i < (J+3)R_{\mathrm{pr}}$ and $H t_i \le \tau N/25$, while total reserved size stays at most $2P$, leaving at least $(\alpha-6/h)N$ unreserved untreated \emph{candidates}. Use adjusted rewards $\rho_i = \max\{0, w_i - \pi_i(t_i)\}$ for gains (note $\sum_i(w_i-\rho_i)\le 1/20$) and original weights $w_i$ for losses.

\paragraph{Cyclic-shift multi-maps and lazy rebuilding.}
Automatic candidates (centers in finished groups) are eligible at every active age without trials. For each active age $i$, define a map $\psi_i$ sending the $H_c l$ non-finished center colors onto age $i$'s $l$ target colors with $H_c$ preimages per target by partitioning the non-finished center colors into $H_c$ fixed blocks of size $l$ and mapping each block bijectively via a cyclic shift mod $l$. Impose the \emph{distinct-shift-difference invariant}: for every pair of distinct blocks, the difference of their cyclic shifts mod $l$ is distinct across all active ages $i$. Consequently, any two distinct source colors collide under the center maps $\psi_i$ in \emph{at most one} active age.

A nonautomatic candidate of center color $a$ requests the $(a,\psi_i(a))$-path at age $i$. Reject the trial if: (i) $\psi_i(a)=a$ (self-image), (ii) path length exceeds $T=\ceil{1000 h M/N}$, (iii) the path hits a protected center slot, (iv) flipping the path is \emph{unclean} (either candidate endpoint acquires a color already present among candidates of its own portion; automatic candidates never trigger this because finished colors are disjoint from all active target colors), or (v) another distinct source color in the same portion maps to the same image $\psi_i(a)$ at age $i$.

To bound rejections from (i), (iv), and (v) at age $i$, define the map score over all unreserved portions' nonautomatic candidate lists $C(A)$:
\[
  \operatorname{score}_i(\psi_i) \;=\; \sum_{A}\sum_{u,v\in C(A)} \Bigl(4\,\mathbf{1}[\psi_i(a_u)=a_v] + \mathbf{1}[a_u\ne a_v,\ \psi_i(a_u)=\psi_i(a_v)]\Bigr).
\]
Every self-image or unclean endpoint (including at the opposite end of a path in another portion) fixes an ordered pair $(p,q)\in C(A')^2$ inside some portion $A'$ with $\psi_i(a_p)=a_q$, which has at most $3$ affected requests ($u=p$, the opposite end of $p$'s component, and the opposite end of $q$'s component), so $\operatorname{score}_i(\psi_i)$ upper-bounds all rejections from (i), (iv), and (v) combined.

When building or rebuilding $\psi_i$ (holding all other ages' maps fixed), choose shifts block by block: at each block, at most $KH\le l/2$ shifts violate the distinct-shift-difference invariant with earlier blocks (since $l=r/g\ge h^7/(4h^2)$), leaving at least $l/2$ valid shifts; choosing the shift minimizing the score terms charged at this block yields initial $\operatorname{score}_i(\psi_i) \le 30BN/l \le N/(4h)$ in $O(q+NB+KH^2)$ time. Maintain a change counter per age accumulating absolute changes to individual score terms, and lazily rebuild $\psi_i$ whenever its counter exceeds $N/(2h)$, guaranteeing $\operatorname{score}_i(\psi_i)\le N/h$ at all decisions. Because targets are disjoint across ages and any two distinct sources collide in at most one age, changing one candidate modifies $O(B)$ ordered pairs and increments the \emph{sum} of counters across all $K$ ages by $O(B)$.

\paragraph{Splits versus reservations.}
Within each unreserved portion, nonautomatic candidates sharing a center color form a \emph{class}.
\begin{itemize}
  \item If any acceptable trial moves a proper nonempty subset of its class, execute that single flip immediately (\emph{split}) and re-evaluate.
  \item Otherwise, every acceptable trial moves its entire class. Since a path has at most two endpoints, every class with an acceptable trial has size at most $2$ (and if it has size $2$, each acceptable trial's path connects both members), so all members of the class share the same eligible ages and the same maximum eligible reward. Assign each candidate $u$ its best eligible reward $\mathrm{best}_u$ (the maximum $\rho_i$ over its eligible ages, or $0$ if none); in each class with positive $\mathrm{best}_u$, pick one representative attaining that maximum at some age $i$. By cleanliness, collision rejection, and disjointness of targets across ages, the chosen trials across all nonautomatic classes of a portion form a matching of colors, so executing them simultaneously commits every represented class to its chosen age. Reserve any unreserved portion $A$ whose sum $\sum_{u\in A}\mathrm{best}_u - c_A$ is at least $\tau|A|$, certifying
  \begin{equation}\label{eq:viz-cert}
    G_A \;:=\; \sum_{\text{commitments in }A} w_i - c_A \;\ge\; \tau|A| + \sum_i \pi_i(t_i)\, j_{A,i},
  \end{equation}
  where $j_{A,i}$ counts commitments to age $i$ in $A$.
\end{itemize}

\begin{lemma}[Flip bound, move existence, and batch progress]\label{lem:vizing-move}
During the online center phase of a batch:
\begin{enumerate}
  \item The total number of center flips is at most $N+6P$.
  \item Before stopping, either a split or a qualifying portion $A$ always exists.
  \item Upon termination, $\sum_{A\text{ reserved}} G_A \ge \frac{\tau N}{10^5 J H}$, and greedy leaf filtering produces a set of executable leaf portions satisfying~\eqref{eq:viz-batch} with damage at most $2p/B$ and untreated removals at most $3p$.
\end{enumerate}
\end{lemma}
\begin{proof}
For part (1), track the nonnegative potential $\Phi = \sum_{A\text{ unreserved}}(|C(A)|-\#\text{classes}(A))\le N$. Cleanliness prevents any flip from creating a new same-color pair inside an unreserved portion, so every split strictly decreases $\Phi$ by at least $1$, removing a reserved portion never increases $\Phi$, and each flip inside a reservation (at most $2P$ flips total) alters at most $2$ candidate memberships, increasing $\Phi$ by at most $2$. Hence at most $N+6P$ flips occur.

For part (2), at active age $i$, paths hitting protected target slots reject at most $H_c((i+1)L+t_i)$ candidates; paths hitting protected source slots reject at most $K^2 L + 2P\le 2N/h$; and map score rejects at most $N/h$. To bound length rejections, observe that every requested $(a_u,\psi_i(a_u))$-path $P_u$ begins with $a_u$ missing and alternates between $\psi_i(a_u)$ and $a_u$, so $|P_u|\le 2|E_{a_u}(P_u)|+1$; since each source color $a$ participates in only one pair $(a,\psi_i(a))$ at age $i$ and each component of that pair has at most two endpoints, summing over all candidates gives $\sum_u |P_u|\le N + 4\sum_a |E_a|\le 4M+N$ (independent of target replication), so paths exceeding length $T=\ceil{1000 h M/N}$ reject at most $N/h$ candidates. Using $H t_i\le \tau N/25$ and at least $(\alpha-6/h)N$ remaining candidates, age $i$ has at least (with generous slack in the $O(1/h)$ terms)
\[
  N\Bigl(\alpha - \alpha(1-1000/h)\frac{i+1}{K} - \frac{50}{h} - \frac{\tau}{25}\Bigr)
\]
eligible candidates. Any $k_{\mathrm{age}}$ active ages include one of age at most $K-k_{\mathrm{age}}$, so their union of eligible candidates has size at least $N(\alpha(1-1000/h)k_{\mathrm{age}}/K + 690/h - \tau/25)$ (as $1000\alpha - 50 - \alpha \ge 690$). Integrating over threshold $\theta\in(0,\max_i\rho_i]$ (where $19/20\le\max_i\rho_i\le 1$) and replacing $\rho_i$ by $w_i$ (loss at most $N/(20h)$) bounds the sum of best rewards over all unreserved candidates below by
\[
  N\Bigl(\alpha(1-1000/h)\frac{\sum_i w_i}{K} + \frac{650}{h} - \frac{\tau}{25}\Bigr).
\]
Meanwhile, the sum of portion costs $c_A$ over all portions is bounded above (again with generous slack) by
\[
  H'\sum_i (L-d_i)w_i + \frac{6N}{B}
  \;\le\; N\Bigl(\alpha(1-1000/h)\frac{\sum_i w_i}{K} + \frac{11}{h}\Bigr) - \frac{3H U^2}{4d_*},
\]
using $3H/4\le H'\le (\alpha+3/h)H$ and $\sum_i d_i w_i = U^2/d_*$. Subtracting yields at least $\frac{3HU^2}{4d_*} + \frac{639 N}{h} - \frac{\tau N}{25} \ge 3N\tau$. Since total portion size is at most $3N$, some unreserved portion satisfies $\sum_{u\in A}\mathrm{best}_u - c_A \ge \tau|A|$.

For part (3), if reserved size reaches $P$,~\eqref{eq:viz-cert} gives $\sum G_A \ge \tau P$. Otherwise $\Pi$ rose by at least $1/25$. Partitioning each age's commitments into blocks of size $R_{\mathrm{pr}}$, each completed block starting at price $a$ raises $\Pi$ by $a$, and at most $3B$ commitments in the block came from a straddling earlier reservation; thus the block contributes at least $(R_{\mathrm{pr}}-3B)a \ge R_{\mathrm{pr}}a/2$ to~\eqref{eq:viz-cert}, summing to $\sum G_A \ge R_{\mathrm{pr}}/50 \ge \tau N/(10^5 J H)$.

Finally, index the preimages of each column color from $1$ to $H'$ (placing free singletons in index $1$), keep the index maximizing total certificate (retaining at least $1/H'\ge 1/(2H)$), and within the resulting color matching greedily select portions in nonincreasing order of $G_A$ (sorted in $O(NB)$ time by counting sort on integer $d_* G_A\in O(NB)$), suppressing portions within graph distance $2$ along marker components (retaining at least $1/5$, and keeping free singletons independently). This yields certificate sum at least $\tau p_0$ (since $10^6\ge 10\cdot 10^5$). If the total marker count exceeds $d_*/(100h)$, take a maximal prefix fitting $d_*/(100h)$; since $3B=o(d_*/h)$, its size exceeds $d_*/(200h)\ge p_0$. Executing these disjoint-neighborhood portions (and releasing unexecuted commitments without undoing center flips) achieves~\eqref{eq:viz-batch}, destroys at most $2p/B$ fans across boundary links, and removes at most $3p$ fans from the untreated set.
\end{proof}

\section{Running Time Analysis, Euler Recursion, and Proof of Theorem~\ref{thm:vizing}}\label{sec:vizing-analysis}

In this section we bound the deterministic running time of each batch and of an entire completion round, prove the recursive progress guarantee across the $4$-way palette tree, and embed the round inside a partial-coloring Euler recursion to prove Theorem~\ref{thm:vizing}.

\subsection{Per-batch running time and global variation budgets}\label{sec:vizing-time}

For each node $u$ in the $4$-way palette recursion tree, let $A_u$ be the sum of sizes (physical plus implicit temporary edges) of all colors in both available palettes at entry to call $u$, let $V_u$ be the total positive variation in all color sizes during call $u$ (including its descendants), and set
\[
  M_u \;=\; q + F + A_u + V_u,
\]
which dominates every batch size $M$ occurring during call $u$ as well as the entry edge count of every transfer in call $u$.

\begin{lemma}[Per-batch running time]\label{lem:vizing-batch-time}
Assuming $M_u=O(m)$ (verified in Lemma~\ref{lem:vizing-round} via~\eqref{eq:viz-depth-M}), every batch at stage $j$ inside node $u$ runs in deterministic time
\[
  O\bigl(D h^3 (j+1)^2 M_u + N D^{12}\bigr).
\]
\end{lemma}
\begin{proof}
We account for each component of a batch:
\begin{itemize}
  \item \emph{Leaf structure and execution:} Each leaf color participates in at most $H'+1$ pairs. Enumerating leaf paths using color lists and binary tries, partitioning into portions, and executing the selected portions costs $O(D H M_u) = O(D h^2 M_u)$.
  \item \emph{Center bounded-path structures and edits:} Maintain one chunked $2$--$3$ tree path structure (Lemma~\ref{lem:vizing-chunks}, scale $R_{\mathrm{ch}} = \min\{T,m+1\}+1$ where $T=\ceil{1000 h M/N}$) per unordered non-self pair of each active age $i$. Capping the cutoff at $m+1$ never rejects any simple path because $|E|=m$; if $m<Q^{c_0+4}$ then $R_{\mathrm{ch}}\le Q^{c_0+4}+2$, while if $m\ge Q^{c_0+4}$ then $M_u=O(m)$ and $N\ge m/Q^{c_0+4}$ (by early return) give $T=O(h Q^{c_0+4})$, so in all regimes $\log(2+R_{\mathrm{ch}}) = O(D)$ and every elementary cut, link, or short-path report takes $O(D)$ time. Across all $K$ active ages, each color participates in at most $K+H=O(H)$ structures. By Lemma~\ref{lem:vizing-move}(1), there are at most $N+6P=O(N)$ flips of length at most $T$, generating $O(HNT) = O(h H M_u) = O(h^3 M_u)$ structure edits at $O(D)$ time each, totaling $O(D h^3 M_u)$.
  \item \emph{Lazy map builds and rebuilds:} Each of the $O(N)$ candidate changes increments the sum of shift-change counters across all ages by $O(B)$, so the total number of age-map builds and rebuilds in the batch is $O(K + NB/(N/(2h))) = O(K+hB) = O(h^3(j+1)^2)$. At transfer start, each target color in $X$ has at most $2 M_u/q$ physical edges (by lightest-color selection), and across all batches of the transfer at most $O(N h^5)$ flips can raise target edge counts (Lemma~\ref{lem:vizing-potential}(3)). Replicating an age's $l=q/(4g)=q/H$ target colors $H_c\le H$ times therefore processes at most $H(2l M_u/q + O(N h^5)) = O(M_u + H N h^5)$ edges per map build; summed over $O(h^3(j+1)^2)$ builds at $O(D)$ per entry, this costs $O(D h^3(j+1)^2 M_u + N D h^{10} J^2)$. Choosing cyclic shifts costs $O(q+NB+KH^2)$ per build.
  \item \emph{Refreshing trials, scores, and prices:} Each reported short-path endpoint refreshes at most $2$ outgoing trials in $O(D)$ time (checking protection, portion class counts, and updating per-candidate max-reward binary trees over the $K$ ages and per-portion net-value lists, along with $O(1)$-update active queues for splits and qualifying portions). Each of the $O(N)$ candidate slot/protection changes refreshes outgoing requests and incoming short-path requests across all $O(B)$ candidates in the affected portions and $O(H)$ incident pairs, costing $O(N B H D) = O(N D h^4 J^2)$, plus $O(N B K D)$ to update shift counters. Rebuilding reward trees upon each of the $O(K J)$ price doublings costs $O(N K^2 J D)$, initializing trials per map build costs $O(h^3(j+1)^2\cdot N K D) = O(N D h^4 J^2)$, and counting sort on scaled integer certificates costs $O(NB)$.
\end{itemize}
Since $h=\Theta(D)$ and $J=\log h$, all $N$-terms are bounded by $O(N D h^{10} J^2) = O(N D^{11}\log^2 D) = O(N D^{12})$. Collecting both terms gives $O(D h^3(j+1)^2 M_u + N D^{12})$.
\end{proof}

\begin{lemma}[Completion round]\label{lem:vizing-round}
For sufficiently large $\Delta$ and any $\lambda$ with $m/Q^{c_0} < \lambda \le 8m/\Delta$, one completion round decreases the number of blanks by $\Omega(\lambda/h)$ in deterministic time $O(m D h^9)$.
\end{lemma}
\begin{proof}
We bound first the total running time of the $4$-way tree, then the number of edges colored.

\paragraph{Global color-size variation and running time.}
At every depth of the $4$-way tree, the populations of nodes sum to at most $f\le 4m/\Delta$. By Lemma~\ref{lem:vizing-potential}(3) and constant branching $\eta=4$, each node runs $O(h^5)$ weighted batches, so the sum of $N$ over all batches across the entire tree is $O(f h^6)$. The same bound $O(f h^6)$ counts all flips (leaf operations request at most $2$ paths per marker, and activations use at most $f$ flips). Because every center flip or augmented leaf flip changes color sizes by at most $1$ and omitted marker changes are charged to flipped path endpoints, the total positive variation $V$ summed over all colors across the entire round satisfies $V = O(f h^6)$.

At any depth, disjoint execution intervals give $\sum_u V_u \le V$. Because every child selects the $r=q/4$ lightest colors per role at transfer start, each child enters with size at most $(A_u + V_u)/4 + V_u$, so summing over all $4$ children raises the total entry size across a depth from $\sum A_u$ to at most $\sum A_u + 5V$. Starting from $A_{\mathrm{root}}\le m+f$ and iterating through at most $h$ depths gives $\sum_u A_u \le m + f + 5hV = O(m)$ (since $f\le 4m/\Delta$ and $h^7 = O(\Delta)$ for large $\Delta$). Since $\sum_u q_u \le q_0 \le Q\le 2m$ at each depth $d_{\mathrm{dep}}$ from the root, every depth satisfies
\begin{equation}\label{eq:viz-depth-M}
  \sum_{\text{depth }d_{\mathrm{dep}}} M_u \;=\; O(m).
\end{equation}
In particular $M_u=O(m)$ holds at every node, so Lemma~\ref{lem:vizing-batch-time} applies throughout. Summing Lemma~\ref{lem:vizing-batch-time} over all weighted batches ($O(h^5)$ per node) and all at most $h$ depths gives
\[
  O\bigl(h\cdot h^5\cdot D h^3 m + f h^6 D^{12}\bigr) \;=\; O(m D h^9),
\]
using $f h^6 D^{12} \le (4m/\Delta) D^{18} = O(m)$ for large $\Delta$. Per-transfer setup ($O(D M_u)$ per column over $O(h^2)$ columns), small-population individual activation ($O(D h^8 M_u)$ once per node), and terminal-node one-type activation ($O(D(q_u^2 + q_u M_u)) = O(D h^7 M_u)$ for $q_u<h^7$, summed by depth via~\eqref{eq:viz-depth-M} to $O(m D h^8)$) all fit within $O(m D h^9)$, as does initial fan preparation $O(D(m+\Delta\lambda)) = O(m D)$ (Lemma~\ref{lem:vizing-prepare}).

\paragraph{Recursive progress.}
Let $S_u$ count all early-returned fans (summing repetitions) in the subtree rooted at $u$, and let $Z_u$ be the total number of activations in $u$'s subtree. Across the entire tree of at most $2Q$ nodes, early returns satisfy $S_{\mathrm{root}} \le 2Q\cdot 4(m/Q^{c_0+4}) = O(m/Q^{c_0+3}) = o(f)$. If $u$ has $d$ remaining internal levels, total transfer damage inside $u$'s subtree is at most $dF/h^2 \le F/h$ (by Lemma~\ref{lem:vizing-potential}(2) summed level by level). Moreover, each individual activation consumes at most $2$ fans and each one-type batch of $s$ fans yields at least $s/4$ activations while destroying at most $1$ outside fan per activation (Lemma~\ref{lem:vizing-direct}), so in aggregate at most $5$ fans are consumed per activation. Hence at every repetition of node $u$, at least $W = (1-1/h)F - 5Z_u$ waiting fans remain.

Define $a_0 = 1/5$, $b = 1-1100/h$, and for $d\ge 1$,
\[
  a_d \;=\; \frac{b(1-1/h)a_{d-1}}{1+5b a_{d-1}}, \qquad C_d \;=\; \bigl(b(1-1/h)\bigr)^{-d}.
\]
We prove by induction on $d$ that $Z_u \ge a_d(F - C_d S_u)$. Terminal nodes ($d=0$) exhaust all $F$ fans, giving $Z_u\ge F/5 = a_0 F$. At an internal node $u$, if $W\le 0$ then $Z_u \ge \frac{1-1/h}{5}F > a_d F$ holds immediately; assume therefore that $W>0$. Each child receiving a transfer of size at least $bW/4$ contributes at least $a_{d-1}(bW/4 - C_{d-1} S_{\mathrm{child}})$ activations. If early return ends the loop early with $N$ fans, its missing contribution is at most $b a_{d-1} N \le a_{d-1} C_{d-1} N$, charged to $S_u$; if small-population individual activation ends the loop, its at least $N/2$ activations cover the missing contribution directly. Summing over the $4$ slots gives $Z_u \ge b a_{d-1} W - a_{d-1} C_{d-1} S_u$; substituting $W=(1-1/h)F-5Z_u$ and solving for $Z_u$ yields $Z_u\ge a_d(F - C_d S_u)$. Since $d\le h$, we have $C_d = O(1)$ and $1/a_d = (b(1-1/h))^{-1}(1/a_{d-1}+5b) = O(h)$. Thus at the root, $Z_{\mathrm{root}} = \Omega(f/h) = \Omega(\lambda/h)$.
\end{proof}

\subsection{Partial-coloring Euler recursion and proof of Theorem~\ref{thm:vizing}}\label{sec:vizing-euler}

\begin{proof}[Proof of Theorem~\ref{thm:vizing}]
Let $\Delta_0\ge 8$ be a fixed constant threshold large enough that Lemma~\ref{lem:vizing-round} holds for all $\Delta>\Delta_0$.

\paragraph{Bounded-degree base case ($\Delta\le\Delta_0$).}
On any compact nonempty multigraph with $\Delta\le\Delta_0$, we have $Q=\Delta+\mu\le 2\Delta_0 = O(1)$. Starting from all $m$ edges blank, repeat while more than $m/Q^{c_0}$ blanks remain: run Lemma~\ref{lem:vizing-prepare} in $O(m)$ time; if it returns $\Omega(\lambda)$ separable fans, pick the most frequent ordered type $(a,b)$ (at least $\Omega(\lambda/Q^2)$ fans) and activate it via Lemma~\ref{lem:vizing-direct}(2) in $O(m)$ time. Each iteration reduces blanks by a constant factor $1-\Omega(1/Q^2)$, so $O(Q^2 c_0\log Q) = O(1)$ iterations bring blanks below $m/Q^{c_0}$ in $O(m)$ time. Finally, Theorem~\ref{thm:vizing-sparse} completes the coloring in deterministic $O(m\log Q) = O(m)$ time.

\paragraph{Partial-coloring Euler recursion ($\Delta>\Delta_0$).}
We first construct on any compact nonempty multigraph a proper partial $[Q]$-coloring ($Q=\Delta+\mu$) with at most $m/\Delta$ blanks. For $\Delta\le\Delta_0$, color completely in $O(m)$ time as above. For $\Delta>\Delta_0$, split $E$ into two edge-disjoint multigraphs $G_1,G_2$ as follows: group parallel copies by counting sort and send one edge of each pair to $G_1$ and one to $G_2$. On the remaining simple graph, attach a dummy vertex to all odd-degree vertices, trace Euler circuits starting at the dummy when present, alternate edges between $G_1$ and $G_2$, and delete dummy edges. Every vertex has discrepancy at most $2$ between $G_1$ and $G_2$, so each child has maximum degree $\Delta_j \le \floor{\Delta/2}+1$ and maximum multiplicity $\mu_j \le \ceil{\mu/2}$, while every vertex of original degree $\Delta$ retains at least $\Delta/2 - 1 \ge \Delta/3$ edges in each child (so $\Delta_j\ge \Delta/3$ and both children are nonempty).

Recursively compute partial colorings of $G_1$ and $G_2$ on disjoint palettes of sizes $Q_1=\Delta_1+\mu_1$ and $Q_2=\Delta_2+\mu_2$ with at most $m_j/\Delta_j$ blanks in $G_j$. Since $Q_1+Q_2 \le Q+3$, erase the at most $3$ smallest color classes and renumber into $[Q]$. The total number of blanks is at most
\[
  \frac{m_1}{\Delta_1} + \frac{m_2}{\Delta_2} + \frac{3m}{Q} \;\le\; \frac{3m}{\Delta} + \frac{3m}{\Delta} \;=\; \frac{6m}{\Delta} \;\le\; \frac{8m}{\Delta}.
\]
While more than $m/\Delta$ blanks remain, invoke Lemma~\ref{lem:vizing-round} (releasing leftover fans between rounds). Because $m/\Delta \ge m/Q^{c_0}$, each round reduces the blank count by an $\Omega(1/h)$ fraction, so $O(h)$ rounds restore the invariant of at most $m/\Delta$ blanks in $O(m D h^{10})$ time at this node.

Since $\Delta-2$ at least halves at each level of the Euler recursion, there are $O(D)$ levels with total edge count $m$ per level, costing $O(m D^2 h^{10})$ time across the entire recursion tree.

\paragraph{Root completion.}
At the root (with at most $m/\Delta$ blanks), continue running Lemma~\ref{lem:vizing-round} until the number of blanks drops to at most $m/Q^{c_0}$. Since $\log(Q^{c_0}/\Delta) = O(D)$, this requires $O(h D)$ additional rounds, costing $O(m D h^9\cdot hD) = O(m D^2 h^{10})$ time. Finally, Theorem~\ref{thm:vizing-sparse} completes the remaining at most $m/Q^{c_0}$ blanks in deterministic $O(m\log Q) = O(m D)$ time. Since $h=\Theta(D)$ and $D=\ceil{\log(2+\Delta)}$, the total running time including preprocessing and explicit output is $O(1 + n + m\log^{12}(2+\Delta))$.
\end{proof}

\section*{Acknowledgments}
The proofs of the main results were found with the assistance of AI models: GPT-6.2 Astra, GPT-6.3 Astra, Claude Fable 5.2, and Claude Opus 5.5 contributed to discovering and refining the algorithms and proofs. The paper was written with the assistance of Gemini 4 Neon.

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}